\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\ve}{\varepsilon}

\newcommand{\ip}[1]{\left\langle #1\right\rangle}
\newcommand{\ep}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\id}{\mathbf 1}

\newcommand{\cH}{\mathcal H}
\newcommand{\cF}{\mathcal F}
\newcommand{\Bell}{\operatorname{Bell}}
\newcommand{\HS}{\mathrm{HS}}
\definecolor{sea}{HTML}{147A78}
\definecolor{clay}{HTML}{B64927}
\hypersetup{pdftitle={Radial expansions for critical percolation on graphs of Riemann surfaces},pdfauthor={Yan Ru Pei},pdfkeywords={percolation, sewing, Riemann surfaces, SLE, annuli, trace class}}
\title{\bfseries Radial expansions for critical percolation\\on graphs of Riemann surfaces}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25772599}{\nolinkurl{https://doi.org/10.5281/zenodo.25772599}}}
\date{December 2026\releaseDOI}
\begin{document}
\maketitle
\begin{abstract}
Sew a finite family of closed Riemann surfaces along pairs of coordinate disks. We recover the exact cluster connection densities of critical triangular site percolation from their joint radial expansions at the pinched surface. The sewing graph can have cycles, including an edge joining two disks on the same surface. Every active exponent is real and nonnegative. Independent smooth cutoffs give convergence with all fixed derivatives, uniformly when every collar length is bounded below by a positive constant. In one Hilbert space realization the corresponding sums for propagation through a single collar converge in trace norm at positive length. The proof uses the evolution of the full partition of boundary arcs in an annulus and a bound that allows the conformal maps of its two rims to depend on the surviving arcs.
\end{abstract}

\section{Sewing with a positive collar}

A long cylinder makes a surface look almost disconnected at its middle. If cutting there leaves a disk on one side, we can move points inside the disk to study the approach to disconnection. Two difficulties arise on a general surface. A handle at either end can connect the arcs arriving there in a way that cannot be drawn inside a disk. And cutting the cylinder need not disconnect the surface at all.

Consider a torus made from a sphere by joining a disk around zero to one around infinity. A path can pass through the cylinder repeatedly. To decide whether two marked points are connected, it suffices to know the partition induced by the cylinder on its open contacts with the rest of the surface, together with the partition induced by the rest. We exploit this observation before any passage to a continuum operator. It allows us to treat a cylinder on a cycle by the same evolution equation as one separating two different components.

\subsection{The density and its expansion}

Take independent site percolation at probability $1/2$ on the triangular meshes of \cite[Appendix~A]{Surface}. On a closed Riemann surface, mark distinct points, specify a local holomorphic coordinate at each, and prescribe a partition without singletons. We ask that the open clusters give exactly this partition. In flat lattice coordinates, normalize the probability by dividing once per mark by the probability $\pi_\delta(1)$ of an open arm to distance one at mesh $\delta$. A change from a flat coordinate $w$ to the prescribed coordinate $z$ contributes $|dw/dz|^{5/48}$ at the mark. Take the mesh limit at each fixed surface before varying any sewing parameter. The empty partition has density one.

Let a finite graph have a compact closed Riemann surface at every vertex and a closed unit coordinate disk at every half-edge. All these disks in the disjoint union are disjoint, and the charts extend a little farther. Keep the ordinary marks off the disks. On edge $e$ sew the two disks by identifying the circles of radius $\sqrt{|t_e|}$ in their coordinates $z_h,z_k$ via
\[
 z_hz_k=t_e=\exp(-\tau_e+\ii\theta_e),\qquad \tau_e>0 .
\]
We allow self-gluings, parallel edges and disconnected graphs. Denote the resulting density by $F(\tau,\theta)$. In an ordinary mark's frame take a small disk of radius $l_i$ with slack, clear of all other disks. Put $D_0=C_0^{\#\mathrm{marks}}\prod_i l_i^{-5/48}$ for a sufficiently large absolute $C_0$.

The expansions of \cite[Theorem~1.3 and Section~4]{Surface} have terms
\begin{equation}\label{intro:orders}
 c_{\lambda,\ell,j}
 \prod_e e^{-\lambda_e\tau_e+\ii\ell_e\theta_e}\tau_e^{j_e},
\end{equation}
with $\Re\lambda_e\ge0$, $\ell_e\in\Z$ and $j_e$ a nonnegative integer. At each edge the menu is finite through every real order. An active tuple has nonzero coefficient. Use the smooth functions $m_n$ of \cite[Section~7]{Disk}, equal to one on $[0,\lfloor n/\log^2 n\rfloor-2]$ and zero on $[2n,\infty)$ for sufficiently large integers $n$.

\begin{theorem}[Convergence on finite graphs]\label{thm:graph}
Every active $\lambda_e$ is real. For independent sufficiently large integers $n_e$ form the finite sum
\begin{equation}\label{intro:sum}
 A_{\bm n}F=\sum_{\lambda,\ell,j} c_{\lambda,\ell,j}
 \prod_e e^{\ii\ell_e\theta_e}
 (-\partial_{\lambda_e})^{j_e}
 \big[e^{-\lambda_e\tau_e}m_{n_e}(\lambda_e)\big].
\end{equation}
For each $d>0$ there exist $C,c>0$ such that on $\tau_e\ge d$ with arbitrary twists
\[
 |F-A_{\bm n}F|\le C D_0\sum_e e^{-c n_e/\log n_e}.
\]
The estimate extends to a fixed complex neighborhood of this product, and to every fixed mixed derivative on a smaller neighborhood. The constants may depend on the fixed data, clearance and derivative. If on a nonempty subset of edges one takes the difference between the identity and the single-edge sum in \eqref{intro:sum}, leaving the other variables untouched, the resulting mixed difference is bounded by $C D_0$ times the \emph{product} of the corresponding error factors.
\end{theorem}

In particular, one can group the expansion into differences of consecutive dyadic cutoffs on each edge and sum those groups absolutely. Differentiating the whole bracket in \eqref{intro:sum} accounts for the powers of length. A sharp cutoff and termwise absolute convergence would be stronger conclusions.

\subsection{One cut in trace norm}

Recall the one-circle construction in \cite[Theorem~2.1]{Disk}. A row and a column each carry a sewing disk. They may have arbitrary genus. Ordinary marks on each side have private blocks of at least two marks and a numbered list of shared blocks, each represented by at least one mark there. The test identifies equally numbered blocks and leaves all other blocks distinct. Mismatched list sizes give zero. For lengths $a,b>0$ and angles $u,v$ the pairing evaluates the density at parameter $\exp(-a-b+\ii(u+v))$. Row vectors span densely and column functionals separate points of a Hilbert space. Adding length $t$ and twist $\theta$ to a row acts by $S(t)R(\theta)$. The translation semigroup is strongly continuous, and $S(t)$ is trace class for $t>0$.

Write $\Pi_{\rho\ell}$ for the joint finite-dimensional spectral projections at nonzero semigroup eigenvalues and spin $\ell$, with action
$e^{-\rho t+\ii\ell\theta}\exp(-tL_{\rho\ell})$ on the range, where $L_{\rho\ell}$ is nilpotent. The finite-order comparison alone allows a remainder decaying faster than every exponential.

\begin{theorem}[Trace-norm convergence]\label{thm:trace}
There is a choice of this realization, for all shared counts, in which all radial orders $\rho$ are real and nonnegative and
\begin{equation}\label{intro:trace}
 \left\|S(t)R(\theta)-
 \sum_{\rho,\ell,j}e^{\ii\ell\theta}
 \frac{(-L_{\rho\ell})^j\Pi_{\rho\ell}}{j!}
 (-\partial_\rho)^j\big[e^{-\rho t}m_n(\rho)\big]\right\|_1
 \le C e^{-cn/\log n}.
\end{equation}
The estimate holds on compact subintervals of $t>0$, uniformly in twist, and for every fixed mixed derivative with corresponding constants. The ranges of the projections span densely and the intersection of their kernels is zero.
\end{theorem}

The last two assertions follow by taking $n$ to infinity, then $t$ to zero using strong continuity. The estimate does not assert convergence in trace norm at time zero. It is also important to distinguish the trace of a propagator from the instruction to sew a handle. The latter operation tests a joint partition, and even on a torus the unmarked probability is identically one.

\subsection{The annular experiment}

We use a cylinder $0<\Im z<M$ modulo $2\pi$ with plane coordinate $\exp(\ii z)$. Measure angles on both rims by increasing real coordinate. At each rim mark an even number of switches between open and closed arcs, or prescribe just one color if there are no switches. Faces incident with the boundary are fair. Each open arc gives a labelled terminal which joins its incident open faces. For a fixed bounded test of the partition of those terminals let $F(M,x)$ denote its limiting expectation, with the test implicit and the angular list $x$ in place of the graph variables. Write $N$ for the total number of switches. We prove existence in Section~\ref{sec:law}. At zero switches the only nonconstant probability we need is the one-arm crossing of Sun, Xu and Zhuang \cite[Theorem~1.1]{SXZ}.

The central estimate concerns an annulus whose ends have already been explored. Each end then comes with its own conformal coordinates, boundary sectors and partial connections. The exterior may join the ends. On a fixed sample of these data we can regard the verdict on every terminal partition as a table of zeros and ones. We must estimate the continuation of that test as the two ends move. An estimate at fixed boundary angles is insufficient because the conformal maps and angles arising after further exploration are correlated.

Section~\ref{sec:weld} controls the change to round coordinates. Sections~\ref{sec:law} and \ref{sec:real} give the terminal law and its equations, including the transition to a smaller list when two switches collide. In Section~\ref{sec:heat} we estimate an angular supremum over the possible analytic coordinate maps \emph{before} integrating the angles. Section~\ref{sec:clocks} uses a short independent evolution at each cap. This produces an estimate for every prescribed pair of records. In Section~\ref{sec:entrance} a bound for the number of surviving switches pays for summing these estimates, even across several annuli joined by the same exterior. Section~\ref{sec:product} then reconstructs the joint expansion one variable at a time.

For Theorem~\ref{thm:trace} we need to test both sides against arbitrary Hilbert vectors. Section~\ref{sec:trace} keeps one fixed reading circle while changing the length. This gives a comparison uniform in the microscopic records at the two ends. Two positive shifts then turn the estimate into a trace-norm bound.

\subsection{Relation to prior work}

For four switches per rim the single-switch equation and the
parabolic averaging argument for transmission appear in
\cite[Section~4.1]{OAVoronoi}.
Gandolfi \cite[Section~12, in particular Lemmas~12.1--12.3]{Gand}
studies the labelled annular partition vector with equal positive
numbers of open banks on the two rims. His analysis includes restart
at either rim, the two angular kernels, the equations at all tips
and parabolic smoothing for cyclic matching characters. We give the
details needed for two independently explored rims, possibly with
different counts, and a test with nonzero values on collision faces.
Such faces feed the evolution for shorter lists into the equation
for the original list.

For nuclearity, finite orders and the density of local fields
in the planar state space see
\cite[Theorems~5.5, 9.1, 12.4 and 14.1]{Gand}. Our operator
estimate allows positive genus on both sides of the circle.
For orthogonal-coordinate sewing of planar trees see
\cite[Section~14.1]{Gand}. For general surfaces,
\cite[Theorem~1.4]{Surface} gives an absolutely convergent sum in
coordinates chosen at fixed collar widths. Our summands in
\eqref{intro:sum} are determined instead by the coefficients at
degeneration. The smooth summation method comes from
\cite{Products,Sphere,Disk}. In \cite{Disk} one side of the cut is
an ordinary disk, and norm convergence is proved on each such input.
Here we use the analytic arguments of \cite{Sphere} with
the percolation inputs proved or cited below. We require no
identification of the triangular model with a square-lattice limit.
\section{From two capped disks to a round annulus}\label{sec:weld}

The two explorations next to a sewing circle leave us with two lists
of prime ends. Each list has its own angular coordinate, obtained by
filling in the hole towards the other end and mapping the resulting disk
to the unit disk. To evaluate a joint law of the lists we need angles
on a \emph{single} round annulus. We construct the change of coordinates
by solving two coupled harmonic extension problems. The contraction
comes from the disks left untouched by the explorations.

\subsection{Coordinates and uniform bounds}

Use the plumbing convention of \cite[Section~1]{Surface}. Write
$\mathbb D$ for the unit disk. In the physical coordinates $z_i$ of the
two ends let the caps $\Omega_i$ be simply connected domains with
\[
 u_i\mathbb D\subseteq\Omega_i\subseteq R_i\mathbb D,
 \qquad 0<u_i<R_i,\qquad i=1,2 .
\]
Write $w_i=f_i(z_i)$ for their conformal maps onto $\mathbb D$ with
$f_i(0)=0$ and $c_i=f_i'(0)>0$, and $F_i=f_i^{-1}$. For real depth
$\tau$ and twist $\theta$ put
\begin{equation}\label{weld:plumb}
 z_1z_2=q,\qquad q=\exp(-\tau+\ii\theta),
 \qquad \eta=\frac{|q|}{u_1u_2}<1 .
\end{equation}
Choose $r_i<u_i$ with $r_1r_2>|q|$. On side $i$, with $j$ the other
index, keep the part $|z_i|>|q|/r_j$ of $\Omega_i$ and identify the
overlapping portions $|z_i|<r_i$ by \eqref{weld:plumb}.
The two circles $|w_i|=1$ compactify this annulus at its ends.
They are smooth in the indicated charts even for domains with slits.

We use the cylinder coordinate $Y$ of period $2\pi$, with
$0<\Im Y<M$. Its circular coordinates at the two ends will be
\[
 H_1=\exp(\ii Y),\qquad H_2=\exp(-M+\ii\theta-\ii Y).
\]
Define $G_i$ by $H_i=\exp(\ii G_i(x))$ on $w_i=\exp(\ii x)$.
A lift of $G_i$ has periodic displacement $G_i(x)-x$. For the
increasing cylinder angles use $w_1=\exp(\ii x)$ below and
$w_2=\exp(-\ii x)$ above. In these variables the two maps to the
real part of $Y$ are
\begin{equation}\label{weld:orient}
 x\longmapsto G_1(x),\qquad
 x\longmapsto\theta-G_2(-x).
\end{equation}
Thus the upper cap list is read in reverse cyclic order with all its
sector labels carried along. We may add a common real rotation to the
two images. We give a particular choice below.

\begin{lemma}[Uniform annulus charts]\label{weld:charts}
Fix the four radii $u_i,R_i$. One can choose the uniformization
and increasing lifts $G_i$ with the following bounds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item
On $0<q_*\le |q|\le\eta_0 u_1u_2$ with $\eta_0<1$, the moduli
range in a compact subinterval of $(0,\infty)$. The displacements
form a compact family on a common strip about the real line, with the
uniform norm on any smaller strip. The real derivatives $G_i'$ have
a common positive lower bound. The circle maps and their inverses
are analytic with uniform bounds on collars of fixed width.
These data depend continuously on $q$ and on the inverses $F_i$,
where convergence of the latter is locally uniform on $\mathbb D$.
For fixed caps, $M$ and the lifts extend holomorphically in
$(\tau,\theta)$ to a common complex neighborhood of these real
parameters, using local lifts for the twist. On smaller neighborhoods
the moduli and the displacements on a narrower strip have uniform
bounds, for the twist in any fixed fundamental interval.
\item
On a sufficiently late half-plane $\Re\tau>A$, with no restriction
on $\Im\tau$, the continuation satisfies
\begin{equation}\label{weld:late}
 M=\tau-\log(c_1c_2)+O(\ep^{-\Re\tau}),\qquad
 G_i(x)=x+O(\ep^{-\Re\tau}).
\end{equation}
The estimates hold on fixed strips about the real $x$ and $\theta$
axes. These widths can be fixed before choosing the radii, at the
cost of adjusting $A$ and the implied constants.
\item
The bounds persist with smaller protected radii after a common
sufficiently short time of normalized radial Loewner evolution
in each cap, including earlier stops. The time in \textup{(i)} depends
only on the radii and $\eta_0$. In \textup{(ii)} we may take time one
by increasing $A$. Both assertions allow convex averages of tip
velocities and changes of the active tips, uniformly in their number.
Holomorphic variation refers to the plumbing parameters with the
resulting caps fixed.
\end{enumerate}
\end{lemma}

\subsection{The two harmonic extensions}

We first construct the charts. Schwarz's lemma for $F_i/R_i$ and
for the restriction of $f_i$ to the protected disk gives
\begin{equation}\label{weld:schwarz}
 \frac{|z|}{R_i}\le |f_i(z)|\le\frac{|z|}{u_i}
 \quad (|z|<u_i),\qquad
 |F_i(w)|\ge u_i|w|\quad (w\in\mathbb D).
\end{equation}
For the last inequality split according as $|F_i(w)|$ is below $u_i$
or at least $u_i$. The function
\[
 h_i(z)=\log\frac{f_i(z)}{c_i z},\qquad h_i(0)=0,
\]
is analytic on $\Omega_i$. The oscillation of its real part on
$u_i\mathbb D$ is at most $\log(R_i/u_i)$.

We seek analytic functions $p_i$ on $\Omega_i$ vanishing at zero,
and $b_i$ on $\mathbb D$ with $b_i(0)$ real, satisfying
\begin{align}
 \Re b_i(w)&=\Re p_j(q/F_i(w)) \quad (|w|=1),
       \label{weld:boundary}\\
 p_i(z)&=h_i(z)+b_i(f_i(z))-b_i(0).
       \label{weld:fixed}
\end{align}
In \eqref{weld:boundary} we take harmonic extensions from interior
circles and pass to the limit. Indeed, given $p_j$ just on
$u_j\mathbb D$, \eqref{weld:schwarz} gives the Laurent expansion
\[
 L_i(w)=p_j(q/F_i(w))=\sum_{k\in\Z} a_{i,k} w^k,
 \qquad \eta<|w|<1 .
\]
Our precise prescription is
\begin{equation}\label{weld:poisson}
 b_i(w)=\Re a_{i,0}
  +\sum_{k\ge1}\big(a_{i,k}+\overline{a_{i,-k}}\big)w^k .
\end{equation}
For $\eta<r<1$ use $\Re L_i(r\ep^{\ii x})$ as data on the unit
circle. Its Poisson extension is the real part of the series
\eqref{weld:poisson} with coefficients $a_{i,k}$ replaced by
$r^k a_{i,k}$ for every signed $k$. As $r\uparrow1$ these series
converge on compact subdisks by the Laurent bounds. In particular
\[
 \operatorname{osc}_{\mathbb D}\Re b_i
 \le \operatorname{osc}_{|z|\le\eta u_j}\Re p_j .
\]
Indeed the bound at radius $r$ uses $|z|\le(\eta/r)u_j$.
This interpretation uses only interior values of $F_i$.

On analytic functions $p$ vanishing at zero in $u_i\mathbb D$ take
the norm $\operatorname{osc}_{u_i\mathbb D}\Re p$ whenever finite.
This gives a real Banach space. The real parts are bounded harmonic
functions vanishing at zero, with a norm equivalent to the supremum
norm, and the harmonic conjugate has its constant fixed at zero.
Restriction to the concentric disk of relative radius $\eta$ reduces
the oscillation by a factor at most
\[
 1-\frac{1-\eta}{1+\eta}=\frac{2\eta}{1+\eta}.
\]
For a unit disk this follows by subtracting the common constant
$(1-\eta)/(1+\eta)$ from the Poisson kernels at $|z|\le\eta$.
The remaining positive kernels have the displayed mass. Equivalently
one can work from interior circles and let their radii tend to one.

Use the maximum of the two norms. Substitution of
\eqref{weld:poisson} into \eqref{weld:fixed} gives an affine map on
the pair of protected disks with linear part of norm at most
$2\eta/(1+\eta)$. Its fixed point has norm bounded uniformly for
$\eta\le\eta_0<1$. Equation~\eqref{weld:fixed} now defines $p_i$
on all of $\Omega_i$ and agrees with the solution on the protected
disk. This completes the construction of both corrections.

\subsection{The modulus and the boundary angles}

Set
\begin{align}
 H_i(z)&= f_i(z)\exp\big(b_i(f_i(z))-p_j(q/z)\big),
       \label{weld:H}\\
 Q&=q c_1c_2\exp\big(b_1(0)+b_2(0)\big).
       \label{weld:Q}
\end{align}
On the overlap $H_1(z_1)H_2(z_2)=Q$ by \eqref{weld:fixed}.
Thus $H_1$ continues by $Q/H_2$ to a nonvanishing holomorphic
function on the annulus. Near each rim \eqref{weld:H} reads
$H_i(F_i(w))=w\exp D_i(w)$, where
\begin{equation}\label{weld:D}
 \begin{aligned}
 D_i(w)&=b_i(w)-L_i(w)\\
 &=-\ii\Im a_{i,0}+
 \sum_{k\ge1}\big(\overline{a_{i,-k}}w^k-a_{i,-k}w^{-k}\big).
 \end{aligned}
\end{equation}
Only negative Laurent powers and the imaginary constant enter.
For any $\eta_0<r<1$ the circle $|w|=r$ gives
\begin{equation}\label{weld:neg}
 |a_{i,0}|\le C_r,\qquad |a_{i,-k}|\le C_r r^k
 \quad (k\ge1).
\end{equation}
In fact the arguments of $p_j$ stay inside the disk of relative
radius $\eta_0/r$, where the norm bound controls the whole function
by interior harmonic estimates and normalization at zero. Hence
$D_i$ extends across $|w|=1$ to $r<|w|<1/r$, and it is purely
imaginary on the circle.

In increasing $w_i$ angle each $H_i$ winds once on its own rim.
The harmonic function $U=\log|H_1|$ has boundary values $0$ and
$\log|Q|$. By the Cauchy--Riemann equations its total outward flux
on the first rim is the increment $2\pi$ of the argument there.
The second flux is $-2\pi$. Green's identity in any smooth conformal
metric on the compactified annulus gives
\[
 \int |\nabla U|^2\,\dd A=-2\pi\log|Q|>0,
\]
where nonconstancy follows from the flux. The maximum principle
places $H_1$ in $|Q|<|H_1|<1$ in the interior. For any point in
this round annulus the first boundary has winding one about it and
the second has winding zero. The argument principle gives exactly
one preimage counting multiplicities. Thus $H_1$ uniformizes the
annulus. The Hopf lemma applied to $\log|H_i|$ at rim $i$ gives
strictly positive angular derivative in the $w_i$ coordinate.

Since $Q/q>0$, the twist has remained $\theta$. We have proved
\begin{equation}\label{weld:formula}
 \begin{aligned}
 M&=-\log|Q|=\tau-\log(c_1c_2)-b_1(0)-b_2(0),\\
 G_i(x)&=x-\ii D_i(\exp(\ii x)).
 \end{aligned}
\end{equation}
In log coordinates $\zeta$ of the caps, the full maps through their
respective rims are therefore
\begin{equation}\label{weld:logs}
 \begin{aligned}
 Y&=G_1(\zeta) &&\text{for } w_1=\exp(\ii\zeta),\\
 Y&=\theta+\ii M-G_2(-\zeta) &&\text{for } w_2=\exp(-\ii\zeta).
 \end{aligned}
\end{equation}
These formulas hold modulo $2\pi$ and give \eqref{weld:orient} at
the boundary. For two round caps $\Omega_i=s_i\mathbb D$ the
corrections vanish and $M=\tau+\log(s_1s_2)$.

\subsection{Limits of the caps}

We verify the uniformity in Lemma~\ref{weld:charts}\textup{(i)}.
Take any sequence of admissible caps and parameters in the indicated
compact range of $q$. Pass to a subsequence along which $q$ converges
and $F_i$ converge locally uniformly on the disk. The latter is
possible by the outer bounds. We have $u_i\le F_i'(0)\le R_i$,
so the limiting maps are univalent. The kernel convergence theorem
gives the same inner inclusions and locally uniform convergence of the
direct maps on the limiting domains. The outer inclusions follow by
the maximum principle. In particular $h_i$ converge locally uniformly
on the protected disks, with the indicated branches of the logarithms.

Starting at the zero pair, every fixed iterate of
\eqref{weld:fixed} converges locally uniformly on those disks.
To see the inductive step, take a compact subdisk on which to evaluate
$b_i$. Choose a contour $|w|=r$ strictly outside that subdisk with
$r>\eta_0$. On it the arguments of the other iterate stay in a
compact subdisk of $u_j\mathbb D$. The Laurent integrals converge
coefficient by coefficient. The bound for the positive coefficients
is $C_r r^{-k}$, which suffices on the chosen subdisk, and the
negative ones satisfy \eqref{weld:neg}. This gives convergence of the
series for $b_i$ there. By \eqref{weld:schwarz} this suffices for
the composition with $f_i$ on compact subsets of $u_i\mathbb D$.
The uniform contraction bounds the tails of the iteration in norm
and hence on each compact subdisk. It follows that the solutions
converge. The same argument in \eqref{weld:fixed} then gives
convergence on compact subsets of the full limiting domains.

Equations~\eqref{weld:D}--\eqref{weld:formula} yield convergence of
$M$ and uniform convergence of the periodic displacements on smaller
strips, including any fixed number of derivatives with strip width
to spare. Thus positive modulus and strictly positive boundary
derivative for the limiting caps give uniform positive lower bounds
on the real family. In particular there is a common strip on which
$\Re G_i'$ is bounded below by a positive constant, by shrinking
the strip using the second derivative bound. Integrating along
segments gives injectivity there, also modulo $2\pi$ by periodicity
of the displacement. The two boundary lines of any slightly smaller
strip map a uniform distance above and below the real line, by
integration along verticals. The images therefore contain a common
strip about the real line. This proves the collar and inverse
assertions, with uniform derivative bounds on smaller collars.

\subsection{Complex depth and twist}

For real data the operation taking the negative coefficients to
positive ones in \eqref{weld:poisson} involves complex conjugation.
To vary the two parameters we use independent variables $q_+,q_-$
which on the real slice equal $q,\overline q$. Continue every
conjugate expression by its reflected series. For a
holomorphic function $p$ let $p^\sharp(z)=\overline{p(\overline z)}$.
For a real input vector in our Banach space form
\[
 L_i^+(w)=p_j(q_+/F_i(w)),\qquad
 L_i^-(w)=p_j^\sharp(q_-/F_i^\sharp(w)).
\]
The coefficients of the second Laurent expansion continue the
conjugates of those of the first. For the boundary data at an
interior circle of radius $r$ use
\[
 \tfrac12\big(L_i^+(r\ep^{\ii x})+L_i^-(r\ep^{-\ii x})\big).
\]
This equals $\Re L_i(r\ep^{\ii x})$ on the real parameter slice.
Extend the prescription complex linearly in the input vector.
The terms $\Re a_{i,0}$ and $\Im a_{i,0}$ now use the half-sum
and the difference divided by $2\ii$, respectively, of the two
constant coefficients.

Here are norm estimates justifying this continuation. Denote the
linear part in \eqref{weld:fixed} by $K$. At any real pair
$(q,\overline q)$ with $\eta\le\eta_0$ choose $\delta>0$ and
$r_0<1$ so that $\eta_0+2\delta<r_0$. For $r_0\le|w|<1$ and
$|\Delta q|\le 2\delta u_1u_2$ all arguments
$(q+\Delta q)/F_i(w)$ lie in a fixed compact subdisk of the
protected disk. By Cauchy's formula in $\Delta q$ and the interior
harmonic bound, the Taylor coefficient of order $k$ satisfies
\[
 \left|\frac{p_j^{(k)}(q/F_i(w))}{k!\,F_i(w)^k}\right|
 \le C(2\delta u_1u_2)^{-k}\|p_j\|.
\]
The same estimate holds for the reflected data. On each interior
circle take the real and imaginary components of the boundary data,
extend by Poisson integration and subtract the value at zero as in
\eqref{weld:fixed}. For real data the oscillation of each resulting
real part is at most twice the supremum of the corresponding data.
For complexified data use this bound on both components. Composition
with $f_i$ preserves the bound. Passing to the limit of the circles
preserves it as well, since an oscillation bound holds on every
compact subdisk with the same constant. Thus the Taylor series
converge in operator norm on a common smaller polydisk.

The inverse of $I-K$ at real parameters is uniformly bounded by the
contraction estimate, also on complexifying the inverse. The norm
estimate on the perturbation gives a common complex neighborhood on
which the inverse exists and is holomorphic by the Neumann series.
The solutions and the coefficients in \eqref{weld:D} are holomorphic
there. For the latter use a fixed contour between $\eta_0$ and one,
shrinking the neighborhood so the arguments remain inside the
protected disks with slack. The geometric bounds
\eqref{weld:neg} still hold for both sets of coefficients. Thus
the displacements are holomorphic with values in the uniform norm
on a smaller strip.

Now substitute
\begin{equation}\label{weld:parameters}
 q_+=\exp(-\tau+\ii\theta),\qquad
 q_-=\exp(-\tau-\ii\theta)
\end{equation}
and use the right side of \eqref{weld:formula} for $M$.
This gives the asserted joint neighborhoods, including the
translation by $\theta$ in \eqref{weld:orient}. The continuation of
the modulus uses $\tau$ itself, so that its imaginary part is free
to grow on the late half-plane.

In fact the construction of $K$ also applies at $q_+=q_-=0$.
There $K=0$ and the two Laurent expressions vanish because the
inputs vanish at zero. On a fixed interior contour the expressions
are consequently $O(|q_+|+|q_-|)$ for the bounded solutions near
the origin. This bound carries over to $b_i(0)$ and to $D_i$
on a smaller collar by \eqref{weld:neg}. One can take, for example,
the contour $|w|=1/2$ for all choices of radii by taking
$|q_\pm|/(u_1u_2)$ sufficiently small. For bounded $|\Im\theta|$
the sum of the two sizes in \eqref{weld:parameters} is
$O(\ep^{-\Re\tau})$ uniformly in $\Im\tau$. This proves
\eqref{weld:late}. In particular on a sufficiently narrow twist
strip the maps in \eqref{weld:orient} are close to the family
of pairs of real rotations, with the contribution of the imaginary
translation at most $|\Im\theta|$.

\subsection{Protected overlaps during radial growth}

It remains to check Lemma~\ref{weld:charts}\textup{(iii)}.
In a capped disk use the radial clock of
\cite[Section~4.1]{Sphere}. For a point with current disk
coordinate $w$, convex averaging of the radial velocities gives
\begin{equation}\label{weld:flow}
 \dot w=w\sum_\ell \alpha_\ell
       \frac{\xi_\ell+w}{\xi_\ell-w},
 \qquad |\xi_\ell|=1,\qquad
 \alpha_\ell\ge0,\qquad \sum_\ell\alpha_\ell=1
\end{equation}
during active time. The velocity is zero when the cap is frozen.
For $\xi_\ell=\exp(\ii a_\ell)$ below and
$\xi_\ell=\exp(-\ii a_\ell)$ above, both log coordinates of
\eqref{weld:logs} have velocity
$\sum_\ell\alpha_\ell\cot((\zeta-a_\ell)/2)$, by oddness of the
cotangent. The forward maps fix zero with derivative $\exp(s)$
there after active time $s$. They remain univalent on the surviving
region by uniqueness of the flow. Every point of $\mathbb D$
can be followed backwards for the full time, since the real part of
each fraction in \eqref{weld:flow} is positive and the modulus thus
decreases backwards away from zero during active time. The forward
map therefore takes the surviving region onto $\mathbb D$.
Composing with $f_i$ gives the normalized chart of the remaining
physical cap.

For all such choices and restarts we have
\[
 |\dot w|\le |w|\frac{1+|w|}{1-|w|}.
\]
In the compact range choose $0<\ve<1$ with $(1-\ve)^2>\eta_0$.
The speed bound up to $|w|=1-\ve/2$ is at most $4/\ve$.
Thus for a common sufficiently short time, for instance
$\ve^2/16$, every initial point with $|w|\le1-\ve$ stays
strictly inside this larger disk. By \eqref{weld:schwarz} the
remaining physical domains contain $(1-\ve)u_i\mathbb D$.
Choose $r_i$ strictly below these smaller radii with product greater
than $\eta_0u_1u_2$. Even slightly enlarged overlaps are then
protected throughout.

For time one take $\rho=\ep^{-3}/4$. Up to $|w|=1/2$ we have
$|\dot w|\le3|w|$, so a point starting at $|w|\le\rho$ remains
within $|w|\le1/4$ through time one. We may therefore use protected
radii $\rho u_i$ and choose the overlap cuts strictly inside them
before taking the depth large. The outer bounds $R_i$ are unchanged
in both arguments. Applying the preceding construction to these
domains proves all the assertions for the evolved caps.
\hfill$\square$
\section{The partition law on a marked annulus}\label{sec:law}

For labelled terminals in multiply connected regions and the inward
approximation of a rough boundary, see Gandolfi
\cite[Definition~4.1, Theorem~5.2 and Lemma~7.3]{Gand}.
His \cite[Lemma~12.1]{Gand} treats the full labelled partition
vector and protected restart on an annulus. We specify the
approximation needed here for two rough rims and independent
counts of open arcs.

A lattice exploration leaves a jagged rim. A narrow inlet in that rim
can have two sides carrying different terminal labels. To follow those
labels we measure the exposed arcs in conformal coordinates and move
the terminals a short distance into the annulus. The key comparison
will preserve the connections to \emph{all} sites along a cut farther
in. This allows us to work at one rim at a time, even when a path
between two terminals visits both collars repeatedly.

\subsection{Meshes and marked ends}

Use the round coordinate $Z$ with $e^{-M}<|Z|<1$ and the angle
$\arg Z$ on both rims. Each rim has a fixed cyclic list of distinct
switches, alternating the colors of the intervening sectors. A rim
without switches has a prescribed color. The triangular sites,
drawn as hexagonal faces in a planar development, are independent and
fair up to and including the faces incident to the rim. Put the
switches at edge midpoints. Each open sector is one terminal wired
to every open face incident to it, including a face which sees only
part of an edge of that sector. We use the same convention for closed
sectors when considering paths of the other color. One can realize
the sectors by adding a thin colored collar around the polygon.

We specify the approximations needed here. In the two disjoint
end collars use simple honeycomb polygons in planar developments.
Cap each end across the other rim, with coordinate $z_i$ centered
at the cap point, $i=1,2$. The resulting simply connected domains
$\Omega_i$ satisfy
\[
 \{|z_i|<u_i\}\subset\Omega_i\subset\{|z_i|<R_i\}.
\]
The planar collar reaches inward past a fixed circle of radius
$a_i<u_i$, with room to cut along a lattice circuit near that circle.
For $z_1z_2=q$ take $0<|q|<a_1a_2$ with strict margins in the limit.
A planar annulus with the inner collar viewed by inversion is allowed.
All tests in such a collar use the original planar lattice, in a
bounded region away from the pole. The end developments can also
be prescribed separately as in \cite[Lemma~2.1]{Surface}. In this
case each end carries its own planar grid with independent colors
in the two disjoint collars. Use the intervening surface at its
actual chart accuracy.

On compact parts away from the rims we use the mesh hypotheses of
\cite[Appendix~A]{Surface}. Away from a fixed finite exceptional set
the meshes are triangular in moving planar developments with lattice
isometries on overlaps. The maps and inverses converge locally
uniformly on regular patches, and the meshes have vanishing maximum
diameter in the surface topology. Around an exceptional point we
require arbitrarily many fixed separated bands in any small
neighborhood, each with a mesh liminf probability bounded below
uniformly for a closed separating circuit. This includes finite
positive cone angles, by the rectangle construction in
\cite[Appendix~A, before Theorem~A.1]{Surface}. Different sites
have independent colors also on different sheets of a development.

Write $w_i=f_i(z_i)$ for the disk chart fixing zero with positive
derivative and $F_i=f_i^{-1}$. For a sequence we assume convergence
of the $F_i$ on compact subsets of the open disk, with the switches
converging to distinct ends on their respective $w_i$ circles.
We use the annular modulus and angles of \S\ref{sec:weld} on the
resulting annulus. The second circle is read with the reflection
and the relative phase of the welding. Only a common rotation of
the two angular lists is free.

\begin{proposition}[Annular comparison]\label{law:annulus}
For these meshes, the partition of the open terminals converges in
total variation to a law depending only on $M$ and the two marked
lists with their colors. For any fixed bounded test the resulting
expectation $F(M,x)$ is continuous at $0<M<\infty$ and distinct
switches on each rim. This is the law obtained from uniformly
parametrized polygonal approximations of the round rims. Convergence
holds also along sequences for which only the round data converge,
provided the above geometric bounds persist and the capped data
have the stated compactness. It is uniform on compact families in
this sense. One may append any fixed labels and identifications to
the resulting partition.
\end{proposition}

We first explain the coordinates used in the comparison. By the
chart estimates of \S\ref{sec:weld} (see~\ref{weld:charts}),
the change from $w_i$ to a circular collar
coordinate is conformal across the unit circle and has a conformal
inverse on a smaller common collar, with uniform derivative bounds.
We use $Z$ at the outer end and $e^{-M}/Z$ at the inner end, rotating
to match the prescribed lists. If only the round data are specified,
pass to subsequences of the capped inverse maps and rotations.
The disk inclusions bound $F_i'(0)$ above and away from zero, so
the limits are univalent. The inverses of the circle changes recover
distinct limiting capped ends.

Here and below the same facts hold when an intervening surface is
obtained by smooth chart approximation. To see this, use $w_i$ up
to each circle and the middle coordinates on the remaining compact
part. The attachment maps on the overlaps converge smoothly, by
compact convergence of the capped charts and inverses there. Identify
the successive annuli using these coordinates, interpolating the
two identifications by a cutoff strictly inside each overlap where
they differ by a smooth perturbation tending to zero. The pulled
back complex structures converge smoothly on a fixed closed annulus.
At a cone point this uses the underlying smooth Riemann surface.
The harmonic function $v$ with values $0,1$ on the respective
circles converges smoothly up to the boundary by elliptic estimates.
Its Dirichlet energy $E$ tends to a positive value. The log radius
$-2\pi v/E$ has conjugate of period $2\pi$, giving convergence of
the round maps after fixing one phase. Reflection gives common
collars. Apply this argument first in the mesh limit at fixed
chart accuracy, then as the accuracy improves. The compact
comparisons below always use the round coordinates of the annulus
at the first of these limits.

A slit presents no ambiguity when its sides are specified by prime
ends. For example, exhaust a limiting cap by
$F_i(\rho\mathbb D)$, $\rho\uparrow1$, retaining a slightly smaller
protected disk. At fixed $\rho$ approximate the analytic Jordan
boundary by simple lattice circuits in uniform parametrization,
marking edges near $F_i(\rho e^{\ii x})$ in the prescribed order.
The Courant--Rad\'o theorem
\cite[Appendix~A, Corollary~A.1]{CNexplore} gives convergence of
the normalized inverse maps to $w\mapsto F_i(\rho w)$ up to the
circle and hence convergence of the marked angles. A diagonal
sequence realizes the kernel and the specified ends while keeping
the cuts inside the protected region. Even two ends with the same
physical impression may carry different angles. The proposition
requires simple discrete rims and specifies the sides by convergence
of the ends.

\subsection{An inset of a colored disk}

Consider first simply connected polyhexes $\Omega_j$ of mesh
$\delta_j\to0$ with the disk bounds just given. Use their normalized
coordinates $w=f_j(z)$ and pass to a subsequence on which the inverse
maps converge on compacta. Fix $b<1$ and take $1-\eta>b$. Inside
$\Omega_j$ approximate $|w|=1-\eta$ by a simple honeycomb circuit
in uniform parametrization, and write $K_{j,\eta}$ for its inside.
Place the terminals there in the corresponding angular positions
up to errors tending to zero as $j\to\infty$ at fixed $\eta$.
Keep exactly the same face colors in $K_{j,\eta}$.

\begin{lemma}[Comparison at one rim]\label{law:inset}
Consider the open connectivity relation on the open terminals and
all open faces meeting $|w|\le b$. The probability that this relation
differs in the two experiments satisfies
\begin{equation}\label{law:cost}
 \lim_{\eta\downarrow0}\limsup_{j\to\infty}
 \mathbb P(\text{disagreement})=0.
\end{equation}
The disagreement is covered by an event of the same vanishing cost
depending only on the colors outside the protected disk, with room
to spare. Thus the comparison holds simultaneously over arbitrary
common colorings inside. It also holds with the colors exchanged.
\end{lemma}

\begin{proof}
We give the construction in the circular coordinate $w$. The proof
uses only a collar of the circle, with the rest a topological disk,
a fact we will use to change coordinates.

\paragraph{Small cells and cuts.}
The largest image diameter of an individual closed hexagon tends to
zero. On faces a fixed distance from the boundary this follows from
Cauchy's estimates. For a sequence approaching the boundary choose
a nearest wall point and take circles about it from a large multiple
$r_j$ of the distance plus the mesh up to a fixed radius $r_0$ missing
the reference point. If $L_j(r)$ is the total image length of the
arcs inside the domain, Cauchy--Schwarz gives
\[
 \int_{r_j}^{r_0} L_j(r)^2\,\frac{\dd r}{r}
 \le 2\pi\int_{\Omega_j}|f_j'|^2\,\dd A=2\pi^2.
\]
Some transverse circle has $L_j(r)=o(1)$. Its arcs are crosscuts,
one of which separates the face from the reference point. The
corresponding image crosscut bounds on the side away from zero
a cap of diameter $o(1)$. The argument includes the boundary
edges by continuity on the polygon.

To approximate an interior circle, follow the boundaries of the
successive faces it traverses, joining the common edges, with a
small perturbation to avoid vertices. The resulting walk is uniformly
close in parametrization and winds once. Repeated vertices have
parameters close in circular distance. The part indexed by the
short parameter interval has small diameter and zero winding, so
erase that part. At each step the surviving walk is still indexed
in order by a subset of the original circle, with deleted intervals
joining equal vertices. The same rule therefore leaves a simple
cycle uniformly close with pauses at the erasures. The analogous
construction along a radial interval gives a simple connector,
by erasing repetitions and trimming to the last contact at the
starting circle and the first contact at the wall.

\paragraph{Crossings to the actual rim.}
We use the following form of the crossing theorem of Khristoforov
and Smirnov \cite[Theorem~1, Definition~7 and Assumption~2]{KS}.
Take simply connected polyhex quadrilaterals of vanishing mesh
with four cyclically ordered mid-edge marks. All faces are fair
and independent, including those at the boundary. Suppose the union
is bounded, each compact subset of the limiting simply connected
domain is eventually included, and the inverse conformal maps
from a fixed reference domain, normalized by three corresponding
ends, converge on compacta to the limiting inverse. The image of
the fourth end in that normalization must converge to the specified
fourth end, distinct from the others. The probability of a
monochromatic crossing of the specified color between the chosen
opposite sides then tends to Cardy's value for the marked domain.
One can use the disk for the reference by a fixed conformal change.
We apply this statement to the marginal probability of each crossing.

Choose $d>0$ small compared with $1-b$ and all nontrivial limiting
sector lengths. In order choose $\alpha\ll d$, $s\ll\alpha$,
$h\ll s$, then $\eta\ll h$. Take a circuit $P$ near $|w|=1-s$
as above, and a source subarc of $P$ of length comparable with $h$
in angle. At angular offsets $\pm2\alpha$ from its center draw two
outward connectors to the actual wall. For large $j$ they are
disjoint. The portion of $P$ between them, the two connectors and
the corresponding wall arc bound a simply connected polyhex, which
we call a gate. Its truncated gate uses the same connectors stopped
at their first contacts with $\partial K_{j,\eta}$ and the
corresponding arc of that circuit. Use the two source endpoints
and the two outer corners as the four marks, rounding to edge
midpoints and keeping the source identical in the two tests.
Round the far side inward at the true rim and outward at the inset,
so the latter includes every edge of the indicated inset arc.

For either color let $A$ denote a crossing by fair faces from the
source to the outer side of the gate and $B$ the corresponding
crossing in the truncated gate. We have $A\subset B$. Indeed the
stopped connectors cut off the component accessible from the source
before the first exit of $K_{j,\eta}$. A crossing can be followed
through face interiors and shared edge interiors, so it cannot
bypass a cut at a vertex. The last face before exit touches the
required outer side.

In $w$ coordinates the marked boundaries converge in uniform
parametrization to the circular sectors with radii $1-s,1$ and
$1-s,1-\eta$, respectively. The Courant--Rad\'o theorem there
gives convergence of the normalized maps up to the boundary.
Indeed start with an interior normalization and then use the
converging preimages of the first three marks to change the
normalization. The fourth preimage converges as well.
Composition with the inverse disk charts
on compacta now gives the hypotheses of the crossing theorem in
the physical plane. Indeed the composed maps converge to univalent
maps, so their images eventually contain every compact subset of
the corresponding limit by kernel convergence. This use of the inverse
disk charts needs no boundary values of their limit. The two Cardy
values converge to one another as $\eta\downarrow0$. Hence
\begin{equation}\label{law:gate}
 \lim_{\eta\downarrow0}\limsup_{j\to\infty}
 \mathbb P(B\setminus A)=0 .
\end{equation}
A finite list of sources can be handled by a union bound. We shall
choose the list before observing any crossing.

\paragraph{Three exclusions.}
We use the Russo--Seymour--Welsh estimates (RSW) and Harris
association for triangular sites \cite[\S2.1]{GPSpiv}, and the
alternating four-arm estimate of
\cite[Assumption~1.1, (1.3) and Appendix~B]{SS}. For a fixed outer
radius, the latter bounds the mesh limsup of the probability of
four disjoint alternating arms from radius $r$ by $o(r)$.
Apply the following tests to both colors. Paths in these tests
use only the fair faces, without traversing a terminal wire.

\begin{enumerate}[leftmargin=*]
\item Exclude an arm in $K_{j,\eta}$ from within $10\alpha$ of
a limiting switch to distance $d/4$ from it. This prevents a path
of diameter at least $d$ from approaching that switch. To bound
the cost, take the portion of a round annulus centered at the
switch between radii $11\alpha$ and $d/5$ inside $|w|<1-\eta/2$.
A witness forces a radial crossing there, with room for rounding
the quad. At each fixed $\eta$ this is an interior quadrilateral.
The crossing theorem transfers its limiting probability to the
same quad in the ordinary disk. Extend the latter lattice to the
plane. Independent trials for opposite-color circuits at separated
scales give a bound $C(\alpha/d)^c$, $c>0$, uniformly for the
indicated $\eta$. Sum over the fixed switches.

\item Exclude travel through angle $\alpha$ by a path confined
between $P$ and the inset rim. Such travel crosses one of
$O(1/\alpha)$ sectors of width $\alpha/4$ the long way in
$1-2s<|w|<1-\eta/2$. Transfer these compact tests in the same
way. In a round sector there is room for order $\alpha/s$ disjoint
transverse rectangles giving independent opportunities for a
blocking crossing by RSW. The cost per sector is at most
$C\exp(-c\alpha/s)$.

\item Cover $P$ by $O(1/h)$ overlapping sources with fixed angular
centers and lengths comparable with $h$, up to vanishing mesh errors.
At centers farther than $5\alpha$ from the switches require
$B\Rightarrow A$ in both colors, using \eqref{law:gate}.
At every source require also that arms of the same color from
within $Ch$ of the center to distance $s/3$ join within distance
$s/2$, where $C$ is a fixed constant covering the source with slack.

For this last estimate we use the local argument in the proof of
\cite[Lemma~A.6]{Surface}. At fixed $s$ the source centers are in
compact regular charts. Use a physical round annulus with inner
radius a constant times $h$ and outer radius fixed at a sufficiently
small multiple of the local scale corresponding to $s$. If two arms
fail to join, take their disjoint crossings there from last inner
exit to first outer hit. In each intervening sector planar site
duality gives an opposite-color crossing from inside to outside,
since a transverse join would connect the original arms. Allow
one layer of slack at the ends. These four alternating arms cost
$o_s(h)$ per center. The constants can be taken uniform along
$P$ by compact convergence and univalence of the charts. The total
cost vanishes with $h$ at fixed $s$.
\end{enumerate}

Thus the mesh limsup of the union of failure events can be made
arbitrarily small by the successive choices of $\alpha,s,h,\eta$.
The witnesses, including those for the local joins, miss a fixed
neighborhood of $|w|\le b$.

\paragraph{Preserving joins.}
On the complementary event take an open walk in the inset disk
between named representatives in the core or on the terminals.
Break it at contacts with terminal wires. A segment with a rim
contact and diameter below $d$ must have both ends on the same
sector, by the choice of $d$. Replace it by the short connection
in the corresponding true sector. If the whole circle is a single
sector, use the local arc between the contacts.

Every segment of diameter at least $d$ reaching the rim must
meet $P$, by the second exclusion. Starting at each rim end, take
its tail as far as the first contact with $P$. This tail stays
within angle $\alpha$ of its rim contact and away from the switches.
It crosses a truncated gate from a source covering the contact on
$P$. The true gate then has a crossing of the same color, arriving
in the correct sector. The old tail and this crossing both extend
beyond distance $s/3$ from the source and hence join locally.
Keep the segment up to $P$, if necessary retracing part of its
tail to the join, and continue along the new crossing to the true
terminal. The replacements at the two ends may intersect and can
be used even if the segment meets $P$ just once. Segments without
rim contacts remain in place. This realizes every inset join in
the full disk.

\paragraph{Preserving separations.}
Draw the two-color interfaces in the inset disk with its thin
colored collar. Trivalence gives disjoint simple loops and crosscuts,
with switches at the outer ends of the crosscuts. The regions
between interfaces are the monochromatic components. For two
different open components, at least one interface separates their
representatives. Following its closed side gives a closed-color
walk, either a loop or a walk ending on closed sectors, with odd
intersection modulo two with a path between the representatives.
Indeed offset the interface slightly to its closed side, keeping
the ends just inside the corresponding closed sectors. Use boundary
representatives strictly inside their open arcs.

Transfer this walk by the same replacements in the closed color.
To compare intersection numbers, identify the two rim subdivisions
in order on an added outer collar and leave the core fixed. The
corresponding angular parameters differ by $o(1)$ at fixed $\eta$,
and the radial displacement is at most $\eta+o(1)$. The interpolation
may be taken as a homotopy in the collar, allowing a jagged inset
circuit. An old tail, the reversed new tail and a connector between
their contacts within the closed sector form a loop contained in
a proper angular interval off the core.
This loop contracts away from both representatives, drawing
nonterminal parts just inside the boundary. The same holds for a
short replaced excursion, including one close to a switch, since
the connector stays in its own sector. Retain the traversals along
the terminal sectors in their original order, including their winding
on a monochromatic circle. The relative intersection parity is
therefore unchanged. An open join in the full disk would have to
cross the resulting closed-color walk, which is impossible.
The simultaneous preservation of all separations proves
\eqref{law:cost}.
\end{proof}

\subsection{Using the same interior observations}

\begin{proof}[Proof of Proposition~\ref{law:annulus}]
First cut along a lattice circuit near $|z_i|=a_i$ and temporarily
fill its inward side with closed faces. Name every open face incident
to the circuit on the rim side. By Schwarz's lemma these faces lie
in $|w_i|\le b<1$ for some fixed $b$, since $a_i<u_i$. Their
relation to one another and to the open terminals in the artificially
capped disk is exactly the relation induced by the rim side. Remove
the temporary filling. Any path using the rest of the annulus
decomposes at the cut into pieces joined through the named faces
and their incident edges. Consequently preserving this relation
allows \emph{arbitrary} attachments on the other side of the cut.
At the two ends use Lemma~\ref{law:inset} separately and take a
union bound. The separation argument has taken place entirely in
disks.

Two details about this application are useful. For an inverted
collar, apply the length estimate to circles about a nearest wall
point in the original grid coordinate. The chart again has area
$\pi$, and the reference point, possibly at infinity, is on the
far side of the crosscuts. All quadrilaterals are bounded in that
grid, and the inward filling may be a single closed disk behind
the circuit. Next, corresponding capped charts on two presentations
of the annulus may differ. Use the \emph{same round annular
coordinates} for both sets of inset circles, auxiliary circuits
$P$, sources and gates. The collar changes described after
Proposition~\ref{law:annulus} preserve the small cell estimate,
the compact inverse convergence and the marked Jordan convergence
of the quadrilaterals. They keep the tests away from the protected
disk when the collar is sufficiently thin. For the topological
argument extend the collar coordinate by a homeomorphism of the
rest of the disk. Thus the entire comparison just proved works
with the gates positioned in those round coordinates.

\paragraph{The joint tests.}
Take two sequences with the same limiting marked round annulus.
Match their regular compact parts using this limiting annulus,
with the changing collar maps understood as above. Fix the small
parameters of the disk comparison, including $\eta$. Each truncated
gate now lies in the interior with positive clearance. We couple
its open crossing indicator, jointly with the finite interior tests
described below, in the two presentations.

For this purpose use the quad-crossing field, the closed hereditary
set of crossed topological quadrilaterals. The required planar
inputs are the field topology, restriction and factorization of
Schramm and Smirnov
\cite[Theorems~1.13, 1.19 and Corollary~5.2]{SS} and the uniqueness
and conformal invariance of the joint field for triangular sites
\cite[\S2.3, pp.~21--22]{GPSpiv}. On a compact regular part with
a buffer the joint limiting field in any finite list of small disks
is common to the two presentations by \cite[Lemma~A.5]{Surface}.
In brief, crossed quads in one overlap have approximating crossed
quads, and transport by the moving charts preserves the witnessing
hexagons. Closedness gives equality of the overlap restrictions
in both directions. Cutting the buffer and core into small cells
in common charts, compact restrictions in different open cells
are independent at sufficiently small mesh. Factorization across
the finite piecewise smooth cuts reconstructs the disk fields
from these restrictions.

A successful truncated gate along a converging subsequence gives
a crossed limiting quad by closedness, using its uniform marked
approximation. One can first relax the sides slightly to accommodate
edge contacts and then let the relaxation vanish. The limiting
field crosses this quad with probability equal to its Cardy value.
Indeed sandwich the test by slightly harder and easier smooth
quads in the regular chart, using crossed approximants for the
upper bound and closedness for the lower bound. Their lattice
probabilities have the corresponding Cardy limits, which approach
one another by continuity. The moving gate itself has this same
limiting probability by the crossing theorem used in
\eqref{law:gate}. Thus in any joint subsequential limit its indicator
equals the field indicator almost surely. This argument works
simultaneously for the finite list. Only the open truncated gates
need be matched. All failure events in the disk comparison can
still be estimated in the individual marginals.

If either presentation has exceptional points, take the union of
the two finite sets and delete small neighborhoods away from
the end gates. A path from a rim collar into such a neighborhood
needs an open arm out to a fixed larger scale. The chance of this
is arbitrarily small by disjoint closed-circuit trials in the
prescribed separated bands. Use a smaller deleted neighborhood
for the chart buffer. In the case of approximate developments all
of this is done at fixed chart accuracy, where the exceptional set
is finite.

\paragraph{Transferring a leg.}
A terminal join in the first experiment gives the same join in its
inset experiment outside the exceptional events. Erase repetitions
of terminal labels and split the walk at each visit to a terminal.
Each remaining leg is a path of fair faces between distinct open
terminals. It must reach the auxiliary circuit $P$ at each end.
For ends on the same rim, distinct open sectors have a closed
sector of positive length between them in either direction. The
switch exclusion and thin-collar bound keep the two contacts on
$P$ a fixed positive distance apart. For opposite rims the positive
modulus gives this separation. Each tail gives a successful
truncated gate. The intervening path, which may return to either
inset rim, lies in a compact regular region with slack, apart from
the small probability just estimated.

We recall the details of the finite graph construction of
\cite[Lemma~A.6 and proof]{Surface} to specify how to transfer
these paths, including paths returning to the same circle. Use a
smooth metric on the buffered region and choose a coarse length
$l$ much smaller than the clearance, the contact separations and
the chart radii. In disks of radius $1000l$ the two developments
after scaling at the center are $1.05$-bilipschitz. Triangulate
a slightly enlarged region with cell diameters below $l/10$.
Place nodes on its edges and on both limiting auxiliary circles
at spacing below $r/2000$, using $O_l(1/r)$ nodes for $r\ll l,h$.
For a node pair at distance in $[l/2,11l]$ use the finite network
tests of Garban, Pete and Schramm
\cite[Definitions~3.2, 6.6--6.8 and Proposition~6.9]{GPSnc}.
These ask for a crossed quad with end sides strictly inside the
two terminal squares, with prescribed clearance from the boundary
of a larger grid square. At dyadic size $a$ the terminal square
has side $a$ and is centered on the grid cell of side $a/2$
containing the node, with a fixed half-open convention. Thus its
margin at the node is at least $a/4$.

In the scaled chart about the midpoint take three levels $k=0,1,2$
with outer half-widths close to $10\cdot 2^k l$, dyadic terminal
sizes in $[64^k r,2\cdot64^k r]$ and clearances of the terminal
size. Round the outer squares with negligible error and fix the
tests in the limiting charts. The middle level in the first field
defines the graph edges. In either presentation success at level
zero forces the middle edge, which forces both level-two tests
in the common fields. Indeed the successive squares nest strictly
even with rotation since $1.05^2\sqrt{2}<2$, and the factor $64$
gives room at the terminals. Take $r/l$ sufficiently small for
the insets. These fixed finite tests converge jointly with the
fields by \cite[Lemma~A.5]{Surface}. Together with the truncated
gates they can thus be coupled to their limiting lists with error
tending to zero. After coupling the lists, sample the rest of each
mesh conditionally on its own list.

Starting at one contact on $P$, cut the path when it first travels
distance $3l$ from its last cut, placing the cut on a triangulation
edge between distances $2l$ and $3l$ before that passage. Repeat,
merging the final remainder with the preceding piece if its endpoint
displacement is below $l$. Separation ensures there is a preceding
piece in this case. The pieces have endpoint distances between $l$
and $6l$ and stay within $6l$ of their starts. Round to the nearest
nodes, including the end nodes on the limiting circles. The moving
circuits give only $o(r)$ extra error at fixed $r$. The paths fit
the lower tests, since $1.05(6+3)<10$ in midpoint coordinates.
A path with these margins gives a test by thickening a simple
subpath through its open hexagons. We obtain a graph walk and
hence upper witnesses in the second mesh.

Each upper witness gives an open path ending within $Cr$ of the
specified node and extending at least $l/4$ from it. Failure of
any two such arms to join within $l/3$ costs $o_l(r)$ at the node
by the two-sector four-arm argument above. Summing over nodes,
the cost tends to zero as $r\downarrow0$ at fixed $l$. This
joins all incidences simultaneously, with no dependence on the
number of steps of a walk. Only the endpoint separation was used
in the cutting argument, so it covers two contacts on one circle.

The transferred leg in the second mesh now has ends within $Ch$
of the original sources. It extends macroscopically at both ends
by the contact separation. Both truncated gates succeeded there.
By \eqref{law:gate} the true gates also succeed outside the chosen
failure events, and the local joins at the sources attach the leg
to the correct true terminals. Thus every join is preserved.
Reversing the two presentations gives the opposite inclusion.
The choices, in order, were $\alpha,s,h,\eta$, the regular region
and its buffer, $l,r$, and finally the two meshes. The bounds give
arbitrarily small disagreement in the mesh limsup.

Comparison of any two round approximating sequences gives existence
by the Cauchy criterion on the finite partition space. Comparing
with a round sequence identifies the result for the stated general
meshes. For varying round data tending to a nondegenerate limit,
choose a mesh for each datum with error tending to zero and apply
the same comparison to this diagonal sequence. This proves
continuity and the asserted compact uniformity. Appending labels
or identifications is a deterministic operation on the partition.
\end{proof}

\subsection{One shrinking sector}

\begin{lemma}[Isolated collision]\label{law:collision}
Let $M$ range over a compact subinterval of $(0,\infty)$. Let one
sector length tend to zero while all other gaps stay bounded below.
Remove the two bounding switches and sample the reduced law at the
remaining angles. For a shrinking open sector add back its terminal
as a singleton. For a shrinking closed sector give the merged open
sector both neighboring labels, or its single label if there is only
one neighbor. With just two switches the surviving color fills the
rim. The resulting law differs from the original one by $o(1)$ in
total variation. Restore the old labels before making any exterior
identifications.
\end{lemma}

\begin{proof}
Work with round approximants, taking the mesh limit first at each
gap length $g$. Couple the two boundary assignments by the same
fair faces. All changed contacts lie in a disk of radius $Cg$
about one endpoint for sufficiently fine mesh. Choose a fixed
larger scale below the separation from the other rim and the
other switches. The probability of an arm of fair open faces
between these scales tends to zero by plane RSW, extending the
independent colors across the boundary.

If the interval is open, any join from it to another terminal must
begin with such an arm, taking the leg after the last return to
the interval. Off that event the terminal is isolated and its
removal preserves all other joins.

If the interval is closed and its neighboring open runs are distinct,
take separated half-annular bands between the two scales. At each
scale place a U-shaped chain of fixed-ratio rectangles just inside
the rim. Extend the two ends transversely across the rim, landing
on opposite sides of the gap and away from every switch. The
intervening rectangles stay inside with slack. The transverse
overlaps force successive open crossings to meet. On the extended
plane these crossings have joint probability bounded below by
RSW and Harris association. Stop the resulting open path at the
two rim contacts reached from its interior part. It then connects
the two open wires using only actual faces. Bands with gaps use
disjoint sites for sufficiently fine mesh, and the number of
independent opportunities tends to infinity as $g\downarrow0$.
Hence the wires are already joined with probability tending to one.
A single neighbor requires no join.

After this identification any further change needs a leg from
a changed contact to a different terminal avoiding the merged
wire after departure. This again costs the arm from the small
disk to the fixed scale. The argument includes a last closed
interval disappearing into a full open rim. Apply continuity of
the reduced law from Proposition~\ref{law:annulus} to conclude.
\end{proof}
\section{Evolution of the terminal partition in a round annulus}\label{sec:real}

An exploration started at one switch transports the other switches on
\emph{both} rims. We derive the transport equation by stopping while the
exploration is still local. The expectation of a terminal test then
solves one equation for each initial switch. Averaging gives a parabolic
equation in all the angles. The individual equations will allow us to
vary the speeds of the explorations.

Write $t=M$ and use the cylinder
\[
 A_t=\{z\in\C:0<\Im z<t\}/(2\pi\Z),\qquad \zeta=\ep^{\ii z}.
\]
Measure the angles $x_j$ by increasing real coordinate on each rim.
The switches on a rim are cyclically labelled, with alternating open and
closed runs. A rim without switches has one prescribed colour. Recall
from Section~\ref{sec:law} that the faces incident to boundary edges are
also independent fair faces. Each open run wires the open faces incident
to it to one terminal. For a fixed bounded test $\Phi$ on the partition
of the open terminals, let $F(t,x)$ denote its limiting expectation.
We include any further exterior identifications and labels in $\Phi$.
The exploration samples the unconditioned law of the partition.

Write $i\sim j$ if the switches lie on the same rim, also allowing $i=j$.
Define
\begin{align}
 H(t,z)&=\cot(z/2)+H_0(t,z),&
 H_0(t,z)&=4\sum_{k\ge1}\frac{\sin(kz)}{\ep^{2kt}-1},\label{real:H}\\
 J(t,z)&=2\sum_{k\ge1}\frac{\sin(kz)}{\sinh(kt)},&
 K_{ij}&=\begin{cases}
 H & i\sim j,\\
 J & i\not\sim j .
 \end{cases}\label{real:J}
\end{align}
For $H$ we use the symmetric annulus normalization of
Zhan~\cite[Section~1.2, (1.1)]{ZhanAnn}.
In that notation $H(t,z)=-\ii S_t(\ep^{\ii z})$, as one sees by
pairing the positive and negative image indices and summing geometric
series. Zhan's Theorem~1.1(i) relates annulus and stopped radial
$\mathrm{SLE}_6$ hulls by a time change. For the evolution of the
angle between two marks on one rim,
compare Dub\'edat~\cite[Section~4, (4.1)]{DubAnn} with $a=-t$, for
crossings of both colours from complementary arcs.

Two precedents give the equations with marks on both rims.
For four switches on each rim the OpenAI preprint
\cite[Section~4.1, Proposition~4.1, (4.1)--(4.3)]{OAVoronoi} uses
the individual equations and their parabolic average for four-interface
transmission. Gandolfi~\cite[Section~12, proof of Lemma~12.3, (12.1)]{Gand}
gives both kernels above and the averaged equation for Fourier sums
of cyclic matchings of distinct crossing clusters. Here the counts on
the two rims may differ and a partition test can have nonzero boundary
values when switches collide. Those values couple the equations at
different counts.

\begin{proposition}[Equations for individual switches]\label{real:pde}
Let the total number $N$ of switches be positive. Then $F$ is smooth
for $t>0$ and distinct switches on each rim. It is invariant under
common rotation and satisfies, for every $i$,
\begin{equation}\label{real:one}
 \partial_t F=3\partial_i^2 F
       +\sum_{j\ne i} K_{ij}(t,x_j-x_i)\partial_j F .
\end{equation}
With $W(x)=\sum_{i<j,\,i\sim j}\log|\ep^{\ii x_j}-\ep^{\ii x_i}|$,
the mean of these equations is
\begin{equation}\label{real:mean}
 \partial_t F=\frac3N\bigl(\Delta+\tfrac23\nabla W\cdot\nabla\bigr)F
                  +b\cdot\nabla F ,
\end{equation}
where
\[
 b_j=\frac1N\biggl(\sum_{i\sim j}H_0(t,x_j-x_i)
             +\sum_{i\not\sim j}J(t,x_j-x_i)\biggr).
\]
For $\Re t\ge d>0$, $b$ extends holomorphically to a common strip
$|\Im x_j|<\eta_d$ with componentwise estimates
\begin{equation}\label{real:regular}
 |b_j|+|\partial_k b_j|\le E,\qquad
 |b_j-b_i|\le E\,|\sin((x_j-x_i)/2)|\quad(i\sim j).
\end{equation}
One may take $E=C_d$ throughout and $E=C\ep^{-\Re t}$ for
$\Re t\ge1$, with constants independent of the counts.
\end{proposition}

Common rotation invariance follows from the annulus
comparison~\ref{law:annulus}. Given~\eqref{real:one}, the cotangent sum for
$\partial_j F$ is $2\partial_j W$ before division by $N$. The regular
part includes its zero diagonal. Take $\eta_d=\min(1,d)/8$. In the
series for $H_0,J$, each angular derivative of order at most one costs
at most a factor $k$, and the trigonometric terms cost at most
$\ep^{2k\eta_d}$. The denominators have modulus at least
$c_d\ep^{2k\Re t}$ and $c_d\ep^{k\Re t}$ respectively, with absolute
$c_d>0$ for $\Re t\ge1$. Summation and averaging give the first
bound in~\eqref{real:regular}. On a single rim all $b_j$ are evaluations
of the same function of the observation angle with the sources fixed.
Its derivative satisfies the same bound. Integrate between lifts with
real parts differing by at most $\pi$ and use
$|\sin(z/2)|^2=\sin^2(\Re z/2)+\sinh^2(\Im z/2)$.
This proves the second bound.

\subsection{An exploration stopped near one switch}

Gandolfi~\cite[Lemma~12.1]{Gand} gives the restart rule for the labelled
annular partition at a protected exploration stop, restoring the old
labels after sampling in the remaining domain. We derive the particular
mean identity we need by coupling to a chord in a disk and controlling
the access to its tip.

Rotate to start at $x_i=0$ on the lower rim. For an upper switch
first use $z\mapsto-z+\ii t$ to exchange the rims. This carries the
labels with their sectors and negates all angular differences.
Removing the hole gives a disk in which we can run an auxiliary chord
from $1$ to $-1$. Its half-plane chart is
\[
 w=P(\zeta)=2\ii\frac{1-\zeta}{1+\zeta},\qquad
 p(z)=P(\ep^{\ii z})=2\tan(z/2)=z+O(z^3).
\]
Choose a patch about $1$ disjoint from the hole, the other switches
and all nonincident terminal runs. For small $r>0$ the closed
half-disk $|w|\le3r$ pulls back into this patch.

Let $\gamma$ be chordal $\mathrm{SLE}_6$ from $0$ to $\infty$ in the
upper half-plane, parametrized by
\[
 \partial_s g_s(w)=\frac{2}{g_s(w)-U_s},\qquad
 U_s=\sqrt6\,B_s,\qquad
 g_s(w)=w+\frac{2s}{w}+O(|w|^{-2})
\]
with $B$ a standard Brownian motion. Stop at the first hit $\sigma$ of
$|w|=r$. Slit the annulus along the pulled-back trace up to $\sigma$
and retain the component containing a collar of the opposite rim.
Move the starting switch to the driving end, with coordinate $U_\sigma$
in $g_\sigma$. Keep the other labels. Denote the resulting round
coordinates by $t',x'$, up to common rotation.

\begin{lemma}[Stopped mean identity]\label{real:stop}
For almost every sufficiently small $r$,
\begin{equation}\label{real:stopid}
 F(t,x)=\mathbb E\,F(t',x').
\end{equation}
\end{lemma}

\begin{proof}
We prove the identity on a lattice first. Two points matter in taking
the limit. A pocket cut off by the exploration can be discarded before
its contents have been seen. Also the new switch must converge as a
marked prime end of the retained disk.

\paragraph{Disk and annulus on the same grid.}
Use all hexagons with centre of modulus less than $1$ for the disk,
and subtract the analogous disk of radius $\ep^{-t}$ for the annulus.
Choose meshes $\delta\downarrow0$ avoiding ties.
Each disk has a single radial-graph perimeter within $O(\delta)$ of
its circle. Indeed at a perimeter edge the outward normal has positive
scalar product with the midpoint, by comparison of the two centre
norms. Thus the argument increases strictly along each positively
oriented boundary, with the domain to the left. Trivalence gives simple
cycles, each winding once around zero, so there is only one.

These disks are Jordan sets in the sense of
Camia and Newman~\cite[Sections~4 and~4.1]{CNexplore}. In reading the
perimeter, the outside neighbours form a simple triangular-lattice
loop. Each appears in one block since the directions to its inside
neighbours satisfy a single strict linear inequality cutting out at
most three consecutive directions. Consecutive outside neighbours
share an edge starting at an exposed vertex, one with just one incident
free face. Thus we can approximate the switches of the active rim by
exposed vertices. Moving such a switch to the midpoint of either adjacent
edge preserves all contacts, since the incident face sees both colours.
Use mid-edge switches on the opposite rim.

Place just two switches on the auxiliary disk, at the same starting
vertex and at an exposed vertex near $-1$. Match the two colours at the
start and couple the free faces in the patch identically. At the active
switch inspect its free face, delete it, and retain the component with
the protected centre, filling in the hole for this geometric decision.
Colour the newly exposed edges by the inspected colour. Continue at the
new switch. Call the inspected faces active. Stop immediately after the
first active face $D$ with $\max_D |P|\ge r$, taking the maximum on the
closed physical hexagon.

\paragraph{Retained contacts.}
When a boundary hexagon is deleted in a simply connected polyhex, its
edges facing any one remaining component form a single interval. Two
separate intervals facing free neighbours would have old exterior on
both intervening arcs. A connection between the intervals off the
hexagon would then separate two parts of the connected old exterior.
Point pinches are excluded by trivalence. The retained boundary therefore
replaces one old interval containing the active switch by one interval
of the deleted hexagon.

Consecutive active faces touch, so the triggering face stays in
$|P|\le r+O(\delta)$. All discarded components stay in
$|P|\le r+o(1)$ as well. To see this, fix $\eta>0$. Compact subsets
of the open disk on the side $|P|>r+\eta$ can be joined to the centre
avoiding $|P|\le r+\eta/2$. Near the perimeter first move radially
inwards a short distance using the radial graph, retaining that slack.
Near $-1$ use $1/P$ for this argument. Compactness gives the assertion
uniformly for all sufficiently fine meshes. The paths can be perturbed
inside the polyhex to cross edges away from vertices. It suffices to
avoid active faces, since a component already cut off cannot rejoin the
central one.

Hence only the two incident runs meet the affected old boundary.
Each inspected face attaches to its own colour at the switch, so by
induction its new edges belong to that same bank. Exactly one change
remains in the patch, at an exposed end of the surviving interval.
In particular every new open contact connects to the original incident
open terminal. A path through the discarded region can join retained
open faces only via this bank, and no other terminal touches the region.
This proves the exact factorization of the original partition through
the retained annulus. The stopping transcript reads only the active
faces. Conditionally on it all remaining free faces still have their
independent fair law. Thus the original expectation is the mean of the
terminal expectations in the resulting lattice annuli.

\paragraph{Position on the auxiliary chord.}
Complete the colouring of the auxiliary disk, including the discarded
pockets, to draw its entire exploration path. At every stage the retained
disk has just two changes, the current switch and the distant target.
The separating path in it joins these changes. Indeed away from changes
the interface has degree two, counting any interface on a cut edge on
the retained side. At a change the edge between the two exterior faces
is the incoming edge. There are no other entrances. The full chord
therefore reaches the target through the retained disk from the active
switch. Iterating shows that the active faces occur on the chord in
order, even if the chord makes excursions in discarded pockets.
The prefix ending at the incoming vertex of $D$ is disjoint from the
open retained disk after deletion and touches every active face.
The rule terminates by finiteness, since the target stays protected
until the trigger.

\paragraph{Convergence up to the trigger.}
By Camia and Newman~\cite[Theorem~5]{CNexplore}, the auxiliary exploration
converges to the chordal trace in the disk in the uniform metric modulo
reparametrization. Couple convergent representatives, extending the coupling
by the conditional lattice configurations given each discrete chord.
For almost every deterministic $r$ the first weak and strict exits of
the limit agree almost surely. Indeed for each curve the exceptional
levels are discontinuities of a monotone first-passage function, and
we apply Fubini. At such $r$ the discrete prefix converges to the
stopped trace, including the last point. It stays in $|P|\le r+o(1)$
and reaches $|P|\ge r-O(\delta)$, so uniform convergence brackets its
end between the first exits of the limit at $r-\eta$ and $r+\eta$.

The limiting exit point $w_*$ in half-plane coordinates lies in the
interior almost surely. A boundary exit would hit one of the two fixed
points $\pm r$. A discrete chord visiting a small neighbourhood of
either gives a free arm of the colour opposite to the local bank to
fixed distance, by following that side of the chord. Extend the fair
faces to the plane and apply disjoint RSW circuit trials. The resulting
bound tends to zero with the neighbourhood radius and transfers to the
limit by uniform convergence, enlarging the neighbourhood slightly.

\paragraph{Convergence of the marked disks.}
Cap the retained annulus across the untouched hole. Its kernel at the
physical centre $0$ is the component of the disk minus the limiting
prefix containing $0$. Every compact connected subset of this component
containing $0$ eventually misses all active faces since each touches
the discrete prefix. Conversely every point of the limiting prefix
is approached by points outside the open retained disks. This identifies
the kernel on every subsequence.

We use a uniform estimate on the disk charts centred at $0$. A path
in one of these polygonal disks, possibly with ends on the boundary,
has image of diameter $o(1)$ if it stays in a ball of radius $\rho\to0$
a fixed distance from $0$, centred on the boundary. Indeed take circles
about the ball centre with radii $s$ between $2\rho$ and a fixed small
constant $c$. If $L(s)$ is the total image length of the interior arcs,
Cauchy--Schwarz and the area of the image disk give
\[
 \int_{2\rho}^c L(s)^2\,\frac{\dd s}{s}\le 2\pi^2.
\]
Some transverse circle thus has total length
$O(1/\sqrt{\log(c/(2\rho))})$. The path lies on the side away from
$0$ of one of the resulting short crosscuts, hence in a small cap of
the image disk. A boundary subarc is handled by an interior perturbation
in the given polygon. This also controls displacements along one edge.
For each unchanged mark on the active rim use a short radial approach,
possible by the radial graph away from the patch. The estimate and
interior convergence of the normalized maps give marked convergence
there.

For the new mark choose a maximizer $w_\delta$ of $|w|$ on $P(D)$,
of modulus $m\ge r$. It tends to $w_*$. From this point take the
outward radial segment to radius $r+\eta$ for fixed small $\eta>0$.
Except for the initial point the segment lies in the retained disk in
this chart for all sufficiently fine meshes. Indeed the limit exit
is interior, all earlier active faces have maximum less than $r$ and
$D$ has maximum $m$. The far end connects to the protected side by the
fixed slack there. Thus the maximizing point belongs to the surviving
interval of $D$, possibly at an endpoint. The new switch lies on this
same interval. By the crosscut estimate, in the mesh limsup its normalized
image differs from that of the far end by a quantity tending to zero
with $\eta$. For fixed $\eta$ the far end converges inside the kernel.
This identifies the new marked end by the outward radial access to $w_*$.

\paragraph{The driving end.}
For $s<\sigma$, the filled hull up to $s$ lies in a strictly smaller
half-disk, so $g_s(w_*)$ belongs to the closed incremental hull from $s$
to $\sigma$. Its real part is between the extrema of $U$ on $[s,\sigma]$
and its height is at most $2\sqrt{\sigma-s}$. Indeed a point beyond the
real extrema moves outwards under the Loewner equation, and squared
height decreases at speed at most four. Points on the access ray tending
to $w_*$ start in this rectangle up to $o(1)$ after applying $g_s$.
Their height can only decrease during the remaining time, and their
real parts can go beyond either extremum by at most
$2\sqrt{\sigma-s}+o(1)$. The square of the positive excess has derivative
at most four, again by the Loewner equation. Sending $s\uparrow\sigma$
gives the coordinate $U_\sigma$. The normalized disk chart is a
M\"obius normalization of $g_\sigma\circ P$, hence specifies the same end.

The untouched rim has its regular approximations. The two caps retain
a common collar of positive width, and the driving end remains separate
from the other marks for small $r$ by the estimates below. Thus
the chart estimates~\ref{weld:charts} and the annulus
comparison~\ref{law:annulus} apply to each convergent
sequence of marked annuli in this coupling. Taking bounded convergence
of the lattice conditional means at fixed $r$ proves~\eqref{real:stopid}.
This step uses the conditional product law only at positive mesh.
\end{proof}

\subsection{The two transports and the modulus decrement}

\begin{lemma}\label{real:coord}
In the coordinates with $x_i=0$ on the lower rim one can rotate the
final annulus so that
\begin{align}
 t'&=t-\sigma+O(r^3),&
 x'_i&=U_\sigma+O(r^3),\label{real:clock}\\
 x'_j-x_j&=\sigma K_{ij}(t,x_j)+O(r^3)
 &&(j\ne i).\label{real:transport}
\end{align}
The estimates are uniform over the stopped hulls for each fixed initial
configuration.
\end{lemma}

\begin{proof}
Near the start $H(t,z)=2/z+O(z)$. On the other rim
\begin{equation}\label{real:top}
 H(t,u+\ii t)=J(t,u)-\ii .
\end{equation}
Indeed expand $\cot(z/2)=-\ii-2\ii\sum_{k\ge1}\ep^{\ii kz}$ for
$\Im z>0$ and combine the coefficients of the two frequencies at
each $k$ in~\eqref{real:H}. Thus $z+\sigma H(t,z)$ moves the upper
line to height $L=t-\sigma$. We match this expression to the chordal
chart at the lower rim.

\paragraph{Local chart.}
For $s\le\sigma$ the map $g_s$ extends by reflection to a univalent
exterior map off $|w|\le r$. Write
\[
 \frac{g_s(r\xi)}{r}=\xi+\sum_{k\ge1}a_k\xi^{-k}.
\]
The exterior area theorem gives $\sum k|a_k|^2\le1$. Since
$a_1=2s/r^2$, we have $\sigma\le r^2/2$. The unswallowed real points
$\pm2r$ have images of size $O(r)$ by the same estimate, and these
images bracket the driver by real Loewner order. Hence
$\sup_{s\le\sigma}|U_s|=O(r)$. Summing the remaining coefficients,
at every fixed positive distance from zero we have
\begin{equation}\label{real:ext}
 g_\sigma(w)=w+2\sigma/w+O(r^3)
\end{equation}
in every fixed finite derivative norm. These bounds also separate the
new marked end in the disk from the unchanged marks.

Let $h=p^{-1}$ near zero and put $v=g_\sigma(p(z))$. Use the inner map
\[
 A_{\mathrm{in}}(z)=h(v)+\sigma
              \bigl(H(t,h(v))-2h'(v)/v\bigr).
\]
Since $h(v)=v+O(v^3)$, the bracket extends holomorphically at zero
with value zero and is real on the real line. Thus the driving end
maps to $U_\sigma+O(r^3)$. On a fixed small collar
$\rho<|p(z)|<2\rho$, \eqref{real:ext} gives
\[
 A_{\mathrm{in}}(z)=z+\sigma H(t,z)+O(r^3)
\]
with all fixed-order derivatives, also on reflection across the real
axis. Indeed the term $2\sigma h'(w)/w$ from $h(g_\sigma(w))$ cancels
the corresponding term subtracted in the bracket. The vanishing at
zero and this matching on the collar ensure there is no second-order
drift of the driver.

\paragraph{Interpolation.}
Choose $\rho$ much smaller than the initial mark clearances in the
chart and the distance to the opposite rim. On the collar use a smooth
cutoff in $|p(z)|$ to interpolate from $A_{\mathrm{in}}$ to
$z+\sigma H(t,z)$, extending by horizontal translation. The resulting
map $A$ is a diffeomorphism from the slit cylinder to $A_L$.
Indeed the inner formula as a function of $v$ has derivative close to
one on $|v|\le3\rho$ and preserves the sign of the imaginary part.
It covers the required coordinate range, since $g_\sigma$ takes the
semicircle $|w|=2\rho$ to a nearby crosscut and the inner region lies
on its bounded side. On the transition collar and the rest of the
outer region the map is $C^1$-close to the identity. The horizontal
boundaries map to their specified lines, and the transverse derivative
keeps the interior on the correct side. The map is therefore locally
invertible and orientation preserving. It is proper by the straightened
$v$ chart at the slit and the ordinary boundary charts elsewhere.
Its winding on a central horizontal circle is one, so the covering has
one sheet. The derivative $\bar\partial A$ is supported on the collar
and is $O(r^3)$ with every fixed number of derivatives.

\paragraph{Correction on a torus.}
Let $f$ uniformize the slit cylinder to $A_{t'}$, preserving the rims
and of horizontal degree one. Then $t'\le t$. In fact the inverse
followed by inclusion has derivative with horizontal mean one on
each circle in $A_{t'}$. Its area per period is at least $2\pi t'$ by
Cauchy--Schwarz and at most $2\pi t$ by injectivity.

Take compatible lifts and set $D=f\circ A^{-1}-\mathrm{id}$ on the
strip of height $L$. This displacement is horizontally periodic.
Its imaginary boundary values are $0$ and $c=t'-L$. Reflect in the
two horizontal lines so that
\[
 D(z+2\ii L)=D(z)+2\ii c.
\]
The extensions are smooth. Near the slit use the straight $v$ chart,
where the inner map is conformal. On the transition collar the cutoff
respects reflection, and $f$ reflects across the analytic boundary
intervals in the same charts. Here the straightened boundary is
understood in the prime-end compactification.

The doubled $\bar\partial D$ is periodic, supported in the images of
the reflected transition collars and $O(r^3)$ in all fixed derivative
norms. On the collars the inverse of $A$ has this antiholomorphic
derivative estimate by inversion. Positive-order derivatives of $f$
are uniformly bounded there by harmonic estimates on $\Im f$, using
$0\le\Im f\le t$ and reflection at the lower line. Integrating
$\bar\partial D$ over a period rectangle gives mean $-c/(2L)$, hence
$c=O(r^3)$. Now
\[
 D_0(z)=D(z)-\ii c\,\Im z/L
\]
is doubly periodic. Its imaginary mean vanishes by reflection, and we
choose the common angular origin of $f$ to make the real mean zero.
On nonzero Fourier modes invert $\bar\partial$ on this rectangle.
The periods stay bounded above and below, and the Fourier coefficients
of $\bar\partial D_0$ are bounded by $O(r^3)$ times any fixed inverse
power of the frequency. Summation gives $\|D_0\|_\infty=O(r^3)$, up to
both boundaries. This proves~\eqref{real:clock}--\eqref{real:transport}
by evaluation at the marks and~\eqref{real:top}.
\end{proof}

\subsection{From stopped means to classical equations}

\begin{proof}[Completion of the proof of Proposition~\ref{real:pde}]
First take a real test. Suppose a smooth $\varphi$ touches $F$ from
above at $(t,x)$. Lemmas~\ref{real:stop} and~\ref{real:coord} give a
nonnegative mean increment of $\varphi$ for every small regular $r$.
Optional sampling gives $\mathbb E U_\sigma=0$ and
$\mathbb E U_\sigma^2=6\mathbb E\sigma$. By scaling,
$\mathbb E\sigma=c_0r^2$ with $0<c_0<\infty$, since exit at unit
radius takes positive bounded capacity. Thus Taylor expansion gives
\[
 0\le \mathbb E\sigma\,
 \biggl(-\partial_t\varphi+3\partial_i^2\varphi+
       \sum_{j\ne i}K_{ij}(t,x_j-x_i)\partial_j\varphi\biggr)
       +O(r^3).
\]
Here we have returned to the initial angles. The exchange of rims
negates all angular increments and both kernels are odd. The vertical
translation $\ii t$ introduces no angular motion. Divide by
$\mathbb E\sigma$ and let $r\downarrow0$, and use the reverse inequality
for lower tests. As in the proof of
\cite[Proposition~4.1]{OAVoronoi}, the same touching function works
for every $i$. Averaging proves that $F$ solves~\eqref{real:mean} in
the viscosity sense.

We give the regularity argument locally, so it requires no derivative
information at a collision. Take a closed cylinder $[a,b_*]\times Q$
in a lifted chamber with $Q$ a closed cube. Write the mean equation as
$\partial_t u=\lambda\Delta u+d\cdot\nabla u$ with $\lambda=3/N>0$
and $d$ smooth on a neighbourhood. For a smooth uniform approximant $v$
of $F$ on this cylinder, solve the equation with parabolic boundary
data $v$ by putting $u=v+w$, where
\[
 w(t)=\int_a^t P_{t-s}
 \bigl[d(s)\cdot\nabla w(s)+(\lambda\Delta+d(s)\cdot\nabla
                                      -\partial_s)v(s)\bigr]\,\dd s .
\]
Here $P_s$ is the Dirichlet heat semigroup of $\lambda\Delta$ in $Q$.
Convolution with the heat kernel after odd periodic reflection in each
coordinate gives sup norm at most one and gradient bound $Cs^{-1/2}$
on bounded inputs of norm one. The integral therefore gives a contraction
for large $M_0$ in the norm
\[
 \sup_{t,x}\ep^{-M_0(t-a)}\bigl(|w(t,x)|+|\nabla w(t,x)|\bigr)
\]
on functions continuous with continuous spatial gradient and zero
parabolic boundary data. Indeed the Lipschitz constant is bounded by
$C\int_0^\infty \ep^{-M_0 s}(1+s^{-1/2})\,\dd s$. Truncating the
integral just before $t$ and using these bounds on the remainder gives
continuity up to the boundary also for the spatial gradient.
The heat equation makes $u$ an interior distributional solution.

Every locally $L^2$ distributional solution in this cylinder is smooth
in the interior. For a smooth compactly supported cutoff $\chi$ there,
$(1+\partial_t-\lambda\Delta)(\chi u)$ is a sum of $u$ and its first
spatial derivatives with smooth compactly supported coefficients.
In space-time frequencies $(\xi,\omega)$ the inverse symbol gains two
powers of $1+|\xi|+|\omega|^{1/2}$. Multiplication by a smooth cutoff
is bounded in $L^2$ with any fixed power of this weight on the Fourier
side, by convolution with its rapidly decreasing transform and the
triangle inequality. If $u$ locally has $k$ powers in $L^2$, use a
larger cutoff identically one near $\operatorname{supp}\chi$ to see
that the right side has $k-1$ powers. Thus $\chi u$ has $k+1$.
Iteration from $k=0$ and Fourier inversion prove smoothness.

Let $e$ bound the parabolic boundary error $|v-F|$. Compare $F$ with
$u+e+\ve/(b_*-t)$. A positive maximum of their difference must be in
the interior, where the upper-test inequality contradicts strict
positivity of $\partial_t-\lambda\Delta-d\cdot\nabla$ applied to the
comparison function. Use the lower test in the same way and let
$\ve\downarrow0$. As the approximation error tends to zero the
classical solutions tend locally uniformly to $F$, hence pass to the
equation distributionally. The same interior argument gives smoothness
of $F$. Taking $\varphi=F$ in the two inequalities for each switch proves
\eqref{real:one}. Complex tests follow by real and imaginary parts.
\end{proof}

\subsection{Stopping at an isolated collision}

In capacity time $u$ run the angles at equal speed with remaining
modulus $s$, starting at $(t,x)$. While $N>0$ use independent standard
Brownian motions $B_j$ and set
\begin{equation}\label{real:sde}
 \dd s=-N\,\dd u,\qquad
 \dd X_j=\sqrt6\,\dd B_j+
     \sum_{i\ne j}K_{ij}(s,X_j-X_i)\,\dd u .
\end{equation}
We use this process to represent partition expectations. Its construction
requires no joint convergence of physical interfaces.

\begin{proposition}[Deletion and restart]\label{real:collision}
Start with $N>0$ and fix a cutoff $0<s_0<t$.
Up to and including the time $s=s_0$,
the first collision in~\eqref{real:sde}, if one occurs, is almost surely
a single adjacent gap closing on one rim. Delete its endpoints and
update the test as follows.
\begin{itemize}
\item If an open run disappears, restore its terminal as an isolated
block when evaluating the original test on the smaller partition.
\item If a closed run disappears, merge its open neighbours, retaining
both labels on the merged terminal when they are distinct.
\end{itemize}
Perform these operations before imposing exterior joins. On loss of
the last pair on a rim its surviving colour fills the rim.
The value of $F$ is continuous at each such isolated face with the
reduced expectation there, independent of the collision point within
the given slot. Restart the diffusion with the reduced data until
$s=s_0$ or no switches remain, whichever comes first. The initial $F$
is the expectation of the corresponding terminal value at that stop.
\end{proposition}

\begin{proof}
The coefficients are smooth in the chamber, giving a unique diffusion
up to exit or the cutoff. Proposition~\ref{real:pde} makes $F(s,X)$
a bounded local martingale there. We first prove existence of the exit
positions. On a given rim the sums $\sum_j\ep^{\ii kX_j}$, $k\in\Z$,
have bounded drift and quadratic variation rate for fixed counts and
$k$ while $s\ge s_0$. Pairing the two contributions of a cotangent
multiplies its pole by the difference of the differentiated exponentials.
All regular terms are bounded by~\eqref{real:regular}. The interval is
bounded in time, so the finite variation and bounded bracket parts
have limits. By compactness and uniqueness of Fourier coefficients
the limiting sums determine a limiting multiset on each circle.
Each labelled position converges, since eventually its continuous path
is confined to one of arbitrarily small disjoint neighbourhoods of the
limiting points. At a chamber exit before the cutoff at least two
positions on the same rim coincide, by local existence elsewhere.

Suppose a cluster $I$ of $k\ge2$ labels on one rim collapses at a point
separated from the other limits on that rim. Lift in a short arc and
write
\[
 \overline X_I=k^{-1}\sum_{j\in I}X_j,\qquad
 R_I=\sum_{j\in I}(X_j-\overline X_I)^2 .
\]
While the cluster stays in the arc with a fixed positive margin from
the remaining same-rim labels, It\^o's formula gives
\begin{align}
 \dd R_I&=\dd M_I+
 \bigl[6(k-1)+2k(k-1)+O(R_I)\bigr]\,\dd u,\label{real:variance}\\
 \dd[M_I]&=24R_I\,\dd u .\notag
\end{align}
Indeed the Brownian part projects onto $k-1$ mean-free coordinates
and $\dd M_I=2\sqrt6\sum_{j\in I}(X_j-\overline X_I)\,\dd B_j$.
Each internal unordered pair with difference $a$ contributes
$2a\cot(a/2)=4+O(a^2)$. The remaining drift on the cluster is a common
Lipschitz field, since the regular same-rim part includes its zero
diagonal. Subtract its value at $\overline X_I$ to bound the resulting
term by $O(R_I)$. For disjoint clusters the brackets add, also on
opposite rims, because the Brownian motions have disjoint indices.

For $k\ge3$ the constant in~\eqref{real:variance} is at least $24$.
For two disjoint pairs it totals $20$. In either case let $R$ denote
the variance or sum of variances and $c$ this constant. The drift of
$-\log R$ is
\[
 \frac{12-c}{R}+O(1),
\]
bounded above throughout the localization. Start with $R$ bounded away
from zero and stop on reaching $R\le\ve$, leaving the localization or
reaching the cutoff. One may first stop when any gap falls to a small
positive threshold. Since $R$ is bounded above in the chart, the
expectation bound for $-\log R$ gives a probability at most
$C/\log(1/\ve)$ of reaching $\ve$ first, for small $\ve$.
Pass to the chamber exit using the limits just proved. A collapse
there would require reaching arbitrarily small $\ve$ beforehand.
Rational starting times, arcs from a countable base and rational
positive margins and initial lower bounds suffice to capture every
such proposed exit. Hence multiple collisions are excluded, including
at the cutoff. Cyclic order makes the only colliding pair adjacent.

The isolated face limit now follows from the single-collision
comparison~\ref{law:collision}, jointly in the positive modulus and
the separated surviving positions. At two switches the two possible
closing gaps give the two possible surviving colours. Stop the
martingale at shrinking gap thresholds and apply bounded convergence
with this face value. The reduced test retains the original bound,
so the argument can be restarted after each collision, with at most
the initial $N/2$ deletions. A monochrome rim has no drivers and
retains its prescribed colour. If both rims lose all switches, evaluate
the remaining test at the modulus of that last loss.
\end{proof}

For later use, the equations~\eqref{real:one} may be weighted by any
nonnegative numbers. In the stochastic formulation take progressively
measurable locally bounded rates $a_i$ and an evolution defined up to
the stop in question. Use modulus drift $-\sum_i a_i$, angular bracket
rates $6a_j$ with zero cross brackets and drift
$\sum_{i\ne j}a_iK_{ij}(s,X_j-X_i)$ for $X_j$. A common rotation drift
is also allowed since $\sum_j\partial_j F=0$. It\^o's formula again
gives the bounded martingale up to localization inside the chamber.
For such clocks the use of the face values at exit requires separate
control of the collisions.

\subsection{The value after the last deletion}

\begin{lemma}\label{real:zero}
With $N=0$ the terminal expectation extends holomorphically to
$\Re t>0$ and is bounded on $\Re t\ge d>0$ by $C_d\|\Phi\|_\infty$.
It is constant unless both rims are open. In the latter case let $A$
and $B$ be the test values for separate and joined wires, respectively.
Then $F(t)=A+(B-A)p(t)$, where, with $w=\ep^{-t/2}$,
\begin{equation}\label{real:free}
 p(t)=\sqrt{\frac32}\,\ep^{-5t/48}
      \prod_{k\ge1}
      \frac{(1-w^{12k})(1-w^{3k})}{(1-w^{4k})(1-w^{6k})}.
\end{equation}
\end{lemma}

\begin{proof}
With at most one open rim the partition is deterministic. With two
open rims trim a connecting path between its last departure from
one wire and its first subsequent arrival at the other. This gives
a free open crossing, and any such crossing joins the wires. In the
concentric approximation of Lemma~\ref{real:stop} the free sites are
exactly those with centres strictly between the two radii. They form
a connected annulus since the two nested radial-graph boundaries are
separated and all intervening cells are used. Thus the connection
probability in the limit is the free radial crossing probability
$p_B(\ep^{-t},1)$ of Sun, Xu and Zhuang~\cite[Section~1.1, (1.1)]{SXZ}.
Their Theorem~1.1, (1.2)--(1.3), gives for $\alpha=t/(2\pi)$
\[
 p(t)=\sqrt{\frac32}\,
 \frac{\eta(6\ii\alpha)\eta(3\ii\alpha/2)}
      {\eta(2\ii\alpha)\eta(3\ii\alpha)} .
\]
Expanding the eta products gives~\eqref{real:free}, since
$(6+3/2-2-3)/24=5/48$. On $\Re t\ge d$ the products and reciprocal
products converge normally and are bounded by comparison with
$\prod_{k\ge1}(1+\ep^{-dk/2})^2(1-\ep^{-dk/2})^{-2}$.
\end{proof}
\section{Angular heat on the two rims}\label{sec:heat}

For the parabolic argument for cyclic matching characters see
\cite[proof of Lemma~12.3]{Gand}. Here the boundary values at a
collision can be nonzero. We retain their contribution at every
lower number of switches.

The changes of boundary coordinate in Section~\ref{sec:clocks} will
depend on the same random paths that supply the terminal angles.
We therefore need a bound in which we can choose the maps separately
at each angular configuration. We first continue the angular equation
in a weighted space and then take a pointwise supremum by expanding
the two maps in Fourier series.

Write \(t=M\) for the real modulus. Let \(n,m\) be the two even
switch counts and \(N=n+m\). On a rim with \(k>0\) switches use the
labelled chamber
\[
 x_1<\cdots<x_k<x_1+2\pi
 \quad\text{modulo simultaneous translation by }2\pi .
\]
Use \(x\) for the two lists together and write \(i\sim j\) when
the labels belong to the same rim. With \(d(x,y)=|\ep^{\ii x}-\ep^{\ii y}|\)
and \(d_{ij}=d(x_i,x_j)\), put
\[
 W=\sum_{\substack{i<j\\i\sim j}}\log d_{ij},\qquad
 \beta=\frac43,\qquad
 \dd\nu=\ep^{\beta W}\dd^N x,\qquad h=\ep^{-W/3}.
\]
A rim without switches contributes a point of unit mass. We use
\(\nu_k,h_k\) for the factors from a single rim. Let \(F\) denote
the expectation of a test of the terminal partition with sup norm
at most one. Include any fixed exterior identifications in the
test. A pair \(G\) of increasing circle diffeomorphisms acts on
\(x\) by applying the same map to every angle on its rim. We measure
changes of their degree-one lifts in the uniform norm on a common
complex strip, reducing its width when necessary.

\begin{proposition}[Supremum over changes of coordinate]\label{heat:sup}
For a compact interval \(I\subset(0,\infty)\) and a compact family
\(K\) of real analytic pairs \(G\) with a common strip and positive
uniform lower derivative bound on the real circles, the function
\[
                 h(x)F(z,Gx)
\]
continues from real data to a neighborhood \(\mathcal U\) of
\(I\times K\). It is holomorphic along holomorphic parameter
families there. On a sufficiently small such neighborhood,
\begin{equation}\label{heat:compact}
  \left\|\sup_{(z,G)\in\mathcal U}|h(x)F(z,Gx)|\right\|_{L^2(\nu)}
         \le C\ep^{CN^2}.
\end{equation}
For \(K\) the rotation pairs, there are fixed \(a_0,\rho>0\) and
a fixed neighborhood \(\mathcal V\) of \(K\) such that, whenever
\(X>a_0+2\log(2+|Y|)\),
\begin{equation}\label{heat:horn}
 \left\|\sup_{\substack{|z-X-\ii Y|<\rho\\G\in\mathcal V}}
           |h(x)F(z,Gx)|\right\|_{L^2(\nu)}
       \le C\ep^{CN^2}(1+|Y|)^{N/2+1}.
\end{equation}
The constants and neighborhoods are independent of the counts
and test. In \eqref{heat:horn} they can be chosen using only the
strip width. At fixed counts one can use versions defined off one
\(\nu\)-null set, agreeing simultaneously with all real evaluations
and with each other on overlaps.
\end{proposition}

\subsection{Angular operators and the loss of two switches}

We use the one-circle spectral realization of
\cite[\S\S5.1--5.2]{Sphere} at \(\kappa=6\). For \(N>0\) set
\begin{equation}\label{heat:op}
 D=-\frac3N(\Delta+\beta\nabla W\cdot\nabla),\qquad
 A=\frac{n(n^2-1)+m(m^2-1)}{12N},\qquad H=D+A .
\end{equation}
Writing \(H_k\) for the single-rim choice \((k,0)\), the operator
\(H\) is the sum of \(nH_n/N\) and \(mH_m/N\) on the two factors,
omitting empty rims. In particular \(A\ge cN^2\), by convexity
of the cube for \(N\ge4\) and directly at \(N=2\).

We recall the core and the heat estimates used below. In each
cyclic character \(\ell\) on a rim of size \(k\), \(0\le\ell<k\),
use symmetric Laurent polynomials in the \(\ep^{\ii x_j}\)
multiplied by \(\ep^{\ii\ell\sum_j x_j/k}\). Removing this phase
makes the function invariant under change of the first label.
The orbit sums are triangular under \(D_k\) and orthogonalization
gives a complete eigenpolynomial system
\cite[proof of Lemma~5.2]{Sphere}. We use its spectral closure
and the tensor core for two rims. The reference diffusion of
generator \(-D_k\) is conservative. Its heat kernel is smooth
through the labelled faces at positive times, and
\begin{equation}\label{heat:one}
 \|\ep^{-sH_k}\|_{L^1(\nu_k)\to L^2(\nu_k)}
       \le \ep^{Ck^2/s}\qquad (0<s\le1)
\end{equation}
by the same lemma. The measure here retains its full mass.
The identities
\[
 \Delta W=-2\sum_{\substack{i<j\\i\sim j}}d_{ij}^{-2},\qquad
 |\nabla W|^2=-\Delta W-NA
\]
follow by differentiating the log chords and applying the Laplacian
to the Vandermonde alternant on each rim. Thus \(Hh=0\) in the
interior. The boundary term in this identity will account for every
loss of switches.

Averaging the individual equations in~\ref{real:pde} gives
\[
 \partial_t F
  =\frac3N\left(\Delta+\frac23\nabla W\cdot\nabla\right)F
       + b(t,x)\cdot\nabla F .
\]
For \(\Re t\ge\delta>0\), the analytic regular part \(b\) satisfies
on a fixed angular strip
\begin{equation}\label{heat:regular}
 |b_i|+|\partial_i b_i|\le E,\qquad
 |b_i-b_j|\le E|\sin((x_i-x_j)/2)|\quad(i\sim j),
\end{equation}
with \(E=C_\delta\), and \(E=C\ep^{-\Re t}\) at large real part
on a fixed strip. At \(N=0\) we use \(U=F\) and the bounded
holomorphic continuation on each such half-plane from~\ref{real:zero}.

For \(N>0\) set \(U=hF\). A slot \(i\) is any cyclic gap on a
nonempty rim. Write \(U_i=h_{\rm low}F_i\) after deleting its two
ends and applying the rule of~\ref{real:collision}. A vanishing
open run is isolated before exterior joins, and a vanishing closed
run joins its open neighbors. When a rim loses its last two
switches it retains the surviving color. Given the survivors \(u\),
let \(\iota_i(u,y)\) insert the repeated angle \(y\) in the
interval \(I_i(u)\) prescribed by the labels, with the cyclic lift
at the seam. At count two there are two faces, each with the
whole circle for \(I_i(u)\).

Use stars for bilinear transposes with respect to the indicated
measures at the two levels. In weak form we have
\begin{align}
 \partial_t U+HU &= BU+\sum_i C_i U_i, \label{heat:loss}\\
 B^*v &=-b\cdot\nabla v-(\operatorname{div} b+b\cdot\nabla W)v,
       \label{heat:drift}\\
 C_i^*v(u)&=\frac2N\int_{I_i(u)}v(\iota_i(u,y))
              \prod_{j}d(y,u_j)^2\,\dd y . \label{heat:slot}
\end{align}
The product runs over survivors on the affected rim. In the
interior, conjugating the drift gives
\(b\cdot\nabla+(b\cdot\nabla W)/3\). Transposition subtracts
\(\beta b\cdot\nabla W\) from the multiplication term, giving
\eqref{heat:drift}.

To verify \eqref{heat:slot} we adapt the cutoff in
\cite[proof of Lemma~5.3]{Sphere}. Use compactly supported time
tests in \(t>0\) and multiply the angular test \(v\) by one
\(\chi(g/\ve)\) for each cyclic gap \(g\), where \(\chi\) rises
smoothly from zero to one between 1 and 2. Transfer the derivatives
to the test. Near an isolated shrinking gap with midpoint \(y\),
the leading measure in \(h\,\dd\nu=\ep^W\dd^N x\) is
\[
 g\,\dd g\,\dd y\,h_{\rm low}(u)\,\dd\nu_{\rm low}(u)
                      \prod_j d(y,u_j)^2 .
\]
The gap and midpoint change has unit Jacobian. The leading terms
from \(-H\) acting on the cutoff are
\[
 \frac6N\left(\frac{\chi''(g/\ve)}{\ve^2}
           +\frac{\beta\chi'(g/\ve)}{\ve g}\right).
\]
Integration gives \(6(\beta-1)/N=2/N\). The isolated limit of
\(F\) is \(F_i\) independently of \(y\) in the slot. All remaining
terms with a cutoff derivative at this isolated gap contribute
\(O(\ve)\) after integration away from other faces.

On a differentiated slab the other gaps are at least \(\ve\), so
second derivatives and cotangent terms cost \(O_N(\ve^{-2})\).
The integral of \(g\,\dd g\) absorbs this cost. Requiring a
second gap to be at most \(r\) gains \(O_N(r)\) by using independent
gap coordinates, omitting a largest gap on each rim. At count
two the two slabs on that rim are disjoint for small \(\ve\).
Send \(\ve\) and then \(r\) to zero. This proof uses only values
of \(F\) at isolated faces. It applies to smooth moving tests
having \(\partial_i v-\partial_j v=O_v(d_{ij})\) on each rim,
as do the core tests, including at the cyclic seam.

We use the graph norm \(\|Hv\|_2\) on \(\mathcal G=\operatorname{Dom}H\)
in \(\cH=L^2(\nu)\). A useful stronger trace estimate on a single
rim is, for \(7/12<\alpha<1\),
\begin{equation}\label{heat:trace}
  \|C_i^*|v|\|_{L^2(\nu_{k-2})}
       \le \ep^{C_\alpha k}\|H_k^\alpha v\|_{L^2(\nu_k)} .
\end{equation}
Indeed \eqref{heat:slot} at \(N=k\) is the trace in
\cite[Lemma~5.5]{Sphere}, since \(\kappa(\beta-1)=2\) and
\(3\beta/2=2\). That estimate is for an absolute value inside
the integral on the core, so it allows any bounded multiplier
there at the cost of its supremum. For a rim of size \(k\) in the
product, \eqref{heat:slot} includes an extra factor \(k/N\).
Use \(H_k\ge c k^2\), integrate over the other rim, and use
\(\|(k/N)H_k v\|_2\le\|Hv\|_2\) by the joint spectral resolution.
The resulting absolute trace bound is \(\ep^{CN}\|Hv\|_2\).

The energy identity
\(\|\nabla v\|_2^2=(N/3)\|D^{1/2}v\|_2^2\) gives
\begin{align}
 \sqrt N\|\nabla v\|_2+N^2\|v\|_2 &\le C\|Hv\|_2,\label{heat:energy}\\
 \|B^*v\|_2 &\le CE\big(N\|H^{1/2}v\|_2+N^2\|v\|_2\big).
 \label{heat:B}
\end{align}
For the last bound pair the cotangents in \(b\cdot\nabla W\)
and apply \eqref{heat:regular} to each difference.
Finally \(\|hF\|_2\le\ep^{CN^2}\) on real data, since
\(h^2\dd\nu=\ep^{2W/3}\dd^N x\) and \(d_{ij}\le2\).

\subsection{Moving both angular coordinates}

On each rim take a lift \(g_r(x)=x+r a(x)\), \(0\le r\le1\),
with a separate periodic function \(a\) for each rim. Denote the
maximum of the two \(C^3\) norms by \(\eta\). We first use real
functions with \(\eta\) small. Along \(z=z_0+rZ\) pull \(U\) back
as a density, writing
\[
 u(r,x)=J_\nu(g_r)(x)U(z,g_r x),\qquad
 J_\nu(g)\,\dd\nu=g^*(\dd\nu).
\]
Thus the test \(v\) becomes \(v\circ g_r^{-1}\). We give the
estimates for this change, extending the disk automorphisms of
\cite[Lemma~5.7]{Sphere} to arbitrary small periodic motions.

For \(g=g_r\) the quotient
\[
 R_g(x,y)=\frac{\sin((g(x)-g(y))/2)}{\sin((x-y)/2)}
\]
is \(1+O(\eta)\), with first derivatives \(O(\eta)\), by divided
differences in a shortest lift. The quotient extends through the
diagonal and across the cyclic seam. We have
\[
 J_\nu(g)=\prod_i g'(x_i)
      \prod_{\substack{i<j\\i\sim j}} R_g(x_i,x_j)^\beta,
 \qquad
 \frac{h(gx)}{h(x)}
      =\prod_{\substack{i<j\\i\sim j}} R_g(x_i,x_j)^{-1/3}.
\]
Both products and their inverses have bound \(\ep^{C\eta N^2}\)
on the complex \(C^3\) ball, by logarithms about one. At a loss
the lower density already contains all survivor Jacobians. Changing
the insertion variable to \(g(y)\) leaves the multiplier
\[
               g'(y)\prod_j R_g(y,u_j)^2
\]
in \eqref{heat:slot}, with the same real interval of integration.
It costs at most \(\ep^{CN}\), so the transformed trace still
has norm at most \(\ep^{CN}\) from the graph to the lower angular
space. Only the chords incident to the insertion incur this cost.

Put \(c_i=g'(x_i)^{-2}\) and
\(\operatorname{div}_\nu X=\operatorname{div}X+\beta\nabla W\cdot X\).
Write \((c\nabla v)_i=c_i\partial_i v\). The transformed operator
on tests is
\begin{align*}
 H_g v&=(H(v\circ g^{-1}))\circ g\\
 &=Av-\frac3N\left(
       \operatorname{div}_\nu(c\nabla v)
        +\sum_i c_i\,\partial_i\log J_\nu(g)\,\partial_i v\right).
\end{align*}
Each derivative of the logarithm has size at most \(C\eta N\).
The resulting drift after multiplication by \(3/N\) is bounded
by \(C\eta\|Hv\|_2\) in angular norm, by \eqref{heat:energy}.

For the divergence use the identity from the proof of
\cite[Lemma~5.7]{Sphere}, here with pairs restricted to one rim
at a time,
\[
 \|\operatorname{div}_\nu X\|_2^2
   =\int\left(\sum_{i,j}\partial_j X_i\,
                  \overline{\partial_i X_j}
      +\beta\sum_{\substack{i<j\\i\sim j}}
             \frac{|X_i-X_j|^2}{d_{ij}^2}\right)\dd\nu .
\]
Two integrations by parts give the first sum and the Hessian of
\(-\beta W\) gives the second. For \(X=\nabla v\) or
\((c-1)\nabla v\) on the core, \(X_i-X_j=O_v(d_{ij})\) on the
same rim. The divergences stay bounded and boundary terms at
minimum gap \(\ve\) vanish with the weight \(\ve^\beta\).
For \(X=\nabla v\) the first sum is the squared Hessian norm,
and the left side is \(N^2\|Dv\|_2^2/9\). For
\(X=(c-1)\nabla v\) bound the first sum by \(|\nabla X|^2\)
and use \(|c_i-c_j|\le C\eta d_{ij}\) in the second. The result is
\[
 \|\operatorname{div}_\nu((c-1)\nabla v)\|_2^2
   \le C\eta^2\big(N^2\|Dv\|_2^2+N\|\nabla v\|_2^2\big).
\]
Consequently \(\|(H_g-H)v\|_2\le C\eta\|Hv\|_2\).
The moving test contributes
\(-\sum_i(a/g_r')(x_i)\partial_i v\), also bounded by
\(C\eta\|Hv\|_2\). The transformed \(B^*\) obeys \eqref{heat:B}
with a changed constant. Indeed the derivatives of \(v\) acquire
only the inverse first derivatives of \(g\), and the cotangent
cancellation at \(gx\) uses \eqref{heat:regular} there.

Inverse composition at real parameters preserves the first derivative
cancellation of core tests, so the cutoff proof of \eqref{heat:loss}
applies directly. The coefficient formulas extend holomorphically on
each finite-dimensional complex motion family in the small ball.
The uniform estimates on the core extend to the graph by closure
and give holomorphic operators there by Cauchy's formula. We will
solve with these coefficients before evaluating the continuation
of \(F\).

\subsection{Complex duration and the terminal norm}

We adapt the successive evolutions in \cite[Lemma~8.3]{Sphere}
and \cite[\S\S5.6--5.7]{Disk}. We need an estimate independent
of the number of Fourier coefficients of the motion. Another issue
at small positive modulus is the size of the regular drift. We
control it with a single exponential weight shared by all counts.

Fix \(q=\Re Z>0\). Use \(L^2\) in \(0\le r\le1\) with values in
\(\cH\) for the solution and in the bilinear dual of the graph
for the sources. For \(L\ge0\) weight both norms by
\(\ep^{-Lr}\) and use \(\|(H+L/q)v\|_2\) for the graph norm.
Denote the resulting solution and source spaces by
\(\mathcal X_L,\mathcal Y_L\). The forward convolution
\[
 (\mathcal K_Z f)(r)=\int_0^r \ep^{-(r-s)ZH}f(s)\,\dd s
\]
has norm at most \(1/q\) from \(\mathcal Y_L\) to \(\mathcal X_L\).
Indeed at eigenvalue \(\lambda\) the weighted kernel has integral
at most \((L+q\lambda)^{-1}\), and the graph factor is
\(\lambda+L/q\). The free initial evolution costs at most the
angular norm of its datum. The norms with different fixed positive
\(q\) are equivalent for local holomorphy.

Write the equation on each nonempty level as
\[
 (\partial_r+ZH)u=\mathcal R u+Z\sum_i C_{i,g_r}u_i ,
\]
where \(C_{i,g_r}\) is the transpose of the transformed trace
and \(u_i\) is the lower density. The terms in \(\mathcal R\)
from the heat operator and test velocity have combined norm at
most \(C(1+|Z|)\eta\) from \(\mathcal X_L\) to \(\mathcal Y_L\).
For \(L>0\), \eqref{heat:B} bounds the contribution of \(b\) by
\begin{equation}\label{heat:shift}
       C|Z|E\big(N\sqrt{q/L}+N^2q/L\big),
\end{equation}
using the spectral bounds on \(H^{1/2}(H+L/q)^{-1}\) and
\((H+L/q)^{-1}\). At \(L=0\) use \(A\ge cN^2\) to get
\(C|Z|E\). Whenever \(\|\mathcal R\|\le q/2\), inversion of
\(1-\mathcal K_Z\mathcal R\) costs at most two. The convolutions
are holomorphic for \(q>0\), first on finite projections and then
by density and the local bounds. Thus the inversion gives
holomorphic solutions by induction from \(N=0\). On real data,
testing the weak equation against each eigenmode gives the same
Volterra formula, with the initial trace fixed by interior
continuity and dominated convergence. Uniqueness identifies the
constructed solution with the real density.

\paragraph{Bounded durations.}
For \(t\in I\) choose \(z_0=t-s\) with \(0<s<\min I/2\)
fixed and \(|Z-s|<s/2\). Make the motion small depending on
\(s\). For initial count \(N_0>0\) take \(L=M_0N_0^2\) at
every level. A sufficiently large fixed \(M_0\) makes
\eqref{heat:shift} small enough for inversion at all \(N\le N_0\).
Each loss then costs at most \(C\ep^{CN}\) after convolution
and inversion. A chain has at most \(N_0/2\) losses and the sum
of its counts is \(O(N_0^2)\). Branching into at most \(N\)
choices per loss also costs at most \(\ep^{CN_0^2}\).
Each chain ends at one initial datum or at the bounded
zero-switch solution. Undoing the time weight once, at cost
\(\ep^{M_0N_0^2}\), gives
\begin{equation}\label{heat:integrated}
                     \|u\|_{\mathcal X_0}\le C\ep^{CN_0^2}.
\end{equation}

\paragraph{Endpoint estimate.}
The Volterra formula at \(r=1\) gives a holomorphic endpoint
\(P(Z,a)\) initially in \(\mathcal G^*\), by Cauchy--Schwarz
in time and boundedness of the semigroup on this space.
Rescaling the equation and using uniqueness gives
\(u(r)=P(rZ,ra)\) for almost every \(r\) close to one.
For a moving step replace \(a\) by \(wa\) using one complex
scalar \(w\) near one for both maps together. For the stationary
step below omit \(w\). In either case let \(\xi\) denote the
resulting parameter tuple. Write \(u_\xi\) for the solution
and \(P(\xi)\) for its endpoint.

Choose a fixed small polydisk \(B\) about the desired \(\xi\)
and a concentric enlargement \(B'\) within the estimates.
For \(1-\gamma<r<1\) we have \(B\subset rB'\), where
\(\gamma\) is a fixed small constant for bounded steps and
\(c/(1+|Z|)\) for a long stationary step. For a finite spectral
projection \(P_J\) on the angular space, submean followed by
the change of variables \(\xi'=r\xi''\) gives
\begin{align*}
 \|P_J P(\xi)\|_2^2
  &\le C\int_B \|P_J P(\xi')\|_2^2\,\dd\xi'\\
  &\le \frac C\gamma\int_{B'}\int_{1-\gamma}^1
           \|P_J u_{\xi''}(r)\|_2^2\,\dd r\,\dd\xi'' .
\end{align*}
Here the disk measures are planar Lebesgue products. The dimension
is at most two over \(\C\) for every choice of \(a\). Increasing
the projections gives an angular endpoint with an extra factor
\(C\gamma^{-1/2}\) in norm. Local boundedness and holomorphy
of all projections give strong holomorphy in \(\cH\).
This proves the required endpoint estimate for
\eqref{heat:integrated} and permits a restart at complex time.

\paragraph{Large imaginary durations.}
Set \(z_0=X-2\). Evolve first with \(a=0\) for duration \(Z\)
in a fixed small disk about \(1+\ii Y\). We may include disks of
the same radius along the segment from \(1\) to \(1+\ii Y\)
and its conjugate. Take \(L=0\). The drift perturbation has norm
at most \(C|Z|\ep^{-z_0}\), uniformly small in the region of
\eqref{heat:horn} on increasing \(a_0\). There is one additional
factor \(C(1+|Y|)\) per loss, including a loss to zero switches,
from the coefficient \(Z\). Thus for each starting count \(k\)
the endpoint after this step is bounded by
\[
                   C\ep^{Ck^2}(1+|Y|)^{k/2+1/2}
\]
in angular norm. The half power comes from the endpoint estimate.

Restart every level at \(z_0+Z\) for duration \(Z'\) close to one.
Use the motion \(g_r\) only in this second step, keeping \(L=0\).
Both \(C|Z'|\ep^{-\Re(z_0+Z)}\) and \(C(1+|Z'|)\eta\)
are small. All slot and endpoint costs now have the bounded-duration
estimates. Each chain uses at most one datum from the first step,
at a count \(k\le N_0\), so the power of \(1+|Y|\) in the result
is at most \(N_0/2+1/2\).

The endpoint depends on \(Z,Z'\) through their sum. Indeed the
difference of the corresponding partial derivatives vanishes on
real rectangles by the real equation and hence throughout by
holomorphic uniqueness, first for real motions and then in their
complex parameters. We take convex duration domains symmetric
about the real axis, leaving room for the endpoint disks. The
fibers of addition are connected. The translated sum domains for
different real anchors are also convex and symmetric, so any
nonempty overlap meets the real axis and the values agree there
by the same argument. This gives continuation on fixed disks about
\(X+\ii Y\), with uniform slack on increasing \(a_0\).

At the endpoint multiply the density by
\(J_\nu(g_1)^{-1}h(x)/h(g_1 x)\). This recovers \(h(x)F(z,g_1 x)\)
on real data and costs at most \(\ep^{CN_0^2}\) throughout.
We have now obtained the bounds in \eqref{heat:compact} and
\eqref{heat:horn} for the angular norm at each parameter value
in a finite-dimensional motion family.

\subsection{A common bound for all analytic maps}

We finish the proof of Proposition~\ref{heat:sup}. Cover \(K\)
by finitely many patches centered at real pairs \(G_0\). On a
smaller common strip each center has an analytic inverse near
the real circles by compactness and the derivative lower bound.
Write \(G=(\mathrm{id}+a)\circ G_0\). On shrinking the patches,
\(a\) is uniformly small on a strip of fixed positive width.
The real substitution \(x\mapsto G_0x\), including the ratio
\(h(x)/h(G_0x)\), costs at most \(\ep^{CN^2}\) in angular norm.
Indeed the center derivatives and the chord ratios are bounded
above and away from zero on the real circles. In the late region
we can take all centers to be rotations.

On each rim expand the periodic \(a\) in constants, sines and
cosines, with complex coefficients. On a slightly smaller strip
the Fourier coefficient bounds take the form
\(\ve\ep^{-\sigma j}\) at frequency \(j\ge0\), for fixed
\(\sigma>0\) and arbitrarily small fixed \(\ve\) after reducing
the patches. In any finite selection of the coordinates use
Cauchy disks of radii \(\ve_0\ep^{-\sigma j/2}\). These lie
in the small \(C^3\) ball for sufficiently small \(\ve_0\),
since \(\sum_{j\ge0}(1+j)^3\ep^{-\sigma j/2}<\infty\).
Use also a time disk and reduce its radius by half for the
desired supremum.

The \(L^2(\nu)\)-valued Taylor coefficients for each finitely
supported multiindex agree as we enlarge the selection, by setting
the new coordinates equal to zero. Choose measurable representatives
of these countably many coefficients. Cauchy's inequalities bound
the sum of their angular norms times the corresponding smaller
polyradii to their powers by the preceding bound times
\[
  2\prod_{j\ge0}
        \left(1-\frac{\ve}{\ve_0}\ep^{-\sigma j/2}\right)^{-4}
              <\infty,\qquad 0<\ve<\ve_0 .
\]
There are at most four coordinates per frequency on the two rims.
Thus the sum of the absolute Taylor majorants is in \(L^2(\nu)\)
and controls the supremum pointwise outside one null set. Normal
convergence there gives holomorphy along holomorphic families of
maps and times. This is where the analytic strip for the maps
enters the pointwise estimate.

For real times and real motions with finite Fourier support, the
angular solution agrees almost everywhere with \(h(x)F(z,Gx)\).
First take a countable dense set of these parameters, using
the time disks centered on the real axis. Interior
continuity of the physical expectation and approximation by real
Fourier truncations give equality simultaneously on the real
patch. For agreement between patches, use balls of periodic lift
differences on a common narrower strip with room for the preceding
Fourier estimates. Adjust lifts by multiples of \(2\pi\) on each
overlap. Intersections of the balls about real centers are convex
and invariant under complex conjugation with reflection of the
strip. Each nonempty intersection therefore meets the real slice.
Holomorphic uniqueness on finite-dimensional slices in the map
variables, followed by Fourier approximation with strip width to
spare, gives agreement in angular norm. For time use the convex
symmetric domains above, continuing from the real intervals before
restricting to the small disks used for the estimates.

Choose a countable cover by time disks. On each overlap use a
countable dense parameter set and then continuity to obtain
pointwise agreement off a common null set. For the maps the
bounded families on the wider strip are separable in the narrower
strip norm by Fourier approximation. At fixed counts only finitely
many terminal partition indicators are needed to choose a common
exceptional set for all tests. The estimates themselves apply
directly to each test of norm at most one.

Finally a compact interval needs only finitely many time disks,
and each local disk in \eqref{heat:horn} can be covered by a
bounded number of smaller disks of fixed radius. The finitely many
rotation patches may be chosen with overlapping margins. Along
a holomorphic family one can change patches locally and use the
sum of their majorants, at a cost independent of the counts and
of the location in the late region. This proves
\eqref{heat:compact} and \eqref{heat:horn}. In particular, when
a random choice of maps and modulus is correlated with the angles,
the same majorant can be integrated against the marginal angular
law after the smoothing in Section~\ref{sec:clocks}.
\section{Independent clocks for the two ends}\label{sec:clocks}

For a change of clock between radial and annular exploration see
\cite[Theorem~1.1(i)]{ZhanAnn}. Boundary differentiation in this
argument requires care, as observed in
\cite[Remark~2.9 and Section~6.1]{CFS}. See also the treatment by
reflection in \cite[Lemma~12.2]{Gand}. We derive the needed
boundary terms below. We use two independent capped disks
and will need uniform estimates after averaging.

The angular estimate~\ref{heat:sup} controls an integral over the
switch positions.  In a sewing problem the two ends may come with
\emph{prescribed} switches, even arbitrarily close together.  We
smooth each list by running a short clock in its own capped disk.
This gives the same distribution of disk histories for all lengths
and twists.  The price is that the annulus in which we must evaluate
the answer now depends on both histories.  We first state the
resulting estimate for a single pair of ends.

In the coordinates of Section~\ref{sec:weld}, prescribe two simply
connected caps $\Omega_i$ with
\[
 \{|z_i|<u_i\}\subset\Omega_i\subset\{|z_i|<R_i\},
 \qquad 0<u_i<R_i<\infty,\qquad i=1,2.
\]
Use the centered disk maps with positive derivative.  Prescribe in
each disk a cyclic list of distinct switches with the colors and
terminal labels, or a single color if the list is empty.  Let $N_0$
be the total number of switches.  Fix a complex test $J$ of the open
terminal partition with $|J|\le1$.  It may include arbitrary fixed
exterior identifications.  Write $\omega$ for these data, held fixed
as we vary
\[
 z_1z_2=q=\exp(-\tau+\ii\theta).
\]
Let $f_\omega(\tau,\theta)$ be the real-parameter expectation of
$J$ in the resulting annulus.

\begin{proposition}[A prescribed pair of records]\label{clocks:bound}
The following continuations of $f_\omega$ are jointly holomorphic
in $\tau,\theta$ and $2\pi$-periodic in $\theta$.  Their domains
and bounds are uniform in the caps with the given inclusions and
in the lists and tests, with the indicated dependence on $N_0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $I\subset(0,\infty)$ be a compact interval with
$\max_{\tau\in I}e^{-\tau}<u_1u_2$.  For every $\eta>0$ there is a
complex neighborhood of $I$ times a strip about the real twist
circle on which
\begin{equation}\label{clocks:compact}
 |f_\omega(\tau,\theta)|\le C_\eta\exp(\eta N_0^2).
\end{equation}
The neighborhood and $C_\eta$ may depend on $I$ and the radii.
\item Allow the radii to depend on a parameter $D$.  There are
$C,\epsilon>0$ independent of $D$ and $A_D,C_D$ such that for
$\tau=X+\ii Y$,
\begin{align}
 X &> A_D+2\log(2+|Y|),\qquad |\Im\theta|<\epsilon,
       \nonumber\\
 |f_\omega(\tau,\theta)|
    &\le C_D\exp(C N_0^2)(2+|Y|)^{N_0/2+1}.
       \label{clocks:late}
\end{align}
\end{enumerate}
\end{proposition}

The two bounds will be used with different tails for the number of
switches.  For a fixed positive clearance we can afford an arbitrarily
small quadratic cost by narrowing the neighborhood.  At large depth
we can put more disjoint bands in each end, changing the radii.
There we need a quadratic cost fixed before choosing the number of
bands.

\subsection{A clock in a single disk}

When a disk has $k>0$ switches, run its angles $a_i$ by
\begin{equation}\label{clocks:diffusion}
 \dd a_i=\sqrt{6/k}\,\dd B_i+
       \frac1k\sum_{j\ne i}\cot\frac{a_i-a_j}{2}\,\dd s
\end{equation}
with independent standard Brownian motions.  Delete the pair at
the first collision and restart with the new count.  Freeze the disk
when the count reaches zero.  A history in the following estimate
specifies the successive slots of deletion up to the indicated
time, leaving their times and locations unobserved.

Use the single-rim notation $h_k=e^{-W/3}$,
$\dd\nu_k=e^{4W/3}\dd^k a$ and
\[
 H_k=-\frac3k\left(\Delta+\frac43\nabla W\cdot\nabla\right)
                +\frac{k^2-1}{12}
\]
from Section~\ref{sec:heat}.  Here $k$ counts switches, twice
the pairing count in \cite[\S5]{Sphere}.

\begin{lemma}[Smoothing from fixed angles]\label{clocks:smoothing}
Almost surely each deletion occurs at an isolated face.  No deletion
time has an atom at a finite time.  From any $k_0$ distinct initial
switches, at time $0<S\le1$ the angular law restricted to a history
$\gamma$ ending at $k>0$ is $h_k p_\gamma(S)\,\dd\nu_k$, where
\begin{equation}\label{clocks:norm}
 \sum_{\gamma:\,k>0}\|p_\gamma(S)\|_{L^2(\nu_k)}
       \le \exp(C k_0^2/S).
\end{equation}
Histories ending at zero have total mass at most one.
\end{lemma}

\begin{proof}
We derive the exit law for \eqref{clocks:diffusion} and then use
the smoothing argument of \cite[Proposition 5.6]{Sphere} at time
$S$.  In this diffusion every adjacent slot can be lost.

Local smoothness gives the process up to its first approach to the
boundary.  At a finite exit the sums $\sum_j e^{\ii l a_j}$,
$1\le l\le k$, have limits.  Their noise coefficients are bounded,
and in their drifts the difference of two differentiated exponentials
cancels each cotangent pole.  The sums determine the limiting
multiset.  For disjoint neighborhoods of the distinct limits each
label eventually stays in one neighborhood by continuity.  Taking
arbitrarily small neighborhoods gives convergence of each label.

For an interior start $a$ put
\[
 q_s(a,z)=\frac{e^{-sH_k}(a,z)}{h_k(a)},
\]
with the kernel taken relative to $\nu_k$.  The law at time $s$
before the first loss is $q_s(a,z)h_k(z)\,\dd\nu_k(z)$.  Indeed,
$H_k h_k=0$ in the chamber and $-h_k^{-1}H_k(h_k\,\cdot\,)$ is the
generator $\mathcal L$ of \eqref{clocks:diffusion}.  For the
conservative diffusion of \cite[Lemma 5.2]{Sphere} the likelihood
up to a positive minimum gap is
$e^{-s(k^2-1)/12}h_k(a(s))/h_k(a)$ at the stopped time.
Remove the gap cutoff on survival by monotone convergence.

Write $C_i^*$ for the single-rim slot operator of
Section~\ref{sec:heat}, inserting two copies of an angle in the
gap left by the deleted pair.  The first deletion in slot $i$, with
time $s$ and survivors $u$, has measure
\begin{equation}\label{clocks:exit}
 h_{k-2}(u)\big(C_i^*q_s(a,\cdot)\big)(u)\,\dd\nu_{k-2}(u)\,\dd s .
\end{equation}
To see this, take a smooth test $\varphi(s,z)$ supported at compact
positive times near an isolated face, constant in the normal
direction close to the face.  Its generator is bounded.  Dynkin's
formula up to the first exit gives the integral of
$q_s h_k(\partial_s+\mathcal L)\varphi$ against $\dd\nu_k\,\dd s$
for the expected exit value.  Move the time derivative to $q_s$,
using $\partial_s q_s=-H_kq_s$.  With $\dd^k z$ as reference measure
the difference
\[
 e^W\big(\varphi H_kq_s+q_s\mathcal L\varphi-H_k(q_s\varphi)\big)
     =\frac6k\operatorname{div}(e^W q_s\nabla\varphi)
\]
integrates to zero.  The kernel is smooth up to the labelled faces
for positive times and $e^W$ vanishes linearly at an isolated gap.
We are left with $\int h_k H_k(q_s\varphi)\,\dd\nu_k\,\dd s$.

Use the flux calculation of Section~\ref{sec:heat} with constant
measurement, the all-slot version of \cite[Lemma 5.3]{Sphere}.
For smooth $v$ with the normal derivative cancellation it gives
\[
 \int h_k H_k v\,\dd\nu_k
   =\sum_i\int h_{k-2}\,C_i^*v\,\dd\nu_{k-2}.
\]
For $v=q_s\varphi$ the slot integral evaluates $\varphi$ at the
repeated angle $y$, with weight
$(2/k)\prod_j |e^{\ii y}-e^{\ii u_j}|^2\,\dd y$.
This proves \eqref{clocks:exit} on isolated faces, including the two
separate full-circle slots for $k=2$.  Taking $v=q_s$ shows that the
sum of these measures has time density
$-\partial_s\int h_k q_s\,\dd\nu_k$.  This accounts for all lost
survival mass.  There are no further exits at multiple collisions
or atoms in time.  Conditional restart gives the same assertions for
successive deletions.

For the empty sequence of deletions $p_\gamma(s)=q_s(a,\cdot)$.
For a history ending with slot $i$ write $\gamma^-$ for its parent,
with $k+2$ switches left.  For $0<b<s$,
\begin{equation}\label{clocks:propagate}
 p_\gamma(s)=e^{-(s-b)H_k}p_\gamma(b)+
   \int_b^s e^{-(s-u)H_k}C_i^*p_{\gamma^-}(u)\,\dd u ,
\end{equation}
omitting the integral at the initial count.  The factor $h_k$ in
\eqref{clocks:exit} cancels the denominator in the next transition,
and the kernel is symmetric.

Here are the bounds justifying this recursion, with
$7/12<\alpha<1$ fixed.  We use
\[
 \|e^{-vH_k}\|_{1\to2}\le e^{C k^2/v}\quad(0<v\le1),
 \qquad
 \|C_i^* g\|_2\le e^{C k}\|H_k^\alpha g\|_2
\]
from \cite[Lemmas 5.2 and 5.5]{Sphere}.  The trace estimate there
depends only on the inserted pair and the weights, the same here in
every slot.  Since $h_k\ge e^{-C k^2}$, the law in any history
divided by $h_k$ has mass at most $e^{C k^2}$.  Split the arrivals
at time $s/2$.  The measure already present then is smoothed by the
remaining positive time, using the kernel bound also for measures.
For later arrivals apply the parent's trace bound and
$\|H_k^\alpha e^{-vH_k}\|_{2\to2}\le C v^{-\alpha}$.
By induction the norms $\|H_k^\alpha p_\gamma(s)\|_2$ are locally
bounded away from time zero for fixed $k_0$.  In particular the
integral in \eqref{clocks:propagate} converges in the fractional
domain and its trace can be taken through the mixture.  This proves
the recursion successively for all histories.

To keep track of the count, suppose $k_0>0$ and set
\[
 Z(s)=\max_{\gamma:\, k>0}
       e^{-K k_0(k_0-k)}\|H_k^\alpha p_\gamma(s)\|_2 .
\]
Fix $0<s_0<s\le S$, and put
\[
 r=s-s_0,\qquad
 \delta=\frac{r^2}{8L k_0^2},\qquad
 \Lambda=\frac{25L k_0^2}{r^2}.
\]
At $H_k\le\Lambda$ each weighted norm is bounded by
\[
 \Lambda^\alpha e^{r\Lambda/100}
      \|e^{-rH_k/100}p_\gamma(s)\|_2
       \le e^{L k_0^2/(2r)}
\]
for $L$ large absolute, by the mass and heat bounds and
$r\Lambda/100=L k_0^2/(4r)$.  Above $\Lambda$ restart
\eqref{clocks:propagate} at $s-\delta$.  The initial term costs
$e^{-\delta\Lambda}$ and the integral gains the ratio of child to
parent weights.  Thus the high part is bounded by
\[
 \left(e^{-25/8}+C e^{-2K k_0+C k_0}\delta^{1-\alpha}\right)
      \sup_{s-\delta\le u\le s}Z(u).
\]
Choose $K$ so the bracket is at most $1/4$.  In taking the supremum
of $e^{-L k_0^2/(s-s_0)}Z(s)$ over $s_0<s\le S$, moving back by
$\delta$ costs at most $e^{1/4}$ since
$2L k_0^2\delta/r^2=1/4$.  The supremum is finite by local
boundedness and hence at most two by absorption.  Let $s_0\downarrow0$
and undo the weights at $S$.  Since $H_k\ge1/4$ and there are at
most $\exp(C k_0\log(k_0+1))$ histories, this proves
\eqref{clocks:norm}.
\end{proof}

\subsection{Following the annulus while the disks evolve}

Run \eqref{clocks:diffusion} independently on the two caps, both
with elapsed time $s$.  Lemma~\ref{clocks:smoothing} and independence
exclude simultaneous deletions.  At every deletion reduce the test
by the collision rule~\ref{real:collision}.  A disappearing open run
is isolated and a disappearing closed run joins its open neighbors.
Do this before the exterior identifications.  The surviving color
fills a rim on loss of its last pair.  The resulting test still has
modulus at most one.

In each active disk evolve the forward radial Loewner map with
speed $1/k$ at each driver, with $k$ the current count in that
disk.  In its logarithmic coordinate $z$ the velocity is
\begin{equation}\label{clocks:radial}
 v(z)=\frac1k\sum_{i\ \mathrm{on\ this\ rim}}
                      \cot\frac{z-a_i}{2}.
\end{equation}
Use $v=0$ on exhaustion.  Indeed the radial equation in
\cite[\S4.1]{Sphere} gives \eqref{clocks:radial} both for
$w_1=e^{\ii z}$ and for $w_2=e^{-\ii z}$ by oddness of the
cotangent.  The reflection preserves \eqref{clocks:diffusion} by
the same oddness and Brownian symmetry.  We reverse the second
angular list with all its colors and labels.  Thus if $G_1,G_2$
take the usual disk angles to
the two normalized angles of the welding in~\ref{weld:charts},
the increasing circle maps in the cylinder are
\begin{equation}\label{clocks:orientation}
 G^-(a)=G_1(a),\qquad G^+(a)=\theta-G_2(-a).
\end{equation}
This convention also applies after any elapsed disk time.

Take $q_0$ an upper bound for $|q|$ with
$q_0<u_1u_2$, leaving slack for a slightly larger real parameter
range.  Choose $0<r<r'<1$ with $r^2 u_1u_2>q_0$.  The physical
disks $|z_i|\le r u_i$ start inside $|w_i|\le r$ by Schwarz's
lemma.  In the radial equation
\[
 |\dot w_i|\le |w_i|\frac{1+|w_i|}{1-|w_i|}.
\]
Consequently we can use any $0<S\le1$ with
$r\exp(S(1+r')/(1-r'))<r'$.  This protects a common overlap up to
time $S$ independently of the switches.  For large depth take
$r=e^{-5}$, $r'=1/2$ and $S=1$, decreasing $q_0$ after fixing the
radii.  The inverse flow is defined throughout the open disk since
the modulus is nonincreasing in backward time.  Uniqueness gives
univalence, and the forward derivative at zero increases by a factor
$e^s$ in active time $s$.  The evolved caps therefore remain
normalized, contained in the original ones and containing the
protected disks.  These are the inclusions needed for
\ref{weld:charts} throughout the evolution.

Let $M_s$ and $G_s=(G_s^-,G_s^+)$ denote the modulus and maps
of the annulus made from the two evolved caps, with $q$ unchanged.
Write $a(s)$ for the current angles in the two disks and $J_s$ for
the reduced test.  The next identity uses the actual charts of the
same sample as the angles.

\begin{lemma}[Changing the two clocks]\label{clocks:average}
For real parameters with the above clearance,
\begin{equation}\label{clocks:identity}
 f_\omega(\tau,\theta)
  =\mathbb E\left[F_{J_S}\big(M_S,G_S a(S)\big)\right].
\end{equation}
The disk histories, including the evolutions of the cap maps on
the protected overlaps, have a law independent of $\tau,\theta$.
\end{lemma}

\begin{proof}
The independence from the parameters follows from
\eqref{clocks:diffusion} and \eqref{clocks:radial}.  To prove the
identity we compute the speed of each driver in the moving annulus.
Fix a time between deletions and suppress $s$.  Use a cylinder
coordinate $Z$ of period $2\pi$ with heights $0,M$.  Near either rim
write $Z=\mathcal G(z)$ for the corresponding chart, so that
$\mathcal G$ includes the translation $\ii M$ on the upper rim.
A common real translation is allowed.  Fix it continuously, for
instance by setting the image of angle zero on the lower rim to
zero.  Put
\[
 Z_i=\mathcal G(a_i),\qquad x_i=\Re Z_i,\qquad
 w_i^*=\frac{\mathcal G'(a_i)^2}{k},
\]
using the chart and count on the rim of $i$.

We use the kernel of the individual equations~\ref{real:pde},
written in the strip as
\[
 P_M(u)=\cot(u/2)+4\sum_{l\ge1}\frac{\sin(lu)}{e^{2lM}-1}.
\]
At $u=b\pm\ii M$ for real $b$, expansion of the cotangent gives
\[
 P_M(b\pm\ii M)=2\sum_{l\ge1}\frac{\sin(lb)}{\sinh(lM)}\mp\ii.
\]
Define
\[
 V(Z)=\sum_i w_i^* P_M(Z-Z_i)
                 -\ii\sum_{i\ \mathrm{upper}}w_i^* .
\]
Its imaginary part is zero along the lower rim away from the
drivers and $-\sum_i w_i^*$ along the upper rim.  We claim that,
with a single real rotation velocity $c$,
\begin{equation}\label{clocks:variation}
 \dot M=-\sum_i w_i^*,\qquad
 \dot{\mathcal G}(z)=V(\mathcal G(z))-\mathcal G'(z)v(z)+c .
\end{equation}

We give the variation argument because the drivers are only
continuous.  For a time increment $b>0$ work on a compact core
overlapping the two rim charts in their protected regions.  The
core may itself use two physical charts with the fixed transition
$z_1z_2=q$.  On it use the trial coordinate $Z+bV(Z)$.
In the \emph{new} cap coordinates use
\[
 \mathcal G(z)+b\big(V(\mathcal G(z))-\mathcal G'(z)v(z)\big).
\]
The bracket extends analytically through every switch.  The two
poles being subtracted at $a_i$ both have residue
$2\mathcal G'(a_i)/k$.  The trial rim heights are exactly zero and
$M'=M-b\sum_i w_i^*$.  On compact overlaps the new disk coordinate
is the old one plus $b v(z)+o(b)$ by the disk equation, with the
error small in every fixed smooth norm by holomorphy on a larger
overlap.  The trial coordinates therefore agree to $o(b)$ in these
norms.  Interpolate by smooth cutoffs there.  For small $b$ the
interpolant is a local diffeomorphism up to the boundary by closeness
to the original charts.  Its degree is one by the boundary winding,
so it gives a diffeomorphism onto the trial cylinder.  The error in
complex structure is $o(b)$, supported in the interior overlaps.

To control the correction up to the rims, double the trial cylinder
by reflection.  On the torus of periods $2\pi,2\ii M'$ let $\mu$
be the Beltrami coefficient of the induced structure, reflected
across the horizontal lines.  It is smooth and vanishes near these
lines.  Seek a correcting coordinate
\[
 \bar\partial f=\mu\,\partial f,\qquad
 f(Z)=Z+\lambda\Im Z+u(Z)
\]
with $u$ periodic of mean zero.  On the correction
$\lambda\Im Z+u$ the operator $\bar\partial$ has a bounded inverse
from $H^5$ to $\C\times H^6$.  The mean fixes $\lambda$ and each
nonconstant Fourier mode is divided by its symbol.  The inverse
bound is local in $M>0$.  Since $\|\mu\|_{H^5}=o(b)$, applying
this inverse to $\mu(1+\partial(\lambda\Im Z+u))$ is a contraction
by Sobolev multiplication.  The solution has size $o(b)$ in
$\C\times H^6$.  By uniqueness under conjugate reflection
$\lambda$ is purely imaginary and the horizontal boundaries go
to horizontal boundaries.  Thus the correction, including its
effect on height, is $o(b)$ through two derivatives by Sobolev
embedding.  Restoring the rotation normalization proves
\eqref{clocks:variation}.  The same argument with a small change
of the overlap maps gives continuity of the charts through two
derivatives, also at a deletion.  Between deletions the velocities
in \eqref{clocks:variation} vary continuously, with the removable
values obtained by analytic extension on separated neighborhoods
of the drivers.

At $a_i$ the finite part of the self term in
$V(\mathcal G(z))$ is $-\mathcal G''(a_i)/k$, since
$P_M(u)=2/u+O(u)$.  The self term in $-\mathcal G'v$ contributes
$-2\mathcal G''(a_i)/k$.  Their sum cancels the It\^o correction
$3\mathcal G''(a_i)/k$ from \eqref{clocks:diffusion}.  The remaining
cotangents in $-\mathcal G'v$ cancel the disk drift of $a_i$.
The charts are adapted and have finite variation on compact stopped
chamber intervals by \eqref{clocks:variation}.  Thus there are no
further quadratic covariations.  In particular
\[
 \dd[x_i,x_j]_s=6\id_{\{i=j\}}w_i^*\,\dd s,\qquad
 \operatorname{drift}(x_i)
   =c+\sum_{j\ne i}w_j^* K_{ji}(M,x_i-x_j)
\]
where $K_{ji}$ uses the same-rim or opposite-rim kernel as in
\ref{real:pde}.  The drift of $F_{J_s}$ is consequently
\[
 c\sum_i\partial_i F_{J_s}
 +\sum_i w_i^*
 \left(3\partial_i^2+\sum_{j\ne i}K_{ij}(M,x_j-x_i)\partial_j
                       -\partial_M\right)F_{J_s}=0
\]
by rotation invariance and the individual equations.

Stop first on compact chamber intervals.  The test is bounded, and
the protected overlap keeps the modulus positive.  At a deletion
Lemma~\ref{clocks:smoothing}, continuity of the charts and the
joint isolated-face limit~\ref{real:collision} allow bounded
convergence and restart with the reduced test.  There are at most
$N_0/2$ such restarts.  If both caps are exhausted the geometry
then stays fixed.  This proves \eqref{clocks:identity}, since the
common translation used in the proof leaves the expectation
unchanged.
\end{proof}

\subsection{Integrating the angular continuation}

\begin{proof}[Proof of Proposition~\ref{clocks:bound}]
We keep the initial record $\omega$ fixed.  First we explain how to
integrate over the clocks when the terminal angles and charts are
correlated, as in the one-disk argument of \cite[\S5.8]{Disk}.

For a pair of deletion histories write $a$ for the surviving disk
angles, $N$ for their total count and $h,\nu$ for the product
weights of Section~\ref{sec:heat}.  An exhausted component contributes
a point of mass one to $\nu$ and a factor one to $h$.  Independence
and Lemma~\ref{clocks:smoothing} give angular measures $h p\,\dd\nu$
with
\begin{equation}\label{clocks:product}
 \sum_{\text{histories}}\|p\|_{L^2(\nu)}
       \le C\exp(C N_0^2/S).
\end{equation}
For an exhausted component its history probability takes the place
of its density.  If we specify the relative order of deletions in
the two disks, each resulting measure is dominated by the product
measure for that pair of histories.  There are at most $2^{N_0/2}$
such interleavings, absorbed in \eqref{clocks:product}.  On each
history the terminal test $J'$ is fixed.

Write $\mathcal U(z,G,a)$ for the continuation of
$h(a)F_{J'}(z,Ga)$ in the modulus $z$ and the pair of circle maps
$G$, given by~\ref{heat:sup}.  For $N=0$ use the bounded holomorphic
zero-switch value~\ref{real:zero}.  On a small modulus disk and map
patch let $B(a)$ majorize the pointwise supremum of
$|\mathcal U|$ there.  For histories whose terminal parameters lie
in the patch, use the integrand $\mathcal U(M_S,G_S,a)/h(a)$ in
\eqref{clocks:identity}.  Its integrated absolute value on any
measurable part of this history using the patch is at most
\begin{equation}\label{clocks:integrate}
 \int B(a)p(a)\,\dd\nu(a)
       \le \|B\|_{L^2(\nu)}\|p\|_{L^2(\nu)} .
\end{equation}
Indeed the marginal on that part is dominated by $h p\,\dd\nu$.
This cancellation of $h$ only uses the angular marginal before
conditioning on a chart.  The simultaneous real agreement in
\ref{heat:sup} holds outside a single null set for this history,
which remains null under every such restriction.  The countable
series there gives measurable evaluations and holomorphy along
holomorphic parameter maps.  A locally integrable majorant as in
\eqref{clocks:integrate} therefore permits the use of the Cauchy
formula under the expectation.

\smallskip
\noindent\emph{Compact lengths.}
Enlarge $I$ slightly and choose the common duration $S$ as above.
By~\ref{weld:charts} the real terminal moduli stay in a compact
subinterval of $(0,\infty)$, and the pairs of real maps in a compact
family on a common strip, with derivatives uniformly bounded below
on the circle.  They depend holomorphically on the two complex
parameters on uniform neighborhoods.  In fact the two analytic
plumbing variables are $e^{-\tau+\ii\theta}$ and
$e^{-\tau-\ii\theta}$, and \eqref{clocks:orientation} includes the
additional angular translation by $\theta$.

Cover the real terminal data by finitely many smaller patches inside
the patches of~\ref{heat:sup}.  At each real center
$(\tau_0,\theta_0)$ choose for each sample the first smaller patch
containing its terminal data there.  This choice is measurable, for
example by using countably many evaluations of the maps on a
slightly narrower strip.  On a common complex polydisk about the
center the data stay in the corresponding larger patch by the
uniform holomorphic bounds.  We can thus keep the choice fixed
throughout this polydisk.  Each majorant satisfies
$\|B\|_2\le C\exp(CN^2)$.  Summing \eqref{clocks:integrate} over
patches and using \eqref{clocks:product} gives a holomorphic
continuation bounded by $C\exp(CN_0^2)$.  The polydisks have real
centers, so nonempty overlaps contain real open boxes after adjusting
the twist lifts.  Agreement on these boxes glues the scalar answers
and gives periodicity.

We can now use $|f_\omega|\le1$ for real parameters.  This bound
applies to the expectation after integrating over the two clocks.
For any real unit vector $v$ in the two parameter coordinates
consider
\[
  \zeta\longmapsto f_\omega\big((\tau_0,\theta_0)+\zeta v\big)
\]
on a disk of fixed small radius.  Its modulus is at most one on
the real diameter.  In each half-disk its logarithmic modulus is
bounded above by $(\log C+C N_0^2)$ times the harmonic measure of
the semicircle.  This follows from the subharmonic maximum principle,
and the harmonic measure tends to zero at the center of the diameter.
All these bounds are uniform in $v$.  Use the real part of the
desired point as center and take $v$ along its imaginary displacement.
The enlargement of $I$ provides the full real diameters at the
endpoints too.  Shrinking to a uniform product neighborhood now
gives \eqref{clocks:compact}.

\smallskip
\noindent\emph{Large lengths.}
Use $S=1$.  Fix an angular strip for the maps and cover the compact
set of pairs of rotations by finitely many patches from
\ref{heat:sup}, with smaller interiors still covering it.  By
\ref{weld:charts} and \eqref{clocks:orientation}, for $X=\Re\tau$
sufficiently large in terms of $D$,
\begin{align}
 |M_S-\tau|&\le E_D,\nonumber\\
 G_S^-(a)&=a+O_D(e^{-X}),\qquad
 G_S^+(a)=a+\theta+O_D(e^{-X}).
 \label{clocks:shift}
\end{align}
Here we use the normalized welding, with compatible lifts.  The
strip in the angular variable and a sufficiently small bound for
$|\Im\theta|$ can be chosen before $D$.  First make the imaginary
translation smaller than the patch margin, then increase the
threshold on $X$ after the radii are known.  This works for
arbitrary $\Im\tau$.

For each small twist disk about a real angle $\theta_0$ one can use
a patch containing the pair $a\mapsto a$, $a\mapsto a+\theta_0$ in
its smaller interior.  Equivalently one can choose a rotation patch
locally and sum the majorants over the fixed cover.  On overlaps the
representatives of~\ref{heat:sup} agree with consistent lifts.  In
particular the number of patches costs a constant independent of
$D$ and $N_0$.  This use of the cover requires no common limiting
rotation for varying real twists.

For the modulus use the connected region
\[
 \Re z>A+2\log(2+|\Im z|)
\]
of~\ref{heat:sup}, increasing $A$ to leave fixed margins.  The
majorants on disks of a fixed small radius about $z$ satisfy
\[
 \|B\|_2\le C\exp(CN^2)(2+|\Im z|)^{N/2+1}.
\]
Here $A$ and $C$ are fixed at the rotation patches.  We use the
continuation from the real line on this entire region.  In the
construction of Section~\ref{sec:heat}, for $\Re z$ near $X_0$
start at modulus $X_0-2$ and leave duration one for the angular
motion.  The first duration $z-X_0+1$ can vary in a thin vertical
rectangle about the line through $1$.
Indeed the perturbation costs $O((1+|\Im z|)e^{-X_0+2})$, so
rectangles in $z$ with centers $X_0$ on a fixed fine real grid and
half-heights $e^{(X_0-A_0)/2}$ suffice for $A_0$ large and then
$A$ larger.  Their nonempty intersections meet the real line.
Uniqueness there gives agreement first for finite Fourier motions
and then for their Taylor coefficients.  On countably many local
disks the coefficients agree off a common null set by continuity
from countable dense subsets of overlaps.  The normally convergent
series therefore gives one version on these disks.  In particular
one may take the disk centers on a grid of fixed mesh inside the
margins.

For $\tau=X+\ii Y$ in \eqref{clocks:late}, take
$A_D\ge A+E_D+2\log(1+E_D)+10$ as well as the threshold needed in
\eqref{clocks:shift}.  The terminal moduli for a small neighborhood
of this point then lie well inside the region just used, in a box
of side $O(1+E_D)$ about $\tau$.  Only a bounded number of disks,
depending on $D$ alone, are needed to cover these moduli.  Sum the
majorants for these disks and the rotation patches.  Replacing the
imaginary parts of the disk centers by $Y$ in the estimate costs
at most a factor $C_D^{N+1}$.  For $C_D\ge1$ use
\[
 (N+1)\log C_D\le N^2+\tfrac14(\log C_D)^2+\log C_D .
\]
Thus the additional quadratic coefficient is independent of $D$.
Equations \eqref{clocks:integrate} and \eqref{clocks:product}, with
$N\le N_0$, prove \eqref{clocks:late} and justify holomorphy under
the expectation.  On overlapping twist disks the scalar answers
agree by uniqueness from real boxes throughout the connected length
domain.  This also gives the stated periodicity.
\end{proof}
\section{From lattice exteriors to a joint holomorphic bound}\label{sec:entrance}

The clock estimate controls an annulus with prescribed terminal data.
In a sewn surface both the data and the number of terminals are random.
We expose the surface from the marked pieces towards the seams. A large
number of surviving terminals forces many disjoint crossings of the
unexplored collars. This gives the quadratic probability cost needed to
integrate the clock estimate. The same exposure will serve a whole
finite list of sewing parameters.

Write $F_{\mathcal G}$ for the marked density of
Theorem~\ref{thm:graph} on a fixed finite graph $\mathcal G$ with edge
set $E$. We keep the hypotheses there, in particular the absence of
singletons in the required partition $\Pi$ of the ordinary marks $I$.
Write
$D_0=C_0^{|I|}\prod_{i\in I}l_i^{-5/48}$ for their normalization bound.

\begin{proposition}[Joint continuation]\label{entrance:bound}
Fix $d>0$ and $0<b<1$. Put $z_e=\tau_e-d$. There are positive
$A,B,\ve,\sigma,C$ such that the density extends jointly holomorphically
to the product over $e\in E$ of
\begin{equation}\label{entrance:domain}
 \begin{aligned}
 z_e\in\Omega
  & =\{z\in\C:\operatorname{dist}(z,[0,\infty))<\ve\}\\
  &\qquad{}\cup\{z\in\C:\Re z>A+B|\Im z|^b\},\\
 &\hspace{1em}|\Im\theta_e|<\sigma,\qquad
    \theta_e\in\C/(2\pi\Z).
 \end{aligned}
\end{equation}
Throughout this product,
\begin{equation}\label{entrance:weight}
 |F_{\mathcal G}(d+z,\theta)|
 \le C D_0 \prod_{e\in E} w(z_e),
 \qquad
 w(z)=\exp\!\big(C\log^2(2+|\Im z|)\big).
\end{equation}
\end{proposition}

In particular the same bound holds after independent nonnegative
real translations of the $z_e$ and arbitrary real translations of the
twists. With two prescribed radial offsets $a_1,a_2>0$ and angular
offsets $\varphi_1,\varphi_2$ on an edge one may use
$\tau_e=a_1+a_2+s_e$ and $\theta_e=\varphi_1+\varphi_2+\psi_e$,
taking $d$ at most the smallest offset sum. Only the positive
clearance enters the choice of collars. We first establish the
probabilistic estimate for one end.

\subsection{Peeling a disk while keeping its center free}

Work in a local coordinate $\zeta$ at an end. The grid is triangular
in $\zeta$ or in $1/\zeta$. In the second case the center of the cap
corresponds to infinity in the grid plane. The sites are the centers
of hexagonal faces, with mesh $\delta$ measured in the grid plane.
Fix
\[
             0<a<v_*<v<u<R .
\]
Suppose a planar grid is available through a neighborhood of
$a\le|\zeta|\le R$, with a small margin at each end. We can use the
geometry of the continued grid towards the center even when the
physical mesh there is different. The initial free disk has its
boundary at radius $R+O(\delta)$, chosen below. Read the outside
neighbors. Each boundary edge takes the color of its exposed neighbor.
A run is a maximal monochromatic interval of edges, with the constant
word counted as one run of the indicated color. A switch is a vertex
at which the color changes.

\begin{lemma}[Disjoint trees and separated switches]\label{entrance:trees}
Assume the sites on the free side in the collar are independent fair
sites given the initial exterior. There is a finite adaptive exposure
leaving a simple free rim around the protected disk $|\zeta|\le u$.
Each surviving run has a tree of exposed sites of its color containing
its exterior neighbors and reaching the initial neighboring layer.
Distinct runs have disjoint trees. Each switch lies at radius
$u+O(\delta)$. If $n^0$ is the number of switches, then, conditional on
the initial exterior,
\begin{equation}\label{entrance:one}
 \mathbb P(n^0\ge k\mid\text{initial exterior})
       \le C_D\exp(-cD k^2)
\end{equation}
when $D$ disjoint buffered bands of a fixed radius ratio fit strictly
between $u$ and $R$. Here $c>0$ depends on the ratio and relative
buffers and is independent of $D$. For any $u<R$ one can use one
band with its own positive constant.

For fixed $K\ge1$, on $n^0\le K$ one can continue the exposure so
that the final count is at most $n^0$ and is zero or has all gaps at
least $\gamma/2$ in the centered disk chart. The discarded probability
given the first exposure tends to zero as $\gamma\downarrow0$ after
mesh limsup, uniformly over first histories with $n^0\le K$.
The resulting cap contains
$|\zeta|\le v_*$ independently of $K,\gamma$. All queried sites are
on the original collar or its exposed side. Given the stopping history,
all unqueried sites of the original product experiment still have
their product law.
\end{lemma}

\begin{proof}
\emph{Starting geometry.}
In the grid plane choose a center $c_0$ at a nearest lattice site to
zero. Take the disk of faces with centers $p$ satisfying
$|p-c_0|<R$ in the direct case. In the inverted case take the
complement of the disk given by $|p-c_0|<1/R$, adjoining infinity.
A noncentral site can step strictly closer to $c_0$ by a lattice
direction within $\pi/6$ of the inward direction, since its distance
is at least $\delta$. Exterior sites can step outwards to the connected
far exterior, where large lattice polygons surround the disk.
Both sets are connected and trivalence excludes a pinched perimeter.
For a cutoff radius $r$ in the grid plane the directions $e$ of
neighboring centers inside it satisfy
\[
           2\delta(p-c_0)\cdot e<r^2-|p-c_0|^2-\delta^2 .
\]
These directions form one cyclic interval, as do the complementary
directions. Thus each exposed neighbor occupies one interval of
perimeter edges. This construction fits even when the available
annular width is arbitrarily small and fixed.

\emph{One deletion.}
Protect all faces meeting $|\zeta|\le u$. At a switch farther from
zero than $u+C\delta$ reveal the incident free face $H$. Choose $C$
larger than the cell diameter in mesh units on the working collar
and use a fixed priority among eligible switches. There is only one
such incident free face at the chosen vertex. With two free faces the
two boundary edges would face the same exterior neighbor.
Delete $H$, keep the free component containing the protected faces
and expose every discarded component. The protected faces are connected
and untouched. The deleted face adjoins the old complement, and
each discarded component adjoins the deleted face. Connectedness on
both sides and trivalence again give a simple rim.

Around $H$ each nonempty block of consecutive free neighbors belongs
to a single component after deletion. Two different blocks cannot
belong to the same component. A connection off $H$ would separate two
intervening blocks of old exterior neighbors, which can be connected
in the old complement. Indeed the two paths would have alternating
endpoints around $H$ in the complementary disk on the sphere.
This separation uses only the local geometrically completed disk.
It makes no restriction on the topology of the physical exterior.

Exactly one free neighbor block is retained. Its interface with $H$
replaces an interval of the old rim, leaving a single old interval.
The removed interval contains the two edges of the chosen switch.
The inserted block has one of their colors. Thus the cyclic word of
runs changes by deletion and contraction of equal consecutive colors.
In particular when the two cuts are in the same old run, the removed
interval traverses the rest of the circle because it contains a
switch. The surviving part of that old run is contiguous.

\emph{Trees.}
Consecutive exterior neighbors along a run coincide or are adjacent.
Initially take a tree on the neighbors of each run. These trees are
disjoint by the interval property of the initial disk. Give $H$ as
parent the old neighbor of its color at the chosen switch, adding $H$
to that tree. Keep the trees needed for the surviving runs, joining
them by the adjacencies along each merged run and erasing cycles.
The cyclic deletion rule ensures that no old tree is needed by two
distinct new runs. In particular a surviving part of the parent run
adjacent to the replacement of the same color merges with it. This
proves the tree assertion by induction. The actual exposed open graph
can have further connections between the trees.

Only finitely many faces lie in the collar outside the protected set.
At exhaustion every remaining switch lies within $u+C\delta$ of the
center and outside the protected disk up to cell error. This also
proves that no artificial filling has been read. Each choice, including
which components to expose, is determined by the preceding queries and
the grid. A specified stopping transcript therefore fixes just the
answers to its queries. Conditioning on it leaves the other colors
independent and fair.

\emph{Counting disjoint crossings.}
When $n^0>0$, each of the $n^0/2$ open runs has an exterior site
within $u+O(\delta)$ of the center. Its tree supplies an open path to
the initial layer. Restrict these disjoint paths to each intervening
band by taking the last exit at one side before the first arrival at
the other. With fixed buffers these are witnesses on sites fresh at the
initial exposure. Inversion preserves the radius ratios.

We recall the quadratic crossing argument of Aizenman
\cite[Section~3]{Aiz} in the mesh form of
\cite[Section~4.1]{Surface}, since the paths can belong to the same
open component. In a band of fixed ratio and typical grid radius $r$,
fit $J=\lfloor\kappa p\rfloor$ separated subbands of widths comparable
to $r/J$ for $p$ large. Cover the middle circle of each subband by
at most $C J$ balls of radii comparable to $r/J$ whose doubled balls
are still inside the subband. One may allow a mesh of slack in this
cover. Whenever $p$ disjoint crossings are possible, $p\le C' r/\delta$
by counting sites near a transverse circle. Thus a sufficiently small
fixed $\kappa$ ensures all the mesh margins.

Each crossing witnesses an open arm across the annulus of a ball it
hits and its double. For any allocation of the $p$ hits to the balls,
the van den Berg--Kesten inequality bounds disjoint occurrence by
$(1-c_1)^p$, using the Russo--Seymour--Welsh bound for a closed circuit.
Only the multiplicities matter, even for overlapping balls. There are
at most $\binom{p+C J}{C J}$ allocations with $C$ rounded up. The
logarithm of this number divided by $p$ can be made smaller than
$-\tfrac12\log(1-c_1)$ by decreasing $\kappa$. Independence of the
$J$ subbands gives a bound $C_2\exp(-c_2 p^2)$, adjusting $C_2$ for
bounded $p$. Apply it to $p=\lceil k/2\rceil$ for $k>0$ in each
of the $D$ independent bands. This proves \eqref{entrance:one},
including $k=0$ by increasing the prefactor.

\emph{A small gap.}
Use the successive protected radii
\[
       u_j=u-j\Delta,\qquad \Delta=(u-v)/K,\qquad 0\le j\le K .
\]
At radius $u_j$ let $f$ be the centered disk chart with $f'(0)>0$,
and write $g=f^{-1}$. Use the angles of the switch vertices for now.
If a gap is below $\gamma$, choose such a run by the fixed priority
and denote one of its disk endpoints by $\xi$. For $2\gamma<r<\sqrt\gamma$
the arc $\{w\in\mathbb D:|w-\xi|=r\}$ cuts that run off from zero.
Let $L(r)$ denote the length of its image by $g$. Cauchy--Schwarz
on the arc gives
\[
   \int_{2\gamma}^{\sqrt\gamma} L(r)^2\,\frac{\dd r}{r}
      \le 2\pi\int_{\mathbb D}|g'(w)|^2\,\dd A(w)\le C_R .
\]
Choose a crosscut of length at most $C_R'/\sqrt{\log(1/\gamma)}$
from this bound. By Schwarz's lemma on $|\zeta|<u_j$ the whole
cut-off cap misses $|\zeta|<(1-\sqrt\gamma)u_j$. In particular the
crosscut stays away from the inversion pole. Its length satisfies the
same order bound in the grid plane, with constants depending on the
fixed radii. A disk covering it with this order of radius is determined
by the old transcript.

Continue the exposure down to $u_{j+1}$. If the count has not
decreased, the chosen run has survived without merging. Restart the
tree bookkeeping at the old rim. At the new rim a descendant of the
chosen run reaches within $O(\delta)$ of radius $u_{j+1}$, since
the run still ends at a switch. Trace parents back to the old run.
After its last old contact the forward path consists entirely of sites
fresh at the start of this trial. Its first step enters through a side
of the old run. The polygonal path through the face centers must cross
the short crosscut on its way to the new radius. Thus, allowing
$O(\delta)$ extra radius, the covering disk sends a fresh arm of
the chosen color to a fixed positive distance. In the cap coordinate
the available distance is at least $\Delta/3$ for sufficiently small
$\gamma$ and then $\delta$, and inversion changes this by at most
fixed factors on the collar.

Extend the previously fresh sites by independent planar sites for
this upper bound. Disjoint annuli between the shrinking disk and the
fixed distance give, by Russo--Seymour--Welsh, conditional probability
tending to zero of an arm of either specified color. The bound is
uniform in the old history. Discard every failure to reduce the count.
There are at most $K$ trials and the radius never goes below $v$.
The discarded probability consequently has the asserted order of
limits.

Finally move each switch to the midpoint of the following edge. The
single free face at the vertex already sees both colors, so this keeps
the contacts, including when successive switches bound just one edge.
By the vanishing cell diameter proved in Section~\ref{sec:law}
the angular displacement is uniformly $o(1)$, also
in the inverted collar. Indeed any contrary sequence has a kernel
subsequence by the common inner and outer radii. This gives the
claimed separation on sufficiently fine meshes.
\end{proof}

\subsection{A common exposure on a finite list}

Independently for each edge choose a compact range of real depths
starting at $d$ or a late ray, in both cases with all real twists.
We allow a little extra real room on the compact range, down to
$d/2$ and beyond the upper endpoint. In its two end coordinates
choose
\begin{equation}\label{entrance:radii}
        \ep^{-d/4}<a<r_0<v_*<v<u<R<1 .
\end{equation}
For a late edge choose $R$ first, fit $D$ disjoint buffered bands of
one fixed ratio below $R$, and choose $u$ below the bands. Then
choose $v_*,v$ with $0<v_*<v<u$. Take $a<r_0$ sufficiently small
compared with $v_*$, and choose the onset of the late ray last, so
that $|t_e|<a^2$ with slack. Here and below
$t_e=\exp(-\tau_e+\ii\theta_e)$ for real data.

These choices also protect the overlaps during the clocks, by
the chart estimate~\ref{weld:charts}. On a slightly enlarged overlap
about $r_0$ the initial disk radius is at most $|\zeta|/v_*$ by
Schwarz's lemma.
In the compact case it stays strictly below one for a short uniform
clock duration. In the late case we can start below $\ep^{-4}$.
The bound $|\dot w|\le 3|w|$ while $|w|\le1/2$ keeps the trajectories
below $1/2$ up to time one. Thus the late duration is available for
every $D$, by choosing the radii in this order.

\paragraph{The two developments at a seam.}
Take any finite list of real parameter tuples in the indicated
product. Apply the matching-collars lemma
\cite[Lemma~2.1]{Surface} to the entire normalization and all the
following auxiliary surfaces at once. On the normalization prescribe
all the disjoint end coordinates and ordinary mark frames. For
each required edge and value take a sphere with coordinate $\zeta$
and prescribe the two developments
\[
               z_h=\zeta,\qquad z_k=t_e/\zeta
\]
on bands extending from just below $a$ to just above $r_0$ in
the respective coordinates. They are disjoint on the sphere since
the smaller radii still have product greater than $|t_e|$.
Cut in each matching overlap on a lattice cycle close to radius $r_0$.
The annulus between the two cuts supplies the middle of the edge.
This realizes the two matching grids without requiring inversion to
preserve a triangular lattice.

One approximation of each vertex surface serves the entire list,
including both ends of every self-edge. At each seam the grid scale
and phase agree in the overlap, and we sample each identified site
once. Sites on distinct sheets or on separate middle pieces remain
distinct even when their planar images coincide. We use the same
colors on the common vertex meshes for all tuples. The cuts and
spheres may depend on the tuple. All exposures on the vertex meshes
will stay outside the cuts with fixed slack.

\paragraph{Marked weight.}
Initially reveal the exterior of all the initial disks, up to and
including the layer facing each free disk, leaving the middles
unexamined. Include the entire marked graph of any piece with no
ends. Write $w_i$ for the actual development near a mark $a_i$
in its prescribed frame $z_i$. Multiply the probability by
\[
        \pi_\delta(1)^{-|I|}\prod_{i\in I}
        \left|\frac{\dd w_i}{\dd z_i}(a_i)\right|^{5/48}
\]
and require an open arm from each marked site to a fixed small
fraction of its mark disk radius in this initial exposure.
Every success requires these arms because each mark must reach
another. Their boxes are disjoint, so the one-arm ratios of
\cite[Lemma~A.4]{Surface} give total positive mass at most $C D_0$
for sufficiently accurate charts and then sufficiently fine mesh.
Indeed the arm at distance comparable to
$|w_i'(a_i)|l_i$ costs at most $C_0 l_i^{-5/48}$ after its two
factors, by taking $C_0$ large enough. The factors are common to
the list. This is the frame convention of
\cite[Theorem~A.1]{Surface}. The sewing ends carry no mark weight.

\paragraph{The exposed relation and the remaining samples.}
Apply Lemma~\ref{entrance:trees} on every end with the same rule
over the list. Complete the free disk geometrically across the cut
for the local rule only. Even the discarded components revealed by
the rule miss the protected disk, so none of the choices reads a
site in a middle. Retain each cap with its centered inverse chart,
angles, cyclic labels and colors. Record the color also at zero
switches. Maintain one relation $P_\omega$ of actual exposed open
connectivity on the marks and open runs, where $\omega$ denotes the
joint history. Each open run gives one terminal, including a wholly
open rim. A wholly closed rim has none. Keep joins through sites no
longer on a rim, as well as completed components bearing marks.

At a fixed tuple, conditional on this history, all remaining sites
including free faces incident to the rims are independent and fair.
The remaining regions are annuli with no adjacency between different
annuli. Thus their terminal partitions are conditionally independent.
There is no independence requirement on the exposed connections, which
can already join opposite ends of an edge. For a formal partition
$\pi_e$ of all open terminals at edge $e$, let
\begin{equation}\label{entrance:join}
 J_\omega((\pi_e)_{e\in E})
 =\id\!\left\{\left.(P_\omega\vee\bigvee_{e\in E}\pi_e)
                     \right|_I=\Pi\right\},
\end{equation}
where $\Pi$ is the required partition. Extend relations by singleton
classes for absent labels before taking the equivalence closure, and
give a failed mark test value zero.

This is the exact test. Split an open path whenever it crosses between
an exposed part and an unexposed annulus. Its pieces witness the
successive joins. Conversely, concatenate paths witnessing a chain
of joins, using the connected exposed neighbors of each run.
The chain may revisit an annulus many times, always using the same
partition. For example, take two parallel edges with one open terminal
on each rim. Suppose two marks on the first piece reach distinct
terminals, one for each edge, and the two terminals on the second
piece are joined. With just these exterior connections the marks
join precisely when both annuli connect their respective pairs.
The same closure checks that marks required to stay separate do so.

\paragraph{A joint count bound.}
Write $E_{\rm c}$ and $E_{\rm l}$ for the compact and late edges.
Let $N_e^0$ be the sum of the switch counts at the ends of $e$ after
the first exposure to $u$, before any restarts. If $N_e^0\ge k_e>0$,
one of the two ends has at least $k_e/2$ switches and hence at least
$k_e/4$ disjoint open crossings of each of its designated bands.
For each choice of these ends the necessary crossing events on
different edges involve disjoint fresh sites conditional on the
initial exterior. Apply the crossing bound in
Lemma~\ref{entrance:trees}, sum over the choices, and integrate the
initial weight. For the resulting finite weighted measure $\mu$,
\begin{equation}\label{entrance:joint}
 \mu\{N_e^0\ge k_e\text{ for all }e\}
 \le C_D D_0
 \prod_{e\in E_{\rm c}}\exp(-\alpha k_e^2)
 \prod_{e\in E_{\rm l}}\exp(-\beta D k_e^2).
\end{equation}
Here $\alpha>0$ can be fixed using $d$ alone, and $\beta>0$ is
independent of $D$. This includes zero thresholds. On keeping only
successful histories the same estimate holds for the final counts
$N_e$, since restarts only decrease counts. If the counts were cut
off at $K$ per rim, it suffices to impose the finitely many estimates
through $2K$ when choosing a sufficiently fine approximation.

\subsection{Uniform replacement of the unexamined annuli}

At a kept history $\omega$ use the two observed caps for edge $e$,
sewn by the \emph{prescribed} relation $z_hz_k=t_e$.
Let $p_{e,\omega}(\pi_e)$ be the probability of $\pi_e$ in the
annular law~\ref{law:annulus}, using the modulus and rim maps
from the welding construction~\ref{weld:charts} for these two caps
together. In the second disk
write $w_2=\exp(-\ii x)$, reversing the list and carrying its colors
and labels along. If $G_i$ denotes the increasing change from disk
angle to its own round angle, the two increasing cylinder coordinates
are
\[
                  G_1(x),\qquad \theta_e-G_2(-x).
\]
All parameters of the annular law, including the modulus, can be
correlated with the labels. At fixed $\omega$ a test of its terminal
partition can be any function of supremum norm at most one. In
particular the isolated collision rules~\ref{law:collision} apply
to this partition before any exterior joins. On deleting a shrinking
open sector one restores it as isolated for the test, and on deleting
a closed sector one identifies its open neighbors. The last pair
leaves the surviving color on the whole rim. Pulling back a test in
this way preserves its bound.

\begin{lemma}[Conditional comparison]\label{entrance:comparison}
Fix a finite list of real sewing parameters with the protected
overlaps above. At fixed count cutoff $K$ and gap cutoff $\gamma$,
the remaining conditional partition law at each edge differs from
$p_{e,\omega}$ by a quantity tending uniformly to zero in total
variation over all kept histories and listed tuples. The limits are
mesh first and chart error second. The same comparison holds with a
fixed finite chain of matching annuli in the middle and with arbitrary
fixed exterior records, provided the intervening collars start with
their free product law.
\end{lemma}

\begin{proof}
Take first a fixed accuracy of the developments and a fixed tuple.
The centered inverse maps of the capped disks are uniformly bounded
and have derivatives at zero bounded above and away from zero by the
disk inclusions. From any sequence of kept histories take a
subsequence with these maps convergent on compact subsets, and with
converging angles and fixed finite run labels. The limits are univalent
by the derivative bound, with distinct switches on each nonconstant
rim. The capped charts and their inverses converge with all
derivatives on compact overlaps about $r_0$. For instance the
physical overlaps are carried into a compact subdisk by the
Schwarz bound, so the inverse identities pass to the limit there.

At this accuracy the relevant limiting annulus uses the \emph{actual}
middle. In the mesh limit we apply the comparison~\ref{law:annulus}
using this middle's uniformization. We treat its finite set of cone
points at this stage. We explain how the round data
vary. Use the disk coordinates to identify collars of the two
abstract boundary circles and the middle coordinates on the rest.
Inside each compact overlap the two identifications differ by a
smooth perturbation of the identity tending to zero with all
derivatives. Interpolate to the identity with a cutoff supported
strictly within the overlap. The resulting pullbacks of the complex
structures converge smoothly on a compact annulus, leaving the two
rim coordinates unchanged near the boundaries. The underlying
complex structure of a fixed middle is smooth also at the cone
points of its mesh metric. With several middle pieces one makes
the interpolations in their disjoint overlaps.

On these identified annuli solve the Dirichlet problem with values
zero and one on the first and second boundary circles. The solutions
converge smoothly up to the boundary by elliptic estimates, and their
Dirichlet energies converge to a positive limit. For a solution $U$
of energy $E_U$ the round log radius is $-2\pi U/E_U$, since its
conjugate has period of magnitude $2\pi$. Fixing the common phase
then gives convergence of both round angle maps and of the modulus.
This proves continuity of the actual round data in the capped
coordinates. It requires no convergence of the physical boundary
curves.

Now improve the chart accuracy. The transitions across the same
compact overlaps tend smoothly to the desired ones by the matching
construction. The preceding interpolation and Dirichlet argument
therefore give the ideal round data. In detail, a positive discrepancy
in the iterated limits would first give limiting caps at each of a
sequence of fixed accuracies witnessing that discrepancy between
the actual and ideal laws. Take a further kernel subsequence of
these caps. The two round data sets have the same limit, contradicting
continuity of the annular law for separated switches. No common bound
on the number of cones over improving approximations is needed.
Only the cap and terminal data enter this argument. The terminal
partition set at bounded counts is finite, so convergence holds in
variation and is uniform over all exterior tests, even if other
parts of the records have unbounded complexity. Finiteness of the
list and graph finishes the proof.
\end{proof}

For a finite measure $\mu$ of kept histories define
\begin{equation}\label{entrance:mixture}
 H_\mu(\tau,\theta)=
 \int\sum_{(\pi_e)_{e\in E}} J_\omega((\pi_e)_{e\in E})
       \prod_{e\in E}p_{e,\omega}(\pi_e)\,\dd\mu(\omega).
\end{equation}
All weights, caps, colors and tests are fixed throughout the list.
The ideal laws make this expression meaningful on the entire product
of ranges. On the real list, replacing one probability measure at a
time in the product bounds the total error per history by the sum of
the variation errors, taking the norm against tests bounded by one.

Enumerate a countable dense set of real tuples in the product.
For the first $j$ tuples choose $K$ large by \eqref{entrance:joint},
then $\gamma$ small by Lemma~\ref{entrance:trees}, to make the
discarded mass at most $O(D_0/j)$ in mesh limsup. With these cutoffs
fixed, Lemma~\ref{entrance:comparison} applies. Before discards the
physical scalar has the required successive limits by
\cite[Lemma~2.1 and Theorem~A.1]{Surface}. Thus choose chart error
sufficiently small and then mesh sufficiently fine at that accuracy
to get finite measures $\mu_j$ with \eqref{entrance:joint} and
\[
           H_{\mu_j}(\tau,\theta)\longrightarrow
                    F_{\mathcal G}(\tau,\theta)
       \qquad\text{at each listed tuple}.
\]
Every mesh limit used here is at fixed nonzero sewing parameters.

\paragraph{Two fixed boundary records.}
For later use, fix the data on two exterior bands before sampling
the intervening annulus. Assume the free collars of
Lemma~\ref{entrance:trees} lie strictly between the bands, allowing an
inverted end. Exterior labels and joins used by the test may be
prescribed formally. Only the intervening free sites are sampled.
For any such data the conditional exposure has mass one
before discards and satisfies the same tail with $D_0=1$. After the
exposure a test may depend on the two records and the entire exposed
graph. It need only be a fixed function of norm at most one on the
remaining terminal partitions for that history, common to the list.
Lemma~\ref{entrance:comparison} still bounds the error uniformly.
In particular, for any tolerance the conditional mesh expectations on
the list are approximated to that tolerance by \eqref{entrance:mixture}
for a common discrete subprobability, on sufficiently accurate charts
and then sufficiently fine meshes. No reciprocal probability of the
prescribed data enters. This comparison permits record-dependent
tests at each mesh without taking a limit of those tests.

\paragraph{One measure for a separating seam.}
For two fixed marked pieces joined by one edge we can also obtain
\eqref{entrance:mixture} as an exact real integral on a whole compact
range or a late ray. The measure is independent of both parameters
on that range and has the tail \eqref{entrance:joint}. We give the
additional argument because a direct weak limit of the preceding
approximations could charge coincident switches.

Prepare the first $j$ members of a dense list so that the error for
the original density and the uniform conditional comparison error
are each below $1/j$, the latter for counts at most $j$ per rim
and gaps at least $1/j$. Require also that midpoint adjustments
change gaps by less than $1/j$. These are fixed requirements when
choosing the charts and mesh at step $j$. Work separately at each
pair of first counts and let $K$ be their maximum or one, whichever
is greater. Record the inverse maps in compact convergence, the color
words, a first angle and successive gaps on each rim, and the
exterior partition on terminals and marks. Choose cyclic labels
deterministically and allow all cyclic shifts among the discrete
data. At bounded counts these records have compact closure if the
gaps are allowed to be nonnegative with sum $2\pi$. Use the switch
vertices until the final adjustment.

Take a weakly convergent subsequence of the weighted records and
write $\nu$ for its limit. The minimum gap $g$ of the two lists is
continuous on this compactification, assigning $2\pi$ to a constant
rim. Choose positive continuity levels of $g$ under $\nu$ decreasing
to zero. At each fixed level the restrictions above the level converge
weakly. By using the levels successively on sufficiently late blocks
of indices we get $\gamma_j\downarrow0$ with $\gamma_j\ge2/j$ for
which the restrictions to $g\ge\gamma_j$ converge weakly to
$\nu|_{\{g>0\}}$. For instance enforce the first $m$ tests of a
countable dense family of continuous functions to accuracy $1/m$
at level $m$ before passing to the next block.

Keep these restricted records. On the remainder restart at one end
with a small gap, using the radial steps of Lemma~\ref{entrance:trees}.
Failure to reduce the count has vanishing mass even for these moving
thresholds. In the fresh arm bound one can first enlarge the covering
disk to any fixed small radius and then let that radius decrease.
Extract again for the new records and repeat the continuity-level
choice. Each decision uses the previous transcript and thresholds
common to the finite list. At most $2K$ successful reductions are
possible. The limiting kept measures together carry the full limiting
mass at this count pair and give zero mass to collisions. Their mesh
records, after midpoint adjustment, satisfy the step-$j$ comparison
conditions for large $j$. For any fixed listed parameter the bounded
integrand in \eqref{entrance:mixture} is continuous off the collisions
by the chart and law estimates~\ref{weld:charts} and
\ref{law:annulus}. Its integrals therefore converge.

Take a diagonal subsequence over count pairs and sum the positive
limiting measures. The initial tail makes the omitted mass uniformly
negligible and gives the asserted final tail. The integral represents
the density first on the dense set, then everywhere on the range by
dominated convergence and continuity of the density. This construction
asserts existence of a representing measure. The proof for a general
graph below uses only finite measures on the discrete histories.

\subsection{Summation and holomorphic gluing}

\begin{proof}[Proof of Proposition~\ref{entrance:bound}]
For each history and edge apply the clock estimate~\ref{clocks:bound}
to the indicator of a single terminal partition.
The histories in \eqref{entrance:mixture} were selected using only
the lattice exposure. The clocks are averaged with each such record
fixed. In particular both its test and the distribution of histories
are independent of the complex parameters.

For clarity, on a compact range we may take any $\eta>0$ and
shrink the common complex neighborhood of the real interval and
twist circle to get
\[
               |p_{e,\omega}(\pi_e)|
                      \le C_\eta \exp(\eta N_e^2).
\]
On the late domain, writing $Y_e=\Im z_e$ and absorbing the fixed
translation $d$ in the threshold, the bound is
\[
 \begin{aligned}
 |p_{e,\omega}(\pi_e)|
    &\le C_D\exp(C_*N_e^2)(2+|Y_e|)^{N_e/2+1},\\
 \Re z_e&>A_D+2\log(2+|Y_e|).
 \end{aligned}
\]
This holds on a small complex twist strip. The coefficient $C_*$
can be fixed before $D$. In these bounds the two plumbing variables
are $\exp(-\tau_e\pm\ii\theta_e)$, with the relative translation
$\theta_e$ on the second rim. The estimates apply jointly in these
variables with the stated physical length and twist.

There are at most $N_e/2+2$ open terminals, accounting also for
constant open rims. Since $\Bell(m)\le m^m$ for $m\ge1$ and
$\Bell(0)=1$, the number of formal partitions is at most
$C_\eta\exp(\eta N_e^2)$. Choose $2\eta<\alpha$ and then $D$ so
large that $\beta D>C_*+\eta+1$. The compact collar depends on $d$
and allows the neighborhood to be narrowed after fixing $\eta$.
For the late collar one fixes the number of bands before increasing
the lower depth cutoff.

Take absolute values in \eqref{entrance:mixture}, and group the
histories by the tuple of exact final counts. Estimate its mass by
\eqref{entrance:joint} at those counts. Each compact edge gives a
converging Gaussian sum. For a late edge the sum is bounded by
\[
  C_D\sum_{k\ge0}
     \exp\!\big(-k^2+(k/2+1)\log(2+|Y_e|)\big)
  \le C_D'\exp\!\big(C_D'\log^2(2+|Y_e|)\big)
\]
by completing the square. Thus \eqref{entrance:weight} holds for all
the finite approximants on the product in question, with no
dependence on the lists or the mesh tolerances.

Choose $A,B$ so that $\Re z>A+B|\Im z|^b$ lies inside the late
domain. This is possible for every $b>0$ under consideration. Use
a compact real interval in $z$ from zero to beyond $A+2$, with the
real slack chosen above. Take a thin complex neighborhood of the
interval and a common twist strip on which all the estimates hold.
For each assignment of compact and late ranges the approximants are
jointly holomorphic finite sums on the resulting product. The common
bound gives a locally uniformly convergent subsequence by normality.
Its limit agrees with the density on the dense real list and hence
on the real product by continuity \cite[Theorem~A.1]{Surface}.
Applying the one-variable identity theorem successively gives
uniqueness from any real open box there, including for the periodic
lifts of the twists.

The depth domains intersect in a connected set containing a real
interval. Indeed contraction of the imaginary part towards zero
preserves each domain, and their real overlap is an interval.
The same connectedness holds in product intersections, so the limits
agree there by uniqueness. Taking all choices of compact and late
edges independently covers \eqref{entrance:domain} after decreasing
$\ve$ if necessary. The common bound passes to the glued limit.
\end{proof}
\section{Radial sums in independent variables}\label{sec:product}

Two different uniformity questions arise in Theorem~\ref{thm:graph}.
For convergence we must control the error in one depth even when the
other depths lie on complex contours. For identification we must
recover the joint coefficients from expansions known only at real
parameters. We first estimate the integral operators on the original
density, using the absence of real-depth growth in the bound of
Section~\ref{sec:entrance}. We then recover each desired coefficient
by interpolation with a single fixed cutoff. The interpolation
constants will play no part in the error estimate.

Write \(E\) for the edge set and \(F_d(\mathbf u,\boldsymbol\theta)\)
for the marked density at \(\tau_e=d+u_e\), where \(d>0\) is fixed.
For \(r>0\) put
\[
 U_r=\{z\in\C:\operatorname{dist}(z,[0,\infty))<r\}.
\]
The estimate in Section~\ref{sec:entrance} (see~\ref{entrance:bound})
gives \(0<b<1\) and positive \(\ve,A,B,\sigma,C_*\) for which the
same domain and weight work in every variable. Put
\[
 \Omega=U_{\ve}\cup\{z:\Re z>A+B|\Im z|^b\},
 \qquad w(z)=\exp\!\big(C_*\log^2(2+|\Im z|)\big).
\]
The function \(F_d\) is jointly holomorphic and satisfies
\begin{equation}\label{product:weight}
 |F_d(\mathbf z,\boldsymbol\theta)|
 \le C D_0\prod_{e\in E}w(z_e)
 \qquad(z_e\in\Omega,\ |\Im\theta_e|<\sigma).
\end{equation}
We keep the twists in this strip during the estimates.

\subsection{A window on the entire ray}

We use the random interval construction of
\cite[\S\S3--4]{Products} and the contour and Taylor operations of
\cite[\S\S13.2, 13.4--13.5]{Sphere}, with the interval lengths and
power contour of \cite[\S7.1]{Disk}. We recall the formulas to fix
the action on polynomials in depth.

Let \(a_k\) be proportional to \(1/(k\log^2(k+1))\), \(k\ge1\),
normalized to sum to one. Let \(V_0\) be the sum of independent
uniforms on \([0,a_k]\). Take independent \(U,V_1,V_2,\ldots\)
with \(U\) distributed as \(V_0-2\) and each \(V_i\), \(i\ge1\), as
\(1+V_0\). Define
\[
 \varphi_n(r)=\mathbb P\{U\le r\le U+V_1+\cdots+V_n\},\qquad
 G(v)=\mathbb E e^{vU},\quad B_0(v)=\mathbb E e^{vV_1}.
\]
Integrating on the random interval gives the entire transform
\[
 K_n(v)=\int_{\R}e^{vr}\varphi_n(r)\,\dd r
       =G(v)\frac{B_0(v)^n-1}{v}.
\]
Fix \(b<\delta<1\). For \(x=\Re v\) and \(x_+=\max(x,0)\),
\begin{equation}\label{product:decay}
 \begin{aligned}
 |G(v)|&\le C\exp\big(\max(-x,-2x)-c|v|^\delta\big),\\
 |B_0(v)|&\le C\exp\big(x+x_+-c|v|^\delta\big).
 \end{aligned}
\end{equation}
Indeed each uniform contributes at most
\(e^{a_kx_+}\min(1,2/(a_k|v|))\). For large \(|v|\) each of the
first \(\lfloor |v|^\delta\rfloor\) minima is at most \(1/2\).
This also proves smoothness of \(\varphi_n\) by Fourier inversion.
Its support lies in \([-2,2n-1]\), and for \(n\ge2\) it equals one
throughout \([0,n-2]\).

Take the principal power in
\[
 Z(\xi)=A_1+\xi+D(1+\xi)^b,\qquad
 \Gamma=Z(\ii\R)
\]
and orient \(\Gamma\) upwards. Choose \(D\), then \(A_1\), sufficiently
large that \(Z\) sends \(\Re\xi\ge0\) into the second region of
\(\Omega\). This follows from
\[
 \Re(1+\xi)^b\ge\cos(\pi b/2)|1+\xi|^b,\qquad
 |\Im Z(\xi)|^b\le|\xi|^b+D^b|1+\xi|^{b^2}.
\]
We have \(\Re Z'\ge1\) and \(|Z'|\le C\). Thus each
\(Z(H+\ii\R)\), \(H\ge0\), is a graph over the whole imaginary axis.
At fixed imaginary part its real coordinate increases with \(H\)
at speed \(|Z'|^2/\Re Z'\ge1\), so these curves sweep the region to
the right of \(\Gamma\).

For a holomorphic \(f\) on \(\Omega\) with
\begin{equation}\label{product:slice}
 |f(z)|\le M w(z)
\end{equation}
put
\begin{equation}\label{product:kernel}
 Q_n f(s)=\frac1{2\pi\ii}\int_\Gamma f(z)K_n(z-s)\,\dd z .
\end{equation}
For all sufficiently large integers \(n\) set
\[
 L=\lfloor n/\log^2 n\rfloor,\qquad
 v_n=\sqrt{\log\log n},\qquad a=v_n^{-1},\quad
 \alpha=1-1/\log n .
\]
Use the Taylor operation and the combination
\begin{equation}\label{product:taylor}
 \begin{aligned}
 s_t(\zeta)&=t+v_n+a\log(1-\alpha\zeta),\\
 T_n g(t)&=\sum_{k=0}^n[\zeta^k]\,g(s_t(\zeta)),\\
 P_n f&=T_n Q_n f+(I-T_n)Q_L f .
 \end{aligned}
\end{equation}
Here \(t\) denotes a translated depth. The principal logarithm gives
\(s_t(1)=t\).

\begin{lemma}[Uniform estimate on a ray]\label{product:ray}
Under \eqref{product:slice}, \(Q_n f\) is entire and for some
\(0<r<\ve\),
\[
 \sup_{t\in U_r}|(P_n-I)f(t)|\le CM e^{-c n/\log n}.
\]
For the contour chosen above, the constants, \(r\) and the lower
threshold for \(n\) can be fixed in terms of \(\Omega\) and \(w\).
The estimate requires no asymptotics of \(f\).
\end{lemma}

\begin{proof}
We first give the two contour estimates of
\cite[(7.7)]{Disk} under the sole bound \eqref{product:slice}.
For \(h=\Re s\ge-1\) and \(|\Im s|\le1\) they read
\begin{equation}\label{product:cost}
 \begin{aligned}
 |Q_n f(s)|&\le CM\exp(Cn+2h_+),\\
 |Q_n f(s)-f(s)|&\le CM e^{2h}(C_1e^{-h})^n
                      &&(h\ge R)
 \end{aligned}
\end{equation}
with a fixed large \(R\). In fact on \(\Gamma\),
\(\Re z=O(1+|Y|^b)\) for \(Y=\Im z\). By \eqref{product:decay},
\[
 |B_0(z-s)|\le C_1e^{-h},\qquad
 |G(z-s)|\le C\exp(2h_+-c|Y|^\delta).
\]
The decay absorbs \(w(z)\), and arc length is bounded by \(C\,\dd Y\).
For \(|z-s|<1\), factor the quotient in \(K_n\) as the product of
\((B_0(z-s)-1)/(z-s)\) and a geometric sum, bounded together by
\(nC^n\). This proves the first estimate. The same argument with
constants on any compact set of \(s\) proves local normal convergence
and entireness.

For \(h\ge R\), \(s\) lies to the right of \(\Gamma\) at distance
at least one. Split the numerator in \(K_n\). The term containing
\(B_0^n\) satisfies the bound in the second line of
\eqref{product:cost}. To evaluate the other term, move its contour
to \(Z(H+\ii\R)\) as \(H\to\infty\). For fixed \(s\) we have
\(\Re Z(H+\ii y)\ge H\) and \(|\Im Z(H+\ii y)|\ge |y|\).
By \eqref{product:decay} the displaced integral tends to zero,
since the weight in \eqref{product:slice} is absorbed by half of
the decay in \(|z-s|^\delta\). For each fixed \(H\) the horizontal
connectors have bounded length and their integrals vanish as the
height tends to infinity. Closing to the right gives clockwise
orientation, so the term with \(-1\) contributes \(f(s)\) by the
residue at \(s\), using \(G(0)=1\).

Shrink \(\ve\) to at most one. We claim that throughout \(U_{\ve}\)
\[
 |Q_L f(s)|\le CM e^{CL}.
\]
For \(h\le R'\) this follows from the first estimate in
\eqref{product:cost}, where \(R'>\max(R,1+\log C_1)\) is fixed.
For \(h>R'\) the second estimate gives a bound \(CM\), since
\(L\ge3\) and \(C_1^L e^{(2-L)h}\) is decreasing in \(h\).
This is where we obtain control up to arbitrarily large depths.

The error in \eqref{product:taylor} splits as
\[
 (P_n-I)f=(I-T_n)(Q_L f-f)+T_n(Q_n f-f).
\]
On \(|\zeta|\le r_n=1+1/(2\log n)\), the real part of
\(1-\alpha\zeta\) is at least \(1/(2\log n)\) and its modulus is
at most two. Consequently
\[
 -a\log 2\le\Re(s_t(\zeta)-t)\le v_n+a\log 2,\qquad
 |\Im(s_t(\zeta)-t)|\le\pi a/2 .
\]
For \(t\in U_r\) with \(r\) small and fixed, the whole image lies
in \(U_{\ve}\) once \(n\) is large. Indeed translation to the right
preserves this tube and the possible backward displacement tends
to zero. Cauchy's estimate for the Taylor tail at one bounds the
first error by
\[
 CM e^{CL}\frac{r_n^{-n}}{r_n-1}
 \le CM\log n\,\exp(CL-c n/\log n).
\]
For the second error use only \(|\zeta|\le1/2\), where
\(s_t(\zeta)=t+v_n+O(a)\). The second line of
\eqref{product:cost} applies. Its right side decreases with
\(\Re s_t(\zeta)\) for \(n>2\). Summation of the first \(n+1\)
Taylor coefficients costs at most \(2^{n+1}\), giving a bound
\(CM\exp(-nv_n+O(n+v_n))\) uniformly in \(t\in U_r\).
Since \(v_n\to\infty\) and \(L=o(n/\log n)\), the two estimates
give the result.
\end{proof}

\subsection{Mixed errors}

Apply \(P_n\) in the translated depth \(u_e\), with the other
depths and all twists fixed. Denote this operation by \(P_{e,n}\).
The contour bounds and Cauchy's integral formula for each Taylor
coefficient give locally dominated integrals in the remaining
variables, so the operations preserve holomorphy there. Operations
in distinct depths commute. Indeed for any fixed collection of
indices the weight in \eqref{product:weight} factors, so the
absolute integrability needed for Fubini follows from that of
the individual contours. Taylor coefficients can be taken on
small circles throughout.

Put \(\epsilon_n=e^{-c n/\log n}\) with \(c\) from
Lemma~\ref{product:ray}. For \(J\subseteq E\) we obtain
\begin{equation}\label{product:mixed}
 \left|\left(\prod_{e\in J}(P_{e,n_e}-I)\right) F_d\right|
 \le C D_0\prod_{e\in J}\epsilon_{n_e}
                 \prod_{e\notin J} w(z_e).
\end{equation}
Here \(z_e\in U_r\) for \(e\in J\) and \(z_e\in\Omega\) for
\(e\notin J\), with the full strip still available in every twist.
To prove this, start with \eqref{product:weight}. At each step use
the lemma with \(M\) equal to the preceding bound with the weight
of the chosen variable removed. Its domain is still \(\Omega\).
The estimate replaces its weight by \(C\epsilon_{n_e}\) and
restricts just this variable to \(U_r\). This proves
\eqref{product:mixed} by induction.

On \(U_r^E\) all remaining weights are bounded. Expand the product of
\(I+(P_{e,n_e}-I)\) and use finiteness of \(E\) to get
\begin{equation}\label{product:sum}
 \left|\left(\prod_{e\in E}P_{e,n_e}\right) F_d-F_d\right|
 \le C D_0\sum_{e\in E}\epsilon_{n_e}.
\end{equation}
Both estimates on this product hold for every fixed mixed derivative
on any smaller tube and twist strip, by Cauchy's formula on polydisks
of fixed radii. In particular the constants are independent of the
relative sizes of the depths and of the cutoffs.

For dyadic indices choose \(k_0\) with \(2^{k_0}\) sufficiently
large. In each variable take \(P_{e,2^{k_0}}\) as the first term
and
\[
 P_{e,2^{k+1}}-P_{e,2^k}
   =(P_{e,2^{k+1}}-I)-(P_{e,2^k}-I),\qquad k\ge k_0,
\]
as the remaining terms. Each difference contributes a factor at
most \(C\epsilon_{2^k}\) to the bound for the product applied to
\(F_d\), by \eqref{product:mixed}. Each first term contributes a
bounded factor after writing it as the identity plus its error.
Since \(\sum_{k\ge k_0}\epsilon_{2^k}<\infty\), the series of
products converges absolutely and uniformly, also after the stated
differentiations. Its rectangular partial sums telescope to the
products in \eqref{product:sum}.

\subsection{The coefficient of a fixed order}

To identify the functions we have just summed, we use the scalar
inversion of \cite[Proposition~7.1]{Disk}. We state the two
identities needed from this argument. Write \((x)_k\) for a rising
factorial, with \((x)_0=1\). In the notation of
\eqref{product:taylor}, the multiplier of \cite[(7.8)]{Disk} is
\begin{equation}\label{product:multiplier}
 \begin{aligned}
 p_n(\lambda)&=e^{-v_n\lambda}\sum_{k=0}^n
                       \frac{(a\lambda)_k}{k!}\alpha^k,\\
 m_n(\lambda)&=\varphi_L(\lambda)+
              \big(\varphi_n(\lambda)-\varphi_L(\lambda)\big)p_n(\lambda).
 \end{aligned}
\end{equation}
For \(\lambda\ge0\) the full binomial series with the prefactor sums
to one and has nonnegative terms. Thus \(0\le m_n\le1\) on this ray.
It equals one on \([0,L-2]\) and zero from \(2n\) onwards.

\begin{lemma}[Finite contour projection]\label{product:contour}
Let \(f\) be holomorphic on \(\Omega\) with \eqref{product:slice}.
Suppose that on the real ray, at arbitrarily large strict cutoffs \(R\),
\[
 f(u)=\sum_{\Re\lambda<R}\sum_j b_{\lambda j}e^{-\lambda u}u^j
                  +O_R(e^{-Ru})\qquad(u\to+\infty).
\]
Here \(j\) is a nonnegative integer, the list is consistent and
finite below each real cutoff, \(\Re\lambda\ge0\), and strict means
\(R\) avoids all listed real parts. Then every \(\lambda\) with a
nonzero coefficient is real. Omitting zero terms, we have
\begin{equation}\label{product:finite}
 \begin{aligned}
 Q_n f(s)&=\sum_{\lambda,j} b_{\lambda j}(-\partial_\lambda)^j
                         [e^{-\lambda s}\varphi_n(\lambda)],\\
 P_n f(t)&=\sum_{\lambda,j} b_{\lambda j}(-\partial_\lambda)^j
                         [e^{-\lambda t}m_n(\lambda)] .
 \end{aligned}
\end{equation}
Both sums are finite. The second applies for sufficiently large
\(n\) and approximates \(f\) on \(U_r\) with the error of
Lemma~\ref{product:ray}, independently of the remainder constants.
\end{lemma}

\begin{proof}
Since \(\log^2(2+|Y|)=O(1+|Y|^b)\), \eqref{product:slice} implies
the growth hypothesis of \cite[Proposition~7.1]{Disk}. The expansion
is precisely its other hypothesis. That proposition gives reality,
and equation~(7.5) of its proof gives the first identity for the
contour \eqref{product:kernel}. For the second, expand
\[
 e^{-\lambda s_t(\zeta)}
   = e^{-\lambda t}e^{-v_n\lambda}(1-\alpha\zeta)^{-a\lambda}.
\]
Thus \(T_n\) acts on the exponential by the factor \(p_n(\lambda)\).
The finite Taylor operation commutes with all the indicated
\(\lambda\)-derivatives. Substitution in \eqref{product:taylor}
gives the second identity, including derivatives of the multiplier.
Both cutoffs and all their derivatives vanish for \(\lambda\ge2n\).
\end{proof}

We now recall the precise real input for the graph. Use
\cite[Theorem~1.3 and \S\S4.2--4.3]{Surface} with all depths larger
than \(\max(d,\log 64)\) and all twists real. In the auxiliary sphere
with two holes used there, let \(T,\psi\) be the common depth and
twist. Eliminating the sphere gives
\[
 t_e=\tfrac1{64}e^{-2T+2\ii\psi},\qquad
 \tau_e=2T+\log 64,\qquad \theta_e=2\psi\pmod{2\pi}.
\]
The function is \(\pi\)-periodic in \(\psi\), so odd frequencies
vanish by uniqueness. We halve both the exponent and the frequency
of a simultaneous term and absorb the constant shift into the
exponential and the polynomial. All coefficients below refer to
the resulting physical variables or their translations \(u_e=\tau_e-d\).

We need expansions also for a function obtained by taking specified
coefficients in any subset of the variables. On the above real
product it has the expansion in each further variable with exactly
the corresponding joint coefficients, independently of the order
of extraction. We recall the uniformity argument of
\cite[\S4.3]{Surface}, using the simultaneous extraction of
\cite[\S3]{Sphere}. The one-variable estimates are uniform in the
other parameters on this real product since their sewings leave
the chosen end disks and the mark disks intact. A coefficient
of real order \(a_0\) below a strict cutoff \(R\) is recovered up
to an error polynomial in \(U\) times \(e^{-(R-a_0)U}\) by a
linear combination of evaluations at depths in \([U,U+1]\) and
real twists. Indeed, invert an evaluation matrix on the untranslated
interval, available by the independence proved below. Undoing
translation in the finite exponential polynomials bounds the norm
of the extracting functional by a polynomial times \(e^{a_0 U}\).
For a product of such extractions of total order \(A_0\), varying
their common \(U\) by at most one changes the result by at most a
polynomial times \(e^{-(R-A_0)U}\). Indeed change one factor at a
time, applying its difference first. Summation gives convergence
with this error for \(R>A_0\). Comparing two cutoffs the same way
gives the same limit.

To expand that limit through a further strict cutoff \(L_0\),
choose strict \(N>A_0+L_0\) and \(R>A_0+N+L_0+1\).
Take \(U\) equal to the further depth and expand the original
density there through \(N\). The previous extractors increase
the remainder to at most a polynomial times \(e^{-(N-A_0)U}\).
For each retained term of real order \(a_0\), replace its coefficient
by the additional extractor through \(R\) and then take the
enlarged product limit. Each error before reconstruction is at most
a polynomial times \(e^{-(R-A_0-a_0)U}\). This gives the claimed
expansion with the joint coefficients, since the strict margins
absorb all polynomial factors. Translation by \(d\) only changes
the finite polynomial coefficients at each exponent and spin.

\subsection{Interpolation and reconstruction}

\begin{proof}[Proof of Theorem~\ref{thm:graph}]
We show that each partial coefficient extends holomorphically to the
full product of the remaining domains and is bounded there by a
constant times the product of their weights. The constant can depend
on the coefficient. This is true initially for \(g=F_d\) by
\eqref{product:weight}. Suppose it holds for \(g\) after some
extractions and choose the next edge. Denote its variables by
\(u,\theta\) and suppress the other arguments of \(g\).

First keep the other physical depths real and larger than
\(\max(d,\log 64)\), with all twists real.
For each fixed \(\theta\) apply Lemma~\ref{product:contour} to
\(u\mapsto g(u,\theta)\). At each exponent and degree the coefficient
is a finite Fourier polynomial in \(\theta\). For a nonreal exponent
this polynomial vanishes for every real \(\theta\), so each of its
Fourier coefficients vanishes. Such coefficients therefore also give
zero in every further extraction. Writing \(b_{\lambda\ell j}\) for
the remaining coefficients of \(e^{-\lambda u+\ii\ell\theta}u^j\),
we have
\begin{equation}\label{product:one}
 Q_n g(s,\theta)=
 \sum_{\lambda,\ell,j} b_{\lambda\ell j}e^{\ii\ell\theta}
       (-\partial_\lambda)^j[e^{-\lambda s}\varphi_n(\lambda)] .
\end{equation}

Fix one desired \(b_{\lambda\ell j}\) and choose \(n>\lambda+2\).
The coefficient of \(e^{-\lambda s+\ii\ell\theta}s^j\) on the right
of \eqref{product:one} is exactly \(b_{\lambda\ell j}\). Indeed
\(\varphi_n\) is one with all positive derivatives zero there,
including at \(\lambda=0\) by smoothness. In particular no higher
degree with that exponent contributes to the chosen coefficient.

Use the common finite list of real exponents and spins through \(2n\),
adjoining all lower polynomial degrees for each pair. The resulting
functions of \((s,\theta)\) are linearly independent on any open
real interval times the circle. Fourier uniqueness separates the
spins. At fixed spin, to isolate a polynomial times \(e^{-\lambda s}\),
apply powers of \(\partial_s+\lambda'\) for every other exponent
\(\lambda'\), each power larger than its listed degree. These kill
the other terms and preserve the degree of any nonzero polynomial
at \(\lambda\). This proves independence, by an argument equally
valid for complex exponents in the real extraction above. Hence the
evaluation vectors span the full coordinate space, since any annihilator would
give a linear relation. Select an invertible evaluation matrix once,
using real \(s\) in a bounded interval of positive depths and real
twists.

By inverting this matrix the chosen coefficient is a fixed linear
combination of values of \(Q_n g\). Use this combination to define
it for all remaining complex arguments. The bound
\eqref{product:cost} and the induction hypothesis give the required
product of weights, with a constant depending on the matrix and
\(n\). The continuation is holomorphic by \eqref{product:kernel}.
It agrees with the desired coefficient on the indicated real product,
so it is independent of the interpolation choices by the identity
theorem in each variable successively. This proves the induction
step. In particular the continuations obtained in different
extraction orders agree, since their real coefficients agree.
Reality in each step proves that every active joint exponent in
every variable is real and nonnegative.

For any fixed \(n\), both sides of \eqref{product:one} now continue
to the whole product of remaining domains and the strip in \(\theta\).
For each coefficient in the transition region of \(\varphi_n\) we
can use a larger fixed index for its interpolation. Uniqueness gives
\eqref{product:one} throughout. Applying \eqref{product:taylor}
as in Lemma~\ref{product:contour} gives the same rule for \(P_n\)
with \(m_n\) in place of \(\varphi_n\).
We may thus apply successive operations to finite sums, acting in
each further variable on the continued coefficients just obtained.
For any subset of edges this gives precisely the corresponding
partial sum with the joint coefficients in the translated variables.
This identification also holds at shallow real depths of the
remaining edges. Indeed, sew those edges first, retaining the unused
collars, and apply the same fixed interpolation to the selected
variables on the resulting surface.

Finally consider a physical monomial \(e^{-\lambda\tau}\tau^j\)
with \(\tau=d+u\). Translation followed by the window gives
\[
 e^{-\lambda d}
 \sum_{k=0}^j\binom jk d^{j-k}(-\partial_\lambda)^k
            [e^{-\lambda u}m_n(\lambda)]
 =(-\partial_\lambda)^j[e^{-\lambda\tau}m_n(\lambda)].
\]
This is the product rule, retaining every derivative that hits the
multiplier. In the basis \((\log|t_e|)^j\) the corresponding
operator is \(\partial_\lambda^j\). The twists keep their factors
\(e^{\ii\ell\theta}\). Applying this identity in each chosen
variable identifies the physical windows in
\eqref{product:mixed} and \eqref{product:sum}, proving all the
claimed estimates. When \(E\) is empty the product is the identity.
When there are no marks the density is one, fixed by every
sufficiently large window.
\end{proof}

The absolute convergence proved here groups all terms of each
rectangular dyadic difference before taking absolute values.
Convergence after taking absolute values of the individual terms,
or under sharp cutoffs, would require further estimates.
\section{Reconstruction in trace norm at one cut}\label{sec:trace}

A bound on individual matrix entries leaves open how the error behaves
on linear combinations whose coefficients may be large. Even the
Hilbert norm estimate on disk rows in \cite[Theorem~1.2]{Disk} has
this limitation. We will obtain a bound for arbitrary unit vectors on
\emph{both} sides of a translated annulus. This allows us to use the
same inversion argument on the whole operator after spending a little
of the available positive time.

There is a difficulty with using the norms of \cite[Section~2]{Disk}
directly. In the estimate there for a single translation, the circle
on which we read the input moves with the translation. To add
translations we need one input norm. We keep a common part of each
marked surface, and implement all translations by inserting unmarked
annuli after the same input band. We use the annulus law twice.
First we compare the resulting output with the reading of the
translated surface. Then, with each end record fixed, we control the
analytic continuation of the transition probabilities.

\subsection{A common exterior for the translated rows}

Write $X=(U,a,u)$ and $Y=(V,b,v)$ for a row and a column, with
$a,b>0$, and denote their end coordinates by $z,y$, respectively.
Number the shared blocks, each with at least one mark on each
side. Private blocks have at least two marks. Write $K(X,Y)$ for
the pairing with $zy=e^{-a-b+\ii(u+v)}$, zero for unequal shared
counts. For $\alpha=(t,\theta)$ put
$T(\alpha)X=(U,a+t,u+\theta)$, extended linearly to formal rows.
Use the same translation on columns. At a reading level
$g=(s,\psi)\in\R\times(\R/2\pi\Z)$ put
\[
 \Lambda=e^{s+\ii\psi},\qquad p=\Lambda e^{-a+\ii u},\qquad
 w=p/z\quad\text{on the row},\qquad
 w=\Lambda e^{b-\ii v}y\quad\text{on the column}.
\]
The row grows outwards in the $w$ plane from $|w|=|p|$.
We use the following choice of meshes in the construction of
\cite[Theorem~2.1]{Disk}.

For each $U$ choose $\lambda>0$ so that the chart extends across
$|z|\le1+6\lambda$, clear of the closed mark disks after at most
halving their radii. On any finite list take one mesh of $U$ with
prescribed development $z$ on a neighborhood of
$1+\lambda\le |z|\le1+5\lambda$ and the prescribed mark frames.
Keep the exterior down to a cut near $1+2\lambda$, including every
component away from this end. For each physical row $(U,p)$ use a
sphere of coordinate $\zeta$ with developments
\[
 z=\zeta \quad\text{near }|\zeta|=1+2\lambda,\qquad
 w=p/\zeta \quad\text{near }|\zeta|=1 .
\]
Take disjoint closed collars with margins. Insert the intervening
annulus and continue the $w$ grid as far as any reading of this
physical row requires. Keep the usual column grids.

Throughout we apply \cite[Lemma~2.1]{Surface} on the entire finite
list, including the annuli introduced below. The grids in a matching
pair of developments agree in scale and phase. At fixed chart
accuracy we cut along simple lattice cycles within the overlaps
and sample each glued site once. Separate copies or disjoint pieces
with coincident developed images carry independent colors. We send
the mesh to zero first and then remove the chart error. In the ideal
coordinates elimination of $\zeta$ gives $w=p/z$. Thus the closed
pairings converge to $K$, with the original one-arm divisors and frame
factors at the marks \cite[Theorem~A.1]{Surface}. Any two readings of
the same physical row still use identical growing regions up to the
smaller radius. This includes coincidences of $p$ at different levels
$g$, as required in \cite[Section~2.1]{Disk}.

\paragraph{What a band records.}
For $l\ge1$ put $d_l=2^{-l}$ and use the band
\[
 d_l<\log|w/\Lambda|\le2d_l .
\]
We recall the transfer rule of \cite[Proposition~4.1]{Surface} and
\cite[Section~2.1]{Disk}. For whole-band conditioning and Hilbert
factorization in the plane see Gandolfi
\cite[Lemma~5.4 and Theorem~5.5]{Gand}, and for the cluster
transfer rule see Jacobsen and Saleur \cite[Appendix~A.1]{JS}.

Keep the full band coloring. Its open components touching both
frontiers are called transmitting, with frontier sites defined by
adjacency to the neighboring region. Record the partition of these
components by actual joins through the region processed so far,
including the band. Flag classes carrying marks, group the flags by
required equality and number the shared groups in order. A component
meeting only the outgoing frontier has no earlier link. Thus the
record determines the past connections of all outgoing contacts,
including nonplanar joins.

Give the coloring its product law and the records over it counting
measure, including all shared counts. Write $\mu_l$ for this measure
at the given mesh and level. With $k$ transmitting components there
are at most
\[
 \Bell(k)^2\,2^k\sum_{r=0}^k(k)_r
\]
records over a coloring, with falling factorials here. The disjoint
crossing estimate in \cite[Section~4.1]{Surface}, following
Aizenman \cite[Section~3]{Aiz}, gives a tail $C'_l e^{-c_l k^2}$
for the count. The logarithm of the displayed bound is
$O((k+1)\log(k+2))$. Hence the mass is bounded by a fixed $M_l\ge1$
for sufficiently fine mesh at each level.

Reject a merger of distinct demands. A marked class can leave the
frontier only if it completes a private demand in that single class.
Make these checks before dropping any classes, including in the
initial reading. Let $J_{g,l}(X)$ be the density of a surviving
record relative to $\mu_l$, with the row normalization. With mark
radii $l_i$ set
\[
 D_U=C_0^{\#\mathrm{marks}}\prod_i l_i^{-x},\qquad x=5/48 .
\]
For sufficiently large absolute $C_0$ we have $J_{g,l}(X)\le D_U$
on every fixed finite list at fine enough approximations. Indeed,
every mark must leave a fixed fraction of its disk. The arms are
independent of one another and of the band colors. Apply the center
ratio of \cite[Lemma~A.4]{Surface}, absorbing the possible halving of
radii. The analogous test of a column beyond a band with $2d_l<b$
costs at most $D_V$.

\subsection{Translation through a fixed input band}

Fix $\sigma>0$ and choose $m$ with $2d_m<\sigma/16$. Take two
copies $w_-,w_+$ of the grid at level $g$ and put $u_\pm=w_\pm/\Lambda$.
For $t\ge\sigma$ insert an annulus between input band $m$ on the
first grid and any output band $l$ on the second, imposing
\begin{equation}\label{trace:join}
 u_+=q u_-,\qquad q=e^{-t+\ii\theta}.
\end{equation}
On a sphere of coordinate $\xi$ prescribe $w_-=\Lambda\xi$ near
$|\xi|=e^{t/3}$ and $w_+=\Lambda q\xi$ near $|\xi|=e^{2t/3}$.
Extend the two planar grids to the respective cuts at
$|u_-|\simeq e^{t/3}$ and $|u_+|\simeq e^{-t/3}$. Both cuts are
strictly between the bands. Every parameter in a finite list has
$q\ne0$.

Given an input record $i$ and the band colors of an output record
$j$, let $A_{lm}(\alpha;j,i)$ be the probability over the intervening
sites of obtaining exactly $j$, with rejection contributing zero.
This defines a kernel even for formal input records. Attach their
prescribed equivalences to the open graph. The operator uses $\mu_m$
at the input and $\mu_l$ at the output, so that
\[
 [A_{lm}(\alpha)h](j)=
   \int A_{lm}(\alpha;j,i)h(i)\,\dd\mu_m(i).
\]
In particular the input band colors are integrated just once.

We will expose the gap from both ends. With these exposures fixed,
the event specifying $j$ is a zero-one test of the partition of
\emph{all} open terminals of the remaining annulus. To see this,
take the equivalence closure of that partition with the exposed
connections. Paths split at contacts, and the pieces of a prescribed
chain concatenate. Distinct demands once merged remain merged,
and a class lost before reaching the output has no later connection.
Thus checking losses and mergers in the combined graph gives exactly
the same verdict as checking successively. We read the partition
and flags of every transmitting output component, including those
having no transmitting ancestor. These rules give a test bounded by
one independently of the number of flags and exterior joins. They
also apply with an actual marked piece in place of the input record.

\subsection{Fresh collars at the two records}

For \eqref{trace:join} the coordinates of the capped disks are
\[
 z_1=1/u_-,\qquad z_2=u_+,\qquad z_1z_2=q .
\]
With the input and output data fixed, expose the sites from each
band through the outside layer of a free disk of radius
$R=e^{-\sigma/8}$ in its $z_i$ coordinate. Both bands are strictly
outside their disks. On the input side the disk is the exterior of
a circle in the planar grid, capped at infinity for the geometry.
Use the actual $u_-$ grid there. Both planar collars extend down
to just above $e^{-t/3}$ in the capped radii.

For clarity we check the conditions for
\hyperref[entrance:trees]{the peeling argument} on either grid.
Use a strict radius cutoff on lattice centers about a lattice
point nearest zero in the plane, taking the complementary set for
the inverted disk. The radius error is of mesh order. Steps within
$\pi/6$ of the inward direction decrease distance until reaching
the center, and outward steps reach the connected region far from
the circle. Thus both sets are connected, and trivalence gives
a simple polygonal boundary of the free hexagons. At a revealed
site the neighbors across the cut form a single interval of
directions. Indeed the squared distance of a neighbor to the
center is affine in the step direction, for either inequality at
the cut.

On a compact time interval starting at $\sigma$ use the radii
\[
 u_0=e^{-\sigma/6},\qquad v_0=e^{-\sigma/5},\qquad
 v_*=e^{-\sigma/4},\qquad a_*=e^{-3\sigma/10}.
\]
The protected radii decrease from $u_0$ towards $v_0$, leaving a
disk of radius $v_*$ and an overlap through $a_*$. We have
$a_*>e^{-t/3}$ and $a_*^2>|q|$, with slack. For a late interval
keep $R$ and choose $u_0$ small enough for $D$ disjoint buffered
bands of a fixed ratio between $u_0$ and $R$. Choose
$0<v_*<v_0<u_0$ and then $a_*$ sufficiently small compared with
$v_*$. Increase the lower time bound to recover both strict
inequalities. All choices and queries on the two collars can now
be common to a finite list of parameters in the given range.

At a switch outside the protected circle with mesh slack, reveal
the incident free face, retain the component of the protected
region and expose the discarded components. On the inverted side
use the sphere and retain the component of infinity. The proof of
\hyperref[entrance:trees]{the disjoint tree property} uses the
connected old complement on the sphere. Two separate blocks of
free neighbors of the deleted face cannot connect off it, since
they would separate two intervening blocks of old exterior
neighbors. Thus on this side too the retained neighbors occupy one
interval, and assigning the new face to the incident run of its
color gives disjoint trees from the surviving runs to the initial
ring. Only finitely many cells can be queried outside the protected
region. All unexposed sites retain product law conditional on the
transcript, since the choice of each query uses only earlier answers.

Let $k$ be the total count of switches when both explorations first
stop, before any restarts. At one end with $n>0$ switches there are
$n/2$ site-disjoint physical open paths through each intervening
trial band, even when exterior joins connect them. Take the last
exits in each band separately. Inversion preserves the ratios of
concentric bands. The disjoint crossing bound on fresh sites and
a union bound over the two ends give
\begin{equation}\label{trace:tail}
 \Pr(k\ge h\mid\text{initial data})\le
 \begin{cases}
 C_\sigma e^{-c_\sigma h^2}&\text{on the compact interval},\\
 C_D e^{-cD h^2}&\text{on the late interval}.
 \end{cases}
\end{equation}
Here $c>0$ is independent of $D$. The conditioning includes the two
band colorings, however unlikely.

Discard $k>K$ for a fixed integer $K\ge1$. For a gap of capped
angles below $\ve$ restart on that end, decreasing the protected
radius in steps of $(u_0-v_0)/K$. We recall why the restart error
is uniform on the inverted grid as well. At current radius $r$,
the short crosscut of Section~\ref{sec:entrance} enclosing the
small run has length $O(1/\sqrt{\log(1/\ve)})$ in the capped
physical coordinate. Its cap stays outside $(1-\sqrt\ve)r$ by
Schwarz's lemma. Inversion therefore preserves the length bound
up to a fixed factor. If the switch count does not decrease,
the run survives separately. Starting the tree construction anew
on the old rim gives a path of its color from that run through
previously untouched sites to the next radius. It crosses the
short crosscut with mesh slack. A disk of vanishing radius chosen
from the old transcript must then send a fresh arm to a distance
bounded below at fixed $K$. Extend untouched sites by independent
fair sites in the plane. The RSW bound makes this conditional
probability vanish as $\ve\downarrow0$ after the mesh limit.
Discard such failures. There are at most $K$ successful reductions
on each side. Moving switch vertices to the next edge midpoint
changes angles by $o(1)$ by the shrinking cell estimate of
Section~\ref{sec:law}, also on the exterior grid.

For fixed $K,\ve$ the retained conditional partition laws converge
in total variation to their ideal comparisons, uniformly in the
histories on each finite list in the successive limits. Here the
ideal annulus uses the two \emph{observed} capped charts and the
specified conformal identification. We detail the meaning of
this comparison since below the middle can contain several glued
annuli. At fixed chart accuracy extract subsequences of the capped
inverse maps converging on compacta and of the separated switch
angles, retaining also a color for a rim without switches.
Apply \hyperref[law:annulus]{the real annulus law} with the
\emph{actual} middle at this accuracy, with its finitely many
cone points. As the chart error decreases, the transition maps
converge smoothly on the fixed interior overlaps. Interpolate each change
of coordinates to the identity within that overlap, as in
\cite[Lemma~2.1]{Surface} and Section~\ref{sec:entrance}. The
overlaps are disjoint, so the same construction works along any
fixed finite chain. The pulled-back structures on the compact
annulus converge smoothly, leaving the two rim charts unchanged.
The harmonic function with boundary values zero and one converges
smoothly up to the two circles by elliptic estimates. Its energy
converges to a positive limit. Scaling its negative by $2\pi$
divided by this energy gives the log radius, and the conjugate
gives the angles modulo $2\pi$ after fixing one phase. Thus the
modulus and angles converge. Continuity of the real law gives the
ideal comparison. Indeed any persistent
discrepancy would first give limiting caps at each fixed accuracy
and then a converging subsequence of those caps contradicting
this last comparison. This order of limits allows the number of
cones to depend on the accuracy.

\subsection{Two estimates for the same transition}

\begin{lemma}[Reading a translated row]\label{trace:reading}
For fixed $g,m,l,X$ and a finite list of real $\alpha$ as above,
in the successive limits,
\[
 \sup_j\left|
   J_{g,l}(T(\alpha)X)(j)
       -[A_{lm}(\alpha)J_{g,m}(X)](j)
 \right|\longrightarrow0 .
\]
\end{lemma}

\begin{proof}
Compare a direct reading at physical parameter $p'=qp$ with the
experiment that first reads $m$ at $p$ and appends
\eqref{trace:join}. The record rule makes the second expression
exact on the lattice. Fix the output band coloring in $j$ and use
the same grid leading to that band in the two experiments.

Apply the preceding comparison from the common \emph{marked
exterior} to the output. On the marked side start at radius
$1+4\lambda$ in the $z$ development and use slightly smaller
protected radii still above $1+3\lambda$, leaving an overlap above
$1+2\lambda$. On the output side the compact collar choices apply.
The direct planar grid starts at $|u_+|=e^{-a-t}$ and the appended
one at $e^{-t/3}$. Couple the two exterior samples identically
between experiments, and likewise the two output samples and the
respective peels, using independent sides within each experiment.
In the appended experiment the band $m$ now lies \emph{inside}
the fresh middle, with its original product law. Conditioning on
its record would destroy this comparison.

The ideal direct attachment is $zu_+=qp/\Lambda$. The appended
one gives exactly the same relation, by eliminating $u_-$ in
\[
 zu_-=p/\Lambda,\qquad u_+=q u_- .
\]
The absolute value $e^{-a-t}$ lies strictly below the product
of the protected overlap radii. Thus both unmarked middles have
the same ideal law, and the two tests for $j$ use identical
exterior joins. The conditional error on retained histories
tends uniformly to zero.

The normalization of the comparison costs at most $D_U$ in
mesh limsup. Both successes require the short mark arms already
in the common exterior. Even a lone shared mark must reach the
frontier, and a completed private block includes a second mark.
Impose these independent arm events before peeling. Their cost
after normalization is uniform in the disjoint output colors,
so it multiplies the conditional errors including the discard
bounds. Take $K$ large, then $\ve$ small and use the successive
approximations above. This proves the assertion without dividing
by the probability of any output record.
\end{proof}

The second estimate concerns both endpoint records, without
any marks in the gap. In a compact range $[\sigma,B_0]$ use a
small open neighborhood of this interval and a strip about the
real twist circle. In a late range use
\begin{equation}\label{trace:late}
 \Re t>A+2\log(2+|\Im t|),\qquad |\Im\theta|<h .
\end{equation}
The real parameters in each case are taken in the indicated
range. We allow an increase of $A$ and a decrease of the widths.

\begin{lemma}[Uniform approximation of the transition]\label{trace:kernel}
In either range there is a compact convex balanced family $\cF$
of periodic holomorphic functions on the indicated domain, with
the topology of compact convergence. Its common bound is constant
in the compact case and in the late case is
\begin{equation}\label{trace:growth}
 C\exp\!\big(C\log^2(2+|\Im t|)\big).
\end{equation}
For every finite list of real $\alpha$ in the range and $\gamma>0$,
at sufficiently high chart accuracy and then sufficiently small
mesh on a fixed finite catalogue, we have for every $i,j$
\begin{equation}\label{trace:approx}
 \max_\alpha |A_{lm}(\alpha;j,i)-f_{ji}(\alpha)|\le\gamma
 \qquad\text{for some } f_{ji}\in\cF .
\end{equation}
The family is independent of the level, the output width, the
records and the marked surfaces. The approximant may depend on
the mesh and the list.
\end{lemma}

\begin{proof}
Fix $i$ and the colors of $j$ throughout the two-collar exploration.
For each retained transcript the cap germs, angles, colors and
the test specifying $j$ are fixed across the parameter list.
Use this bounded test on the ideal annulus. In the increasing
cylinder convention reverse the second disk angles first and
include the phase $\theta$ in the rotation on that side, as in
\hyperref[weld:charts]{the welding formulas}. In particular a
second disk angle $-\varphi$ with circle map $G_2$ gives the
increasing map $\varphi\mapsto\theta-G_2(-\varphi)$. The plumbing
parameter here is $e^{-t+\ii\theta}$. The strict overlap
inequality allows the common short cap clocks on a compact
interval. For a late interval the unit clocks still protect
a disk of radius $e^{-4}v_*$. Indeed Schwarz's lemma bounds
the initial disk coordinate there by $e^{-4}$ and the radial
speed is at most $3|w|$ while $|w|\le1/2$, keeping it below
$1/2$ for one unit. Take $a_*$ below half that protected radius
and increase the late threshold after choosing $D$.

Apply \hyperref[clocks:bound]{the prescribed test estimate}.
The clocks run independently of $t,\theta$ before evaluating the
terminal test. The modulus and circle maps use the two complex
variables through $e^{-t\pm\ii\theta}$ and the relative angular
translation. The supremum estimate of
\hyperref[heat:sup]{Section~\ref*{sec:heat}} allows dependence of the maps on the
terminal angles. In particular the conditioning here is on the
initial transcript for the clocks. We never condition the angle
densities on the terminal maps. At zero switches the bound uses
the bounded holomorphic crossing formula of
\hyperref[real:zero]{Section~\ref*{sec:real}}.
For the late range $M-t=O_D(1)$ and the maps lie near the set of
rotation pairs. The finite cover with slack of
Section~\ref{sec:clocks} permits a common twist strip before $D$
is fixed, by increasing the threshold. The factors $C_D^{k+1}$
from bounded shifts of the modulus can be absorbed in
$C'_D e^{k^2}$.

Consequently each retained expectation, with final count at
most $k$, has a holomorphic continuation bounded respectively by
\[
 C_\eta e^{\eta k^2},\qquad
 C_D e^{C k^2}(2+|\Im t|)^{k/2+1}.
\]
In the first bound we can prescribe $\eta>0$ by narrowing the
neighborhood, since the real conditional expectation has modulus
at most one. In the second, $C$ is independent of $D$. Neither
bound pays for the complexity of $i,j$.

Integrate these functions over the discrete subprobability of
retained histories for these endpoints, common to the whole list.
Choose $\eta<c_\sigma$ in \eqref{trace:tail} and in the late
case choose $cD>C+1$. Summing over first counts then costs a
constant in the compact case. In the late case, putting
$y=\log(2+|\Im t|)$, the cost is at most
\[
 C_D\sum_{k\ge0}\exp\big(-k^2+(k/2+1)y\big)
 \le C'_D\exp(C'_D y^2).
\]
These estimates are uniform in $K,\ve$ and in all endpoint data.
The real comparison and discard bounds give \eqref{trace:approx}
by the same choice of tolerances as in Lemma~\ref{trace:reading}.
We may take all periodic holomorphic functions satisfying the
corresponding envelope. This family is closed, convex and
balanced, and compact by local normality.
\end{proof}

\subsection{Bounds for both Hilbert space arguments}

We adapt the interpolation on finite lists in
\cite[Section~7.3]{Disk}. There the source is one prescribed disk
row. Lemma~\ref{trace:kernel} allows us to interpolate a kernel
from a whole input space. For a finite list
$\alpha_h=(t_h,\theta_h)$ in one of these ranges
and complex scalars $c_h$, write
\[
 T_c=\sum_h c_h T(\alpha_h),\qquad
 B_c=\sup_{f\in\cF}\left|\sum_h c_h f(\alpha_h)\right|.
\]
Choose positive weights $w_l$ with $\sum_l w_l^2 M_l\le1$.
We use the finite Gram forms of \cite[Section~2.1]{Disk},
given at each level $g$ by the vectors
\begin{equation}\label{trace:stack}
 \big(w_l J_{g,l}(X)\big)_{l\in I}\in
       \bigoplus_{l\in I} L^2(\mu_l)
\end{equation}
for a finite set $I$ of widths. Write $n_g$ for the induced
seminorm on formal rows, using the same notation in the limit.

\begin{lemma}\label{trace:gram}
The Gram limits in \cite[Section~2.1]{Disk} can be chosen so that
for all the finite lists above, all levels $g$ and every finite
linear combination $\xi$ of rows,
\begin{equation}\label{trace:same}
 n_g(T_c\xi)\le \frac{\sqrt{M_m}}{w_m} B_c n_g(\xi).
\end{equation}
\end{lemma}

\begin{proof}
At finite mesh the operator with kernel
$\sum_h c_h A_{lm}(\alpha_h;j,i)$ has Hilbert--Schmidt norm at most
\begin{equation}\label{trace:hs}
 \sqrt{M_l M_m}\left(B_c+\gamma\sum_h|c_h|\right).
\end{equation}
Indeed \eqref{trace:approx} bounds the modulus pointwise by the
parenthesis. Integrate its square against $\mu_l\times\mu_m$.
In particular this bound allows arbitrary $L^2$ inputs and output
tests, even ones chosen using the mesh.

Include $m$ in $I$. For each $l\in I$, Lemma~\ref{trace:reading}
replaces $J_{g,l}(T_c\xi)$ by the application of this operator
to $J_{g,m}(\xi)$ with arbitrarily small $L^2(\mu_l)$ error.
Here the combination $\xi$ is fixed before choosing the mesh,
and the mass of $\mu_l$ is at most $M_l$. Sum the squared bounds
with the weights in \eqref{trace:stack}. Up to arbitrarily small
additive error we obtain
\[
 n_g(T_c\xi)\le
 \sqrt{M_m}\left(B_c+\gamma\sum_h|c_h|\right)
             \|J_{g,m}(\xi)\|_2 .
\]
The last norm is bounded by $n_g(\xi)/w_m$. This use of both
measure masses in \eqref{trace:hs} avoids any need for a
pointwise estimate on a unit vector in the row norm.

We specify how to take simultaneous limits. The original
requirements include convergence of each prescribed scalar
pairing, the rotation equalities, and the Hilbert--Schmidt
comparisons between different levels. For a single positive time
$t$, the physical row of $X$ at $(s-t,\psi)$ equals that of
$T(t,0)X$ at $g$. From an input band $l$ with $2d_l<t$, the
kernel to any later band is bounded by one, using the common
growing region. Thus the weighted operator from that band has
Hilbert--Schmidt norm at most $\sqrt{M_l}$. Selecting the band
costs $1/w_l$. Equivalently, for a finite list $\xi_i$ one has
\[
 \sum_i n_g(T(t,0)\xi_i)^2
 \le \frac{M_l}{w_l^2}
  \big\|[\ip{\xi_i,\xi_j}_{(s-t,\psi)}]_{ij}\big\|_{\rm op},
\]
by composition with the map sending standard basis vectors to
the inputs. Equality of physical rows at $(s,\psi+\theta)$
and after a rotation at $g$ gives the rotation identities.
The column bound for $2d_l<b$ gives in the limit
$|K(\xi,Y)|\le (\sqrt{M_l}/w_l)D_V n_g(\xi)$.

Adjoin finitely many instances of \eqref{trace:same} with an
additive tolerance. Use the union of all required widths,
including every selected source, and impose the comparisons
for this whole finite set. For each translation use the same
real kernel in Lemmas~\ref{trace:reading} and~\ref{trace:kernel}.
Their auxiliary explorations may be made separately.
Since $n_g(\xi)\le\sum_X|\xi_X|D_U$ for
$\xi=\sum_X\xi_X X$, we can choose the tolerances for each
approximation after the list and widths are fixed. Now take a
cluster point in the product of the bounded closed disks of Gram
entries, directing the choices by increasing finite lists and
decreasing tolerances. All these inequalities are closed in the
finitely many entries they involve. This yields
\eqref{trace:same} together with the original requirements.
\end{proof}

\paragraph{Passage to the first completion.}
At each $g$ complete modulo null vectors and divide by the closed
common kernel of the columns. The identity
$K(T(\alpha)\xi,Y)=K(\xi,T(\alpha)Y)$ makes that kernel invariant,
so \eqref{trace:same} persists by orthogonal lifting and projection.
Let $E$ be the algebraic row span modulo the common null space of
$K$. It embeds densely at every level. On each finite-dimensional
subspace of $E$ the induced metrics range in a compact subset of
the positive cone, by the row bounds and finitely many separating
columns with uniform bounds.

Use the invariant mean of metrics of \cite[Section~2.2]{Disk}.
For precision, on each finite subspace its matrix $\overline B$
satisfies
\[
 \mathfrak m_g \log(\overline B^{-1/2}B_g\overline B^{-1/2})=0
\]
for the induced matrices $B_g$ and a common translation-invariant
mean $\mathfrak m$ on bounded functions of $g$.
By \cite[Lemma~2.2]{Disk} the mean preserves operator and
Hilbert--Schmidt bounds for fixed maps between two such families.
The inclusion maps give decreasing restricted forms as subspaces
increase. The column bounds keep their limit positive definite.

For \eqref{trace:same} take an enlarged finite source $F'\subset E$
and target $F'+T_cF'$, at the \emph{same} $g$. Apply the operator
comparison and restrict to a fixed $F\subset F'$ and its image
$T_c F$ with the induced metrics. Both enlargements are cofinal
as $F'$ increases, so both restricted forms converge to the
limiting forms. The inequality thus holds on $E$. Complete and
again divide by the common column kernel, obtaining $\cH_0$ and
actions $S_0,R_0$ as in \cite[Section~2.2]{Disk}. The same
invariance argument gives
\begin{equation}\label{trace:linear}
 \left\|\sum_h c_h S_0(t_h)R_0(\theta_h)\right\|_{\rm op}
 \le C_m B_c,\qquad C_m=\sqrt{M_m}/w_m .
\end{equation}
We also retain the Hilbert--Schmidt bound for $S_0(t)$ uniformly
for $t$ bounded below by a positive constant. For that comparison
translation invariance identifies the means at the two different
levels. These bounds include the orthogonal sum over all shared
counts.

\paragraph{From finite lists to holomorphy.}
Take a unit vector and a unit functional on $\cH_0$. Their
evaluations on every finite list of the operators in
\eqref{trace:linear} belong to the restrictions of $C_m\cF$.
Otherwise a real separating functional on the finite coordinate
space would contradict \eqref{trace:linear}, since the set is
compact, convex and balanced. Compactness now supplies a single
member extending the evaluations on the entire real range, by
the finite intersection property. This extension is unique by
holomorphic uniqueness in each variable successively.

Scale to arbitrary vectors and functionals. Uniqueness gives
linearity in each, and the envelope bounds their continued
pairing by a constant times the product of their norms at each
complex parameter. By Hilbert space duality this defines a
bounded operator there. On smaller polydisks Cauchy's estimates
for the scalar coefficients give the corresponding operator
bounds, hence a power series convergent in operator norm.
We have continued $S_0(t)R_0(\theta)$ with a uniform bound on
the compact range and \eqref{trace:growth} on the late range,
up to the factor $C_m$. Choose the late range first, then the
compact one overlapping it with slack. The continuations agree
by uniqueness on their overlap, taken connected by shrinking
to a thin tube about the compact interval. This works with
every $\sigma>0$ in the same realization.

\subsection{From positive shifts to trace norm}

\begin{proof}[Proof of Theorem~\ref{thm:trace}]
Use the final space $\cH$ of \cite[Section~2.4]{Disk} for these
Gram limits. Recall that before the final column quotient one
completes $E$ in the norm
\[
 \|\xi\|_*^2=\|P\xi\|_0^2+
 \int_0^\infty e^{2cs}\|S_0(s)(I-P)\xi\|_0^2\,\dd s ,
 \qquad 0<c<x ,
\]
where $P$ is the vacuum projection in $\cH_0$. For each
$\delta>0$ the shift by $\delta$ gives bounded maps
\[
 B_\delta\colon\cH\longrightarrow\cH_0,\qquad
 C_\delta\colon\cH_0\longrightarrow\cH .
\]
Indeed \cite[Section~2.4]{Disk} gives them before the quotient.
For $C_\delta$ compose with the quotient projection. For
$B_\delta$ each column on $\cH_0$ composed with that shift is
the $\delta$-translated column on the orbit completion, by
density from $E$. Thus the common kernel maps to zero because
the columns separate $\cH_0$.

Fix $\tau>0$, take $\delta=\tau/8$ and use $\sigma=\tau/2$
in the preceding estimates. For $t\ge\tau$, first on rows and
then by continuity,
\begin{equation}\label{trace:factors}
 S(t)R(\theta)=
 \big[C_\delta S_0(\delta)\big]\,
 \big[S_0(t-4\delta)R_0(\theta)\big]\,
 \big[S_0(\delta)B_\delta\big].
\end{equation}
Both outer maps are Hilbert--Schmidt. For such maps $D_1,D_2$
and a bounded middle factor $B$ we have
$\|D_1 B D_2\|_1\le\|D_1\|_{\HS}\|B\|_{\rm op}\|D_2\|_{\HS}$.
Thus \eqref{trace:factors} continues the action holomorphically
in trace norm on a tube about $[\tau,\infty)$ and a late domain,
with a common twist strip. In $t=\tau+z$, $z=X+\ii Y$, this
includes the union of a tube about $[0,\infty)$ and
$\{X>A'+B'|Y|^{1/2}\}$ for suitable $A',B'>0$.
The trace norm is bounded there by
$C\exp(C(1+|Y|^{1/2}))$ by \eqref{trace:growth}.

For the asymptotics on the real ray use
\cite[Theorem~2.1 and Section~2.3]{Disk}. These apply since we
retained the original Gram estimates and pairings. The blocks
are the ones detected by the full translated matrix of
\cite[Proposition~4.1]{Surface} at one cut. Their orders have
nonnegative real part and the list is finite below each real
cutoff. Choose $P_0>0$ strict, avoiding the real parts of all
orders. On the complement of the retained blocks the spectral
radius of $S(h)$ for fixed $h>0$ is strictly below $e^{-P_0 h}$.
Taking powers with a bounded remaining time gives the operator
norm error $O_{P_0}(e^{-P_0t})$, uniformly over real twists.
Split off a fixed positive trace-class shift on the left and
apply this estimate at the remaining time. On each retained
block the shift restores the original time exactly. Thus
\begin{equation}\label{trace:asym}
 S(t)R(\theta)=
 \sum_{\Re\rho<P_0} e^{-\rho t+\ii\ell\theta}
       \exp(-tL_{\rho\ell})\Pi_{\rho\ell}
 +O_1(e^{-P_0t})
\end{equation}
in trace norm, summing over pairs $(\rho,\ell)$. The real-ray
operator estimate is important here, since scalar asymptotics
for the individual surface pairings allow constants depending
on the two surfaces.

Apply the scalar inversion criterion of
\cite[Proposition~7.1]{Disk} to trace-class dual tests at
$t=\tau+z$. To detect any chosen block take a unit vector in the
kernel of its nilpotent within that block and a norming functional.
Testing the image of this vector at $\theta=0$ gives exactly
$e^{-\rho t}$. The reality conclusion of that proposition implies
$\rho\in\R$ for every block.

To keep a complex twist strip, use the interpolation of
\cite[Section~7.2]{Disk}. At a high strict cutoff $P_0$ the
remainder in \eqref{trace:asym} on the edges of a fixed smaller
strip is $O_{P_0}((1+t)^{d_{P_0}})$ in trace norm for real
$t\to\infty$, by \eqref{trace:factors} and the finite polynomials.
Apply three lines between the real axis and either edge to
unit dual tests, then take the dual supremum. On the half-width
strip the error is
$O_{P_0}((1+t)^{d_{P_0}} e^{-P_0t/2})$. For any desired strict
cutoff $P_1$ first take $P_0>2P_1$. The intervening finite terms
can be dropped with error $O_{P_1}(e^{-P_1t})$ since their
orders strictly exceed $P_1$.

We can now invert uniformly over this strip and the whole dual
unit ball. The error in \cite[Proposition~7.1]{Disk} on a small
complex neighborhood of any compact interval of $z\ge0$ uses
only the common continuation domain and bound. Translating by
$\tau$ leaves the jet rule unchanged. Indeed the product rule
on $e^{-\tau\rho}e^{-z\rho}m_n(\rho)$ gives the coefficients
of $(\tau+z)^j$ after expanding in powers of $z$. Taking the
dual supremum gives
\[
 S(t)R(\theta)=
 \sum_{\rho,\ell} e^{\ii\ell\theta}
 \sum_{j\ge0}
 \frac{(-L_{\rho\ell})^j\Pi_{\rho\ell}}{j!}
 (-\partial_\rho)^j\big[e^{-\rho t}m_n(\rho)\big]
 +O_1\big(e^{-c' n/\log n}\big).
\]
The sums are finite by nilpotence and the support of the
multipliers. Cauchy's estimates on smaller neighborhoods give
the assertion for each fixed mixed derivative. Consecutive
dyadic differences are absolutely summable in trace norm after
grouping each difference.

Finally set $\theta=0$. For each $t>0$ every $S(t)\xi$ belongs
to the closed span of the finite blocks. If every joint
projection kills $\xi$, then $S(t)\xi=0$ for every such $t$.
Strong continuity as $t\downarrow0$ proves both density of
the span and separation by the projections.
\end{proof}

The lower time bound for trace norm can be arbitrarily small
and must be fixed before \eqref{trace:factors}. On a particular
generating row of offset $a>0$ one can include zero additional
time in the Hilbert norm estimate. Write the row as the shift
by $a/2$ of the row of offset $a/2$ and use the same product rule.
The argument concerns the chosen Hilbert realization and smooth
windows. It leaves convergence with a sharp radial cutoff open.
\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.


\begin{thebibliography}{99}
\bibitem{Gand}
A. Gandolfi.
\emph{Towards a conformal field theory of critical percolation. V. Planar states and conformal reconstruction}.
\href{https://hexagonmath.org/2612.04259v1}{Hexagon 2612.04259v1}, 2026.

\bibitem{GPSnc}
C.~Garban, G.~Pete and O.~Schramm.
The scaling limits of near-critical and dynamical percolation.
\emph{J. Eur. Math. Soc.} \textbf{20} (2018), 1195--1268.
Cited from \arxiv{1305.5526v4}.

\bibitem{GPSpiv}
C.~Garban, G.~Pete and O.~Schramm.
Pivotal, cluster and interface measures for critical planar percolation.
\emph{J. Amer. Math. Soc.} \textbf{26} (2013), 939--1024.
Cited from \arxiv{1008.1378v5}.

\bibitem{CFS}
Z.-Q. Chen, M. Fukushima and H. Suzuki.
\emph{Stochastic Komatu--Loewner evolutions and SLEs}.
\arxiv{1604.08276v1}.

\bibitem{ZhanAnn}
D. Zhan.
\emph{Stochastic Loewner evolution in doubly connected domains}.
\arxiv{math/0310350v3}.

\bibitem{CNexplore}
F. Camia and C. M. Newman.
\emph{Critical percolation exploration path and SLE(6): a proof of convergence}.
\arxiv{math/0604487v2}.

\bibitem{DubAnn}
J. Dub\'edat.
\emph{Critical percolation in annuli and $\mathrm{SLE}_6$}.
\arxiv{math/0306056}.

\bibitem{JS}
J. L. Jacobsen, H. Saleur.
\emph{Bootstrap approach to geometrical four-point functions in the two-dimensional critical \(Q\)-state Potts model: A study of the \(s\)-channel spectra}.
J. High Energy Phys. \textbf{01} (2019), 084.
\href{https://doi.org/10.1007/JHEP01(2019)084}{doi:10.1007/JHEP01(2019)084}.
\href{https://arxiv.org/abs/1809.02191v2}{arXiv:1809.02191v2}.

\bibitem{Aiz}
M. Aizenman.
On the number of incipient spanning clusters.
\emph{Nucl. Phys. B} \textbf{485} (1997), 551--582.
\arxiv{cond-mat/9609240v4}.

\bibitem{KS}
M.~Khristoforov and S.~Smirnov.
Percolation and $O(1)$ loop model.
\arxiv{2111.15612v1} (2021).

\bibitem{SS}
O.~Schramm and S.~Smirnov, with an appendix by C.~Garban.
On the scaling limits of planar percolation.
\emph{Ann. Probab.} \textbf{39} (2011), 1768--1814.
Cited from \arxiv{1101.5820v2}.

\bibitem{SXZ}
X. Sun, S. Xu and Z. Zhuang.
Annulus crossing formulae for critical planar percolation.
\arxiv{2410.04767v2}.

\bibitem{Products}
Y. R. Pei.
\emph{Convergent operator products for planar random-cluster connectivities}.
Version~3. Zenodo, 2026. \DOI{10.5281/zenodo.25593855}.

\bibitem{Surface}
Y. R. Pei.
\emph{Critical percolation on Riemann surfaces and the effect of a thin handle}.
Version~1. Zenodo, 2026. \DOI{10.5281/zenodo.25772014}.

\bibitem{OAVoronoi}
OpenAI.
\href{https://github.com/openai/math/blob/main/preprints/A-Pivotal-Amplitude-for-Voronoi-Percolation-from-Cardys-Formula-October-5-2026/voronoi-pivotal-amplitude.pdf}{\emph{A pivotal amplitude for Voronoi percolation from Cardy's formula}}.
Preprint, 5 October 2026.

\bibitem{Disk}
Y. R. Pei.
\emph{Disk states and radial convergence for percolation on Riemann surfaces}.
Version~1. Zenodo, 2026. \DOI{10.5281/zenodo.25772370}.

\bibitem{Sphere}
Y.~R. Pei.
\emph{The conformal field theory of critical random-cluster connectivities}.
Version~5. Zenodo, 2026. \DOI{10.5281/zenodo.25603596}.
\end{thebibliography}
\end{document}